\documentclass[11pt]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi

\usepackage{booktabs,needspace}
\usepackage[T1]{fontenc}
\usepackage[margin=1in,headheight=15pt]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,enumitem,xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{15354A}
\definecolor{teal}{HTML}{00685E}
\definecolor{ochre}{HTML}{BF6029}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,pdfauthor={Anthony Andiles},pdftitle={Monotone Lagrangians and mirror fibres of Grassmannians}]{hyperref}
\titleformat{\section}{\Large\sffamily\bfseries\color{ink}}{\thesection}{.65em}{}
\titleformat{\subsection}{\large\sffamily\bfseries\color{teal}}{\thesubsection}{.65em}{}
\setlist{nosep,leftmargin=1.6em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\G}{\operatorname{Gr}}
\newcommand{\Cl}{\mathrm{Cl}}
\newcommand{\Fuk}{\operatorname{Fuk}}
\newcommand{\Perf}{\operatorname{Perf}}
\newcommand{\QH}{\operatorname{QH}}
\newcommand{\HF}{\operatorname{HF}}
\newcommand{\CO}{\operatorname{CO}}
\newcommand{\OC}{\operatorname{OC}}
\newcommand{\Newt}{\operatorname{Newt}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Crit}{\operatorname{Crit}}
\newcommand{\conv}{\operatorname{conv}}

\newcommand{\zz}{\Z/2}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\hexref}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\theoremstyle{definition}
\newtheorem{rem}[theorem]{Remark}

\newcommand{\Y}{{\check X}}

\newcommand{\al}{\mathcal A}
\newcommand{\F}{\mathcal F}
\newcommand{\B}{\mathcal B}
\newcommand{\K}{\mathcal P}
\newcommand{\sG}{\mathcal G}

\newcommand{\mf}{\operatorname{MF}}
\newcommand{\om}{\operatorname{Hom}}
\newcommand{\En}{\operatorname{End}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\ot}{\otimes}
\newcommand{\bt}{\boxtimes}
\newcommand{\CF}{\operatorname{CF}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\op}{\mathrm{op}}

\newcommand{\kk}{\mathsf K}
\newcommand{\we}{\varepsilon}
\newcommand{\an}{\iota}
\newcommand{\f}{\mathfrak m}
\newcommand{\eqdag}{\mathcal O^{!}}
\newcommand{\eps}{\epsilon}

\titlespacing*{\section}{0pt}{14pt plus 3pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt plus 2pt minus 1pt}{4pt}
\hypersetup{pdfsubject={Geometric generators and a family Floer kernel for all complex Grassmannians. Version 4.},bookmarksnumbered=true}
\begin{document}

\thispagestyle{plain}
{\fontsize{23}{26}\selectfont\bfseries\sffamily\color{ink}Monotone Lagrangians and mirror fibres\\[3pt]of Grassmannians\par}
\medskip
{\large\sffamily\color{teal}Anthony Andiles\par}
\medskip

{\small\sffamily\color{ink}Version 4 \enspace$\cdot$\enspace Preprint \enspace$\cdot$\enspace 19 December 2026\par}
\smallskip
{\small\textbf{Abstract.}
We construct a family Floer transform for every complex Grassmannian at \(q=1\). A single kernel identifies the split category of brane families with the split category of matrix factorizations over any affine base of finite type, including nonreduced bases. Its restriction to each cluster chart is represented by the torus with its tautological local system. The construction first detects the individual quantum characters using embedded monotone tori, a quaternionic Grassmannian and products of unitary groups. For the last type a family of upper triangular matrices lies in the mirror zero fibre. Its Koszul stabilization remembers the determinant holonomies. A lifting argument turns the infinitesimal comparison into an isomorphism of algebraic families. We compute the diagonal, the inverse transform and the least possible multiplicity of the periodic branes in the kernel.\par}

\section{Main results}\label{sec:main}

Let \(X=\G(k,n)\) parametrize complex \(k\)-planes in \(\C^n\), \(1\le k<n\). Put \(d=k(n-k)\). We use the invariant monotone form normalized by \([\omega]=c_1(TX)\), work over \(\C\) at \(q=1\), and write \(D^\pi\) for the split-closed triangulated envelope. Index the primitive quantum idempotents \(e_I\) by
\[
 \Omega_{k,n}=\{z\in\C:z^n=(-1)^{k-1}\},\quad I\subset\Omega_{k,n},\quad |I|=k.
\]
Write \(\lambda_I=n\sum_{z\in I}z\), \(N_\lambda=\#\{I:\lambda_I=\lambda\}\) and \(h(I)=|\{\xi\in\mu_n:\xi I=I\}|\), where \(\mu_n\) is the group of \(n\)-th roots of unity. A set is \emph{aperiodic} when \(h(I)=1\).
\begin{theorem}\label{thm:all}
For each \(\lambda\in\C\), the branes in the table below give a finite collection of embedded monotone spin Lagrangians in \(X\) with rank-one complex local systems of curvature \(m_0=\lambda\). For every \(I\) with \(\lambda_I=\lambda\) some object \(K\) in the collection satisfies \(\CO^0_K(e_I)\ne0\). The collection split-generates \(D^\pi\Fuk_\lambda(X)\). For the Grassmannian mirror potential \(W\) of \eqref{eq:W}, there are equivalences
\begin{equation}\label{eq:equivalence}
 \boxed{\displaystyle
 D^\pi\Fuk_\lambda(X)\ \simeq\
 \Perf_{\zz}(\Cl_d)^{\oplus N_\lambda}\ \simeq\
 D_{\rm sg}(W^{-1}(\lambda))^\pi .}
\end{equation}
Here \(\Cl_d\) is the complex Clifford algebra of a nondegenerate quadratic form, with \(d\) generators in odd degree. The categories are two-periodic and the empty sum is zero.
\end{theorem}
\begin{center}
\small\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}llp{.53\linewidth}@{}}
\toprule
\textbf{Order \(h(I)\)} & \textbf{Lagrangian} & \textbf{Local system}\\
\midrule
\(1\) & \((S^1)^d\) & Normalized seed values at the Fourier plane of \(I\).\\
Even & \(\G_{\mathbb H}(k/2,n/2)\) & One trivial system for all sets stable under negation.\\
Odd, \(h>1\) & \(U(h)^{d/h^2}\) & Determinant holonomies \eqref{eq:hol} from a seed for the set of \(h\)-th powers of the roots in \(I\).\\
\bottomrule
\end{tabular}
\end{center}
For odd \(h\) the object indexed by \(I\) detects only \(e_I\). The quaternionic brane detects every \(e_I\) of even stabilizer order simultaneously, with each acting as a distinct primitive projector. All nonzero fibres are generated by tori.

\clearpage

\subsection*{A single transform over the mirror}
Write \(\Y=\Y_{k,n}\) for the open subset of \(\G(k,n)\) on which all cyclic minors are nonzero, with the potential \(W\) of \eqref{eq:W}. Let \(R=\mathcal O(\Y)\). For \(S=\Spec B\) affine of finite type over \(\C\) and \(t\in B\), let \(\F_X^\pi(S,t)\) be the split pretriangulated category of fixed monotone spin branes with rank-one algebraic local systems and finite projective coefficient factorizations, of total curvature \(t\) (Section~\ref{sec:families}). Write
\[
 \B_{\Y}^\pi(S,t)=\mf^\pi(\Y\times S,W(y)-t(s)).
\]
Here \(\mf^\pi\) uses two-periodic, finite projective matrix factorizations and homotopy summands. At a point of the base the source is the split pretriangulated monotone Fukaya category at that curvature.

\begin{theorem}[Family transform]\label{th:main}
There is an object \(\K\in\F_X^\pi(\Y,W)\) whose covariant family Floer functor gives \(B\)-linear \(A_\infty\) quasi-equivalences
\begin{equation}\label{eq:fun}
 \boxed{\quad \Phi_{S,t}\colon\F_X^\pi(S,t)\longrightarrow\B_\Y^\pi(S,t),
 \qquad L\longmapsto \CF^*_{\Y\times S}(\K_y,L_s).\quad}
\end{equation}
The same kernel works for all \(S,t\). It commutes with arbitrary pullback up to natural homotopy equivalence and identifies the morphism factorizations even between different curvatures. The diagonal gives an explicit inverse by convolution. At a point the induced map on Hochschild cohomology identifies the quantum action with the Jacobian action, with the labels of \eqref{eq:label}.
\end{theorem}

\subsection*{What the kernel does}
Write \(\eqdag_Z\) for the Koszul factorization with the \emph{equations acting by exterior multiplication} (Section~\ref{sec:koszul}). This specifies the absolute shift. Let \(p_I\) be a critical Fourier plane. Set \(h=h(I)\), the order of its rotational stabilizer. For odd \(h\) write \(k=ha\), \(n=hb\), \(u=a(b-a)\), \(m=hu\) and \(f=(d-m)/2\). The case \(h=1\) is included.

\begin{theorem}[Geometric normalization]\label{th:geom}
The choices in Theorem~\ref{th:main} can be made with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On \(\Y_y\times \Y_z\) one has
\[
 \CF^*(\K_y,\K_z)\simeq\eqdag_{\Delta_\Y}
 \qquad\text{for the potential }W(y)-W(z).
\]
This is the dual of the quotient stabilization of the diagonal for the opposite potential, equivalently the quotient stabilization for this potential shifted by \(d\).
\item On every torus chart realized as in Theorem~\ref{thm:seed}, the restriction of \(\K\) is isomorphic to the torus with its tautological local system, with a consistent choice of parity. Thus \(\Phi\) restricts to localized Floer functors in the convention of Section~\ref{sec:smith}.
\item If \(k,n\) are even, the one quaternionic brane maps to \(\eqdag_{\Y^{\mu_2}}\). Its different quantum projectors are separated by the critical points in this fixed locus.
\item For each odd \(h>1\) and each scalar chart \(S\subset \Y_{a,b}\) used in Section~\ref{sec:matrix}, let \(\sG_h\) be the determinant local-system family on \(U(h)^u\). With \(\delta_h\) denoting repetition on the diagonal blocks,
\[
 \Phi_{S,0}(\sG_h)\simeq\eqdag_{Z_h|_S},\qquad
 \delta_h^*\K|_S\simeq \sG_h\otimes\Lambda^\bullet\C^{f}.
\]
The correspondence \(Z_h\subset \Y\times \Y_{a,b}\) is defined in Section~\ref{sec:triangle}. The exponent \(f\) is sharp.
\end{enumerate}
\end{theorem}

\clearpage

\subsection*{How the proof works}
The spectrum gives the values of \(c_1(TX)\), but several field factors can have the same value. The problem is to identify the individual characters of the closed--open map. We compute the action of the Chern classes of the dual tautological bundle. Together they determine the polynomial with root set \(I\). The categorical consequence is given in Section~\ref{sec:input}.

For \(h=1\), we first choose a cluster chart in which every coordinate of the Fourier plane is nonzero. Section~\ref{sec:cover} constructs such charts by reducing galleries of flags. Sections~\ref{sec:geometry} and~\ref{sec:uniform} realize the corresponding tori. A projective toric limit fixes the initial signs. At a single mutation we embed the local two-dimensional wall-crossing model times a torus chart into the complement of the cyclic divisors. A calibration in \(\G(2,4)\) determines the signs of the exchange, and the one-input closed--open equation at the least possible order transports the Chern class counts.

Every nontrivial stabilizer forces \(\lambda_I=0\). Section~\ref{sec:matrix} treats even stabilizers and constructs the Lagrangians for odd stabilizers by lifting the flag operations to matrices. Section~\ref{sec:fixed} computes the first Oh differential and the Chern class actions by localization. Section~\ref{sec:assembly} proves Theorem~\ref{thm:all}. The equivalence in \eqref{eq:equivalence} matches primitive factors, with choices of Morita equivalences on them.

The functorial issue is already visible for two systems with the same curvature. The function \(W\) alone cannot distinguish them. We use the full closed--open character to specify the mirror point and infinitesimal local systems to specify the tangent operators at that point. They have different roles in the construction.

For example, take \(S=\Y\), \(t=W\). The transform of the kernel itself must remember a diagonal, including its parity. Theorem~\ref{th:geom}(i) verifies this by a calculation in the category of factorizations of \(W(y)-W(z)\). Adjoining a free coordinate \(T\) and taking factorizations of \(W-T\) on \(\Y\times\mathbb A^1\) would give the zero category, since differentiation in \(T\) contracts the identity. The variable potential in Theorem~\ref{th:main} belongs to the test scheme.

The kernel \(\K\) in \eqref{eq:kernel} is an explicit homotopy summand of a finite direct sum of the branes of Theorem~\ref{thm:all} with coefficients. At a periodic point the universal family requires extra copies of the brane. Proposition~\ref{pr:sharp} proves a lower bound from the Hessian and shows that this kernel attains it.

Sections~\ref{sec:finput}--\ref{sec:pairing} construct the mirror objects and match tangent directions. Sections~\ref{sec:families}--\ref{sec:diag} construct the kernel and prove the equivalence. Sections~\ref{sec:jets}--\ref{sec:sharp} compare the geometric families and establish the multiplicity bound. Remark~\ref{rem:nonflat} shows why testing a family only at closed points would lose information.

Section~\ref{sec:four} treats four-planes. For \(\G(5,16)\), Section~\ref{sec:chart} gives a second route to generation using only the toric limit and the common chart. The explicit character calculation there also uses the marked counts. Sections~\ref{sec:periodexamples} and~\ref{sec:six} illustrate determinant systems and a zero fibre with all three kinds of brane.

\subsection*{Where the two parts meet}
Proposition~\ref{pr:geometry} collects the geometric conclusions used in the family construction. The first question is whether a brane sees the intended point. The second is how the brane moves when its holonomies change. Once the point is known, a separability projector pairs the brane with a matrix factorization. Matching first derivatives then identifies the resulting abstract summand with a geometric family on a chart. The proof of this last step works even for an isotropic subspace of the tangent Clifford space, as occurs for the determinant systems.

\clearpage
\begingroup\setlength{\parskip}{0pt}\tableofcontents\endgroup

\clearpage

\phantomsection\addcontentsline{toc}{section}{Guide to the geometric comparisons}
\subsection*{Guide to the geometric comparisons}
The passage from a signed disk count to a family of matrix factorizations requires four comparisons. We use one geometric polygon complex throughout and retain its positive-arity operations.

\begin{enumerate}[label=\arabic*.,leftmargin=1.65em]
\item \textbf{One quantum character.} In Lemma~\ref{lem:cap} we pair the actual zero-input closed--open cochain with a reverse cap at a boundary point. Interpolating on the resulting smooth disk computes the signed coefficient. The unital comparison fixes its absolute sign, even for a system with zero Floer cohomology. Lemma~\ref{lem:overlap} uses the two Floer ends of the compactified one-input domain interval. The limiting objects are cap--triangle compositions.
\item \textbf{The first differential.} Lemma~\ref{lem:ordinary} fixes the ordinary comparison by cycle caps. In Lemma~\ref{lem:firststrip} the unique simple divisor contact fixes the translation of a strip of order one. Stretching two Floer necks identifies the disk correspondence with the order-one term in that same strip differential. Its sign is common to all relative classes. Only the zero set of this operator enters the proof.
\item \textbf{Curvature and units.} Section~\ref{sec:coeff} converts the right-insertion signs to left tensor signs in all arities. The geometric category uses unit homotopies. Lemma~\ref{lem:bar} uses the full module Hom and gives a strictly unital enhancement over the coefficient ring without adjoining an odd homotopy-unit generator.
\item \textbf{Tangent directions and parity.} The conversion multiplies the derivative on a degree-zero input by \(\mathrm i\). Equations~\eqref{eq:tangnorm} and~\eqref{eq:vol} retain this factor in the differential and its \(d\)-th power in the comparison of traces. The change to the signs for localized functors in the literature is given in Section~\ref{sec:smith}.
\end{enumerate}

The analytic inputs are the ordinary monotone polygon operations, compactness and regular gluing at nondegenerate chord ends. Section~\ref{sec:mark} describes the end estimates and determinant conventions used with the extra constraints. The incidence and first-differential comparisons here are arguments of this paper. The homological algebra can be read separately from Proposition~\ref{pr:geometry} onward. For that reading one uses the geometric conclusions of that proposition together with the cycle-cap and unit normalizations above. The finite calculations at the end of the paper test algebraic identities and examples.

The split categories include homotopy retracts. Pullback applies to the factorizations and their homotopies. Remark~\ref{rem:nonflat} explains the distinction from pulling back their cohomology. The weak-unit test on page~\pageref{sec:weakinput} includes the coordinates and the counts by length.

\clearpage

\subsection*{Related work}
We use the mirror of Rietsch and Marsh--Rietsch \cite{MR,Karp}, the cluster structure of Scott \cite{Scott}, the dual charts and Newton--Okounkov bodies of Rietsch--Williams \cite{RW}, and the Grassmannian tori and generation results of Castronovo \cite{Cas,Exotic}. The connection between the deep locus and mirror symmetry is developed in \cite{CGSS}. Tang \cite[Theorem 1.1]{Tang} proves the stabilizer criterion for complex double Bott--Samelson varieties. We give a reduction using only shifts and two end deletions, needed here both over residue fields and for the matrix construction. For other cluster varieties the analogous stabilizer criterion can fail \cite{NS}.

Several special cases and ingredients appear in preprints by Long. These include quaternionic detection and two-planes \cite{LongH}, signed counts for terminal toric degenerations and plabic charts \cite{LongT}, unitary products in the zero fibre of \(\G(2p,4p)\) for odd primes \(p\) \cite{LongP}, three-planes and regular polygons \cite{LongG}, and four-planes in odd ambient dimension and certain prime powers \cite{LongF}. We give the details needed here and indicate the overlaps below. The general construction combines non-Pl\"ucker charts, the action of the individual Chern classes across charts and matrix lifts over arbitrary aperiodic scalar sets.

Cho--Hong--Lau construct localized functors \cite[Section 6.2 and Theorem 6.4]{CHL} and glue two of them given isomorphic deformation families on the overlap \cite[Theorem 4.7]{gluing}. Here the comparison on overlaps will follow from one representing object, without assuming such an isomorphism. Hong--Kim--Lau \cite[Sections 5--7 and 9]{HKL} construct immersed charts for Grassmannians of two-planes and treat the example \(\G(2,4)\). Smith \cite[Section 3.1]{Smith} gives the single-torus matrix factorization comparison. The generation problem for the cluster deep locus is discussed in \cite[Section 7]{CGSS}. Hlavinka \cite{Hlav} studies functoriality for open cluster models and their Weinstein mirrors, including operations on quivers. The question here concerns compact monotone Grassmannians, a nonconstant potential and families of curved objects.

The steps particular to this construction are the moving upper triangular correspondence, the identification of its residual Clifford vectors with the determinant deformations, and their use together with the fixed locus in one split Yoneda object. Graded separability, localization at isolated singularities and the underlying Koszul methods are standard. To distinguish the roles of the inputs, the abstract relative equivalence only needs generator algebras with matching orthogonal supports and the prescribed Clifford sizes. Identification with the actual holonomy families requires the stronger tangent calculation.

\section{Quantum characters, generation and mirror coordinates}\label{sec:input}
\subsection{The quantum and mirror labels}
Put \(r=n-k\), let \(S\) be tautological on \(X\), and set \(c_j=c_j(S^*)\). We write \(E_j(I)\) for the elementary symmetric functions, reserving \(e_I\) for idempotents. In the small quantum presentation the complete symmetric functions of degrees \(r+1,\ldots,n-1\) vanish and the one of degree \(n\) equals \((-1)^{k-1}\) at \(q=1\) \cite[Remark 3.3 and Lemma 3.7]{Rie}, \cite{Karp,Cas}. For each \(I\) the polynomial \(\prod_{z\in I}(1-zt)\) divides \(1-(-1)^{k-1}t^n\), with complementary factor of degree \(r\). Expansion of its reciprocal gives these relations at \(c_j=E_j(I)\). The resulting characters are distinct, and their number is \(\dim H^*(X)=\binom nk\). The Chinese remainder theorem therefore gives
\[
  \QH^*(X)\cong\prod_I\C,\qquad
  c_j\longmapsto(E_j(I))_I,\qquad c_1(TX)=n c_1.
\]
Write \(\QH_\lambda\) for the sum of the factors with \(\lambda_I=\lambda\).

For later use the primitive projectors can be written without diagonalizing the operator \(c_1(TX)\). In the quantum ring put \(C(t)=t^k-c_1t^{k-1}+\cdots+(-1)^kc_k\). Then
\begin{equation}\label{eq:prim}
       e_I=\prod_{z\in\Omega_{k,n}\setminus I}
             \frac{C(z)}{\prod_{u\in I}(z-u)} .
\end{equation}
On the field labelled by \(J\), the polynomial \(C(t)\) becomes \(\prod_{u\in J}(t-u)\). If \(J\ne I\) some \(z\in J\setminus I\) makes the numerator zero, while for \(J=I\) each ratio is one.

For the dual charts we use the conventions of Rietsch--Williams \cite{RW}. The primal variety is \(Y=\G(r,n)\), and the mirror is the open stratum of \(\G(k,n)\) where all cyclic Pl\"ucker coordinates are nonzero. The annihilator isomorphism followed by a unitary linear identification with the dual transfers the construction from \(Y\) to \(X\). It respects the Pl\"ucker polarization and the invariant form. The quotient \(Q\) of rank \(k\) on \(Y\) corresponds to \(S^*\) on \(X\).

Number columns from 0. Write \(\Delta_B\) for the minor in increasing column order and read intervals cyclically. At \(q=1\) the potential is
\begin{equation}\label{eq:W}
 W=\sum_{i\in\Z/n}\frac{\Delta_{[i,i+k-2]\cup\{i+k\}}}{\Delta_{[i,i+k-1]}}.
\end{equation}
The first interval is empty for \(k=1\). By the mirror theorem and the critical point calculation \cite[Proposition 9.2]{MR}, \cite[Theorem 3.3 and Corollary 3.12]{Karp}, \cite[Theorem 2.1]{Cas}, the critical planes are the row spans of
\[
 V_I=(z^\ell)_{z\in I,\ 0\le\ell<n}.
\]
Their values are \(\lambda_I\). In fact each summand in \eqref{eq:W} evaluates to \(E_1(I)\) by the alternant formula, with the wrap sign cancelled by \(z^n=(-1)^{k-1}\). The critical scheme is reduced since its coordinate ring is the semisimple quantum cohomology. Thus all critical points are Morse.

\subsection{The rectangular seed}\label{sec:grid}
Take \(A_0=\Delta_{[0,k-1]}\) and initially put
\begin{equation}\label{eq:grid}
 A_{ij}=\Delta_{\{0,\ldots,k-i-1\}\cup\{k-i+j,\ldots,k+j-1\}},
 \qquad 1\le i\le k,\quad 1\le j\le r .
\end{equation}
The first set is empty at \(i=k\). Slot \(r(i-1)+j\) carries the rectangle of width \(i\) and height \(j\). It is mutable exactly for \(i<k,\ j<r\). The quiver has arrows increasing one index by one, diagonal arrows decreasing both by one, and \(0\to1\). Arrows between frozen vertices may be ignored. We retain homogeneous degrees when needed. Otherwise we normalize a degree-\(l\) slot by dividing by \(A_0^l\), and use the same symbols in this normalization. The remaining \(d\) mirror coordinates are the \(\mathcal A\)-coordinates, dual to the primal network or \(\mathcal X\)-coordinates. For a seed \(s\) denote the Laurent expression of \eqref{eq:W} by \(W_s\).

Put \(x_{ij}=A_{ij}/A_{i-1,j-1}\), using \(A_{0j}=A_{i0}=A_0\). The rectangular expression \cite[Proposition 10.5]{RW} is
\begin{equation}\label{eq:gridW}
 W_{\rm rec}=x_{11}+x_{kr}^{-1}+
 \sum_{i=2}^{k}\sum_{j=1}^{r}\frac{x_{ij}}{x_{i-1,j}}+
 \sum_{i=1}^{k}\sum_{j=2}^{r}\frac{x_{ij}}{x_{i,j-1}} .
\end{equation}
These \(x_{ij}\) are monomials in mirror coordinates. We use uppercase \(X_{ij}\) for the primal coordinates. When \(k=1\) or \(r=1\) the grid is a chain and there are no exchanges. The coordinates and potential then reduce to the usual projective-space expressions, with the cyclic complement itself a torus.

\subsection{From detection to split-generation}\label{sec:cardy}
Curvatures are scalar labels. In the strictly unital module model of Section~\ref{sec:modules} the corresponding nullary term is the scalar times the identity. Branes use the orientation grading and spin structures, with zero background class. Disk weights use positive boundary holonomy. With the convention of inverse parallel transport dualize the stated systems \cite[Remark 3.5.4]{Sym}. We use the proper monotone Fukaya category of compact oriented spin branes with rank-one local systems, at a fixed scalar curvature, with the common curvature terms removed. Shifts and idempotents are allowed in its split pretriangulated envelope. The curved extension for mixed inputs will be specified in Section~\ref{sec:coeff}. The condition on the images of fundamental groups in \cite[Remark 1.8]{Smith} holds since \(X\) is simply connected.

\paragraph{Branes and finite lists.}
We use the abelian double cover recording the orientation of a Lagrangian plane, as allowed in \cite[Definitions 2.1--2.2 and Remark 2.2]{She}. The orientation gives the lift, and the spin structure gives the relative spin data. To check monotonicity in relative homology, represent the boundary of \(\beta\in H_2(X,L;\Z)\) by a sum of oriented loops. Fill them by disks in \(X\). Subtracting their relative classes leaves, by exactness, a class from \(H_2(X;\Z)\), which is spherical by simple connectivity and Hurewicz. On such a class the Maslov index is twice the Chern number. Thus the disk tests below and \([\omega]=c_1(X)\) on spheres prove \([\omega]=\mu/2\) on the full relative group.

The monotone polygon construction is used on finite lists. Fix the object data, then the ordered pair data, then the data for each labelled tuple in increasing arity relative to the previously fixed faces. Choices for different new tuples are separate. The regularity conditions on each choice involve a fixed finite tuple and at most countably many index and class tests. Varying the coefficients on a brane uses the same polygon counts. A generation test takes the proposed finite list of generators and one additional object at a time. In particular no simultaneous residual-set assertion over an uncountable collection of tests on a single datum is needed. We use the stated monotone duality and generation results cited below as inputs.

When using the Oh spectral sequence we first record Maslov index \(jN_L\) by \(T^j\), with \(T\) a Laurent variable of degree the minimal Maslov number \(N_L\) \cite[Section 4.1]{Sym}. The local-system weights are already complex numbers. One can cancel the ordinary Morse differential first. The transfer series for the positive-order corrections is finite, since a correction followed by the Morse contracting homotopy lowers ordinary degree by at least \(N_L\). On cohomology the first nonzero transferred differential would induce the corresponding page differential. Thus collapse at the first page gives zero transferred differential, and acyclicity of the first page with its differential \(d_1\) gives a contraction. These conclusions survive setting \(T=1\). This justifies using the filtered calculations at \(q=1\).

For \(K=(L,\rho)\) put \(A_K=\HF^*(K,K)\), \(f_K=\CO^0_K\), and call the set of \(I\) such that \(f_K(e_I)\ne0\) its support. The map \(f_K\) is a unital homomorphism to the even centre, and \(f_K(c_1(TX))=m_0(K)1_K\). The quantum actions at the two ends of a morphism agree on cohomology by the one-input closed--open equation. In particular objects of disjoint support are orthogonal.

\begin{lemma}\label{lem:cat}
If the union of the supports of a finite collection at \(\lambda\) is the full set of \(I\) with \(\lambda_I=\lambda\), it split-generates \(D^\pi\Fuk_\lambda(X)\). Each nonzero block \(f_K(e_I)A_K\) is a simple superalgebra of graded Morita type \(\Cl_d\). Orthogonal branes have disjoint support.
\end{lemma}
\begin{proof}
The product of the length-zero maps is injective on \(\QH_\lambda\), since the kernel is an ideal and contains no primitive idempotent. The map factors through Hochschild cohomology of the full subcategory. The monotone generation criterion \cite[Corollary 2.18]{She} applies. Equivalently the open--closed image contains the unit of the summand.

We include the algebra argument, following the use of the annulus in \cite[Section 6]{LongP} and \cite[Lemma 3]{LongG}. Denote by \(g_K\) the open--closed map on length-zero cycles and by \(\langle\, ,\,\rangle\) the quantum pairing. The weak proper Calabi--Yau trace \(\tau(a)=\langle g_K(a),1\rangle\) induces a perfect graded cyclic pairing \(\tau(ab)\) of parity \(d\). The module and adjunction identities give
\[
 \langle g_K(a),q\rangle=\tau(f_K(q)a),\qquad
 g_K(a)=\frac{\tau(a)}{\langle e_I,e_I\rangle} e_I
 \quad\text{if }a\in A_I:= f_K(e_I) A_K .
\]
Indeed on a length-zero chain the cap action only uses the zero-input term, and quantum inputs are even \cite[Lemma 2.4 and Proposition 2.6]{She}, \cite[Section 2]{Smith}. The fields pair orthogonally and each restriction is nondegenerate. The trace pairing on \(A_I\) is therefore perfect as well.

The annulus identity \cite[Remark 2.9 and Lemma 2.15]{She} expresses \(f_Kg_K\) on such a chain, up to sign, as the zero-input coproduct followed by composition. The coproduct is an outer bimodule map of degree \(d\) on cohomology by the two one-sided bimodule equations. Hence \(f_Kg_K\) preserves every graded two-sided ideal of \(A_K\). In fact, computing the coproduct of \(a=a1_K\) by acting on the coproduct of the unit puts \(a\) in each summand of the composition. If \(J\subset A_I\) is such an ideal and \(0\ne a\in J\) is homogeneous, choose \(b\in A_I\) with \(\tau(ab)\ne0\). Then \(f_Kg_K(ab)\in J\) is a nonzero multiple of \(f_K(e_I)\), so \(J=A_I\). For two orthogonal objects the mixed version factors through their zero morphism cohomology. A shared \(I\) would contradict the displayed formula applied to an element of nonzero trace.

There is a useful strengthening of the generation assertion here. Every object at this curvature is already a retract of a finite sum of shifts of the chosen objects. To see this without making any inference from a dimension count, for each \(I\) choose \(K\) with \(f_K(e_I)\ne0\). By the perfect pairing choose a homogeneous \(a_I\in A_I\) of parity \(d\) and normalize it so that \(g_K(a_I)=e_I\). Apply the length-zero annulus identity with output on an arbitrary object \(L\) at this curvature. It writes \(f_L(e_I)\) as a sum of composites
\[
        L\longrightarrow K[\epsilon]\longrightarrow L
        \qquad(\epsilon\in\zz).
\]
Indeed the length-zero term of the bimodule coproduct has just the two morphism factors, and there are no additional bar entries on which a higher product could act. The two parities in each composite agree since the output is even. Absorb the signs in the arrows. Summing gives \(1_L\) because \(\sum_{\lambda_I=\lambda}e_I\) acts as the unit. This proves the retract assertion for geometric objects and hence split-generation. It uses only the length-zero case of the same annulus calculation, and also explains why two orthogonal branes cannot see the same field.

The ordinary radical is grading-invariant, hence zero. The grading involution acts transitively on the ordinary simple factors of \(A_I\). If there is one factor, the involution is inner and the result is an endomorphism superalgebra of a graded vector space. If there are two, it exchanges them and the algebra is a matrix algebra tensored with \(\Cl_1\). A nonzero cyclic supertrace is even in the first case and odd in the second, as follows by testing on matrix units. This gives exactly the graded Morita type of \(\Cl_d\). Graded separability gives intrinsic formality by vanishing of higher Hochschild cohomology, as in \cite[Corollary 6.4]{She}. This also applies to a finite product of the blocks.
\end{proof}

\section{Finding a chart for every aperiodic set}\label{sec:cover}
A point is called deep if no seed has all its variables nonzero there. For double Bott--Samelson varieties the equality of the deep and stabilizer loci over \(\C\) is Tang's theorem \cite[Theorem 1.1]{Tang}. The Grassmannian identification is described in the proof of \cite[Corollary 4.44]{CGSS}. For the later matrix construction we need a particular sequence of charts, including how all frozen factors transform. We give a constructive proof using both ends of a gallery. Its arithmetic version supplies short certificates even at points where intermediate exchange denominators vanish.

\subsection{A shortening criterion}
Let \(\gamma=i_1\cdots i_m\) be a word in the positive braid generators on \(N\) strands, using \(i\) to denote \(\sigma_i\). Put
\[
  B_i(a)|_{\{i,i+1\}}=\begin{pmatrix}a&-1\\1&0\end{pmatrix},\qquad
  G=B_{i_1}(a_1)\cdots B_{i_m}(a_m).
\]
The matrices are identity elsewhere. The space \(\mathrm{BS}(\gamma)\) consists of the lists \(a\) for which \(G=LU\), with \(L\) lower unitriangular and \(U\) invertible upper triangular. Equivalently, all the leading principal minors are nonzero. It has a gallery description. Let \(E\) be the opposite coordinate flag, let \(F_0\) be the standard flag, and let \(F_j\) be the flag of the first \(j\) matrix factors multiplied in order, using the spans of initial columns. Then \(F_{j-1}\) and \(F_j\) differ just in dimension \(i_j\) and \(F_m\) is opposite \(E\). When either initial flag is changed, we normalize the opposite pair by a basis change, unique up to diagonal scaling.

Call the gallery free if the only simultaneous linear automorphisms of \(E,F_0,\ldots,F_m\) are scalars. This condition has a simple description. Give strands labels at the start and swap them at each letter, including those with parameter zero. Join the two labels meeting at a letter whenever its parameter is nonzero. Freeness is connectivity of the resulting graph on \(N\) labels. Indeed a diagonal matrix passes through \(B_i(a)\) by swapping its two diagonal entries, with the condition that the entries agree if \(a\ne0\). These conditions are necessary to fix the successive flags. The final list of diagonal entries must equal the initial list, since the leading principal minors of \(G\) are nonzero. In particular the entries of any stabilizing diagonal matrix are constant on cycles of \(w=s_{i_1}\cdots s_{i_m}\), where \(s_i=(i,i+1)\). See also \cite[Lemmas 4.23 and 4.37]{CGSS}.

\subsection{Explicit mutations for the shortening operations}\label{sec:operations}
We give a direct verification, which will also produce the product coordinates used for odd periods. In the chamber seed of \cite[Section 4.7]{CGSS}, \(C_l\) is the leading principal minor of size \(i_l\) of the prefix ending at \(l\). The last occurrence of each colour is frozen. Denote the last minor of colour \(i\) strictly before \(l\) by \(C_{i,<l}\), using 1 if absent, also for colours outside the range. Put
\[
                N_{i,l}=C_{i-1,<l}\,C_{i+1,<l}.
\]
Use the quiver convention in which consecutive equal colours have arrows from earlier to later. If \(l'\) is the next occurrence of colour \(i=i_l\), the product of outgoing variables divided by the product of incoming ones is
\begin{equation}\label{eq:ratio}
                 y_l=\frac{C_{l'}N_{i,l}}{C_{i,<l}N_{i,l'}} .
\end{equation}
This is the chamber quiver rule after cancelling the neighbours that did not change. Our chamber ratios are outgoing divided by incoming. Section~\ref{sec:compute} explains the inversion when comparing them with the network coordinates. The nonzero chamber minors are indeed torus coordinates on their common open set. Given the preceding letters and the upper factor of the prefix, the next chamber minor is
\(C_{i,<l}(a_l+U_{i,i+1}/U_{ii})\), so these coordinates invert recursively.

\begin{lemma}\label{lem:shorten}
The following operations respect the chamber charts.
\begin{enumerate}
\item If \(F_1\) is opposite \(E\), one can drop \(F_0\). If \(F_{m-1}\) is opposite \(E\), one can drop \(F_m\). In either case a deep point maps to a deep point on the shorter word.
\item For \(i=i_1,\ a=a_1\), one can shift to the word \(i_2\cdots i_m i\) by
\[
 (a,a_2,\ldots,a_m)\longmapsto
       (a_2,\ldots,a_m,a'),\qquad a'=-U_{i,i+1}/U_{ii}.
\]
This preserves deepness and freeness. In the original frame the new reference flag is \(E'=B_i(a)E\), the retained flags are \(F_1,\ldots,F_m\), and the new last flag is the flag of \(GB_i(a')\).
\end{enumerate}
\end{lemma}

\begin{proof}
For the related contraction and rotation operations see \cite[Lemmas 4.16 and 4.18, Definition 4.17 and Corollary 4.19]{CGSS} and \cite[Theorem 5.31]{Braid}. We verify the coordinate statements from the chamber rule, including the frozen factors.

\textbf{Deletions.} For a first deletion use \(A=a_1=C_1\ne0\) as extra coordinate. Factor
\[
 B_i(A)=L_0\begin{pmatrix} A&-1\\0&A^{-1}\end{pmatrix}_{i,i+1},
 \qquad L_0=1+A^{-1}e_{i+1,i},
\]
where \(e_{uv}\) denotes a matrix unit, and move the upper triangular factor to the right through the remaining letters by upper triangular elimination. The new letter parameters describe the shorter gallery in the \(L_0\) frame. This gives a product with \(\C^*\), since an upper factor acts on a letter of colour \(j\) by the invertible affine transformation \(z\mapsto (U_{jj}z+U_{j,j+1})/U_{j+1,j+1}\), swapping the two diagonal entries in the upper factor passed to the right.

Each remaining chamber minor equals its shorter minor times a power of \(A\). To find the powers start with the vector of diagonal exponents \(e_i-e_{i+1}\) and swap entries at successive letters of the shorter word. The power at a letter of colour \(j\) is the sum \(s_j\) of the first \(j\) entries just after the swap, by taking a leading determinant of the lower, shorter and upper factors. Initially \(s_i=1\) and all other sums are zero. A swap at \(j\) replaces only \(s_j\), by \(s_{j-1}+s_{j+1}-s_j\). Substitution in \eqref{eq:ratio} gives exponent zero in each remaining mutable ratio, and \(-1\) in \(y_1\) when the first letter is mutable.

For a last deletion let \(i=i_m\) and write the prefix as \(R=L^R U^R\), with upper block on \(i,i+1\) equal to \(\left(\begin{smallmatrix}H&T\\0&K\end{smallmatrix}\right)\). The extra coordinate is \(B=a_m+H^{-1}T\), since \(C_m=C_{i,<m}B\). This gives another product with \(\C^*\), with the original prefix as shorter gallery. The shorter mutable ratios are unchanged, and the extra mutable ratio at the last earlier occurrence of \(i\), when present, contains \(B\) to power one.

In both cases the longer seed variables are invertible monomials in shorter variables and the extra coordinate, with a monomial inverse. The shorter mutable ratios agree. This persists under any sequence of mutations at shorter mutable slots. Indeed equal exchange ratios imply that the two terms of the new exchange have the same extra monomial factor. The mutable ratios transform by the ordinary ratio rule, and the additional mutable ratio, when present, retains its indicated extra power. Thus the inverse image of a shorter seed torus on this product open set is a seed torus. This proves the assertion about deepness.

To clarify the iteration with frozen coefficients, the slot at the deleted end or at the last surviving occurrence of its colour is no longer among the slots being mutated. Initially each shorter mutable variable is the corresponding longer variable times a monomial in the variables held fixed, and every shorter frozen variable uses only slots held fixed. The matrix on these fixed slots, including the extra parameter, is unimodular by the displayed product formulas. Equality of mutable ratios then implies equality of the submatrices on the slots still allowed to mutate, by taking the exponents there. At an allowed exchange the two numerator monomials differ from the corresponding longer ones by the \emph{same} Laurent monomial in the held slots. The new variables therefore have the same property. The ratio mutation uses only the current ratios and the indicated submatrix, so equality of the ratios persists. The extra row transforms by multiplying by powers of shorter ratios and of one plus such ratios, which have no extra parameter. In particular its power in the extra parameter is unchanged. The same reasoning after the frozen change in \eqref{eq:shift} justifies iterating shifts. These are identities of rational functions, never a prescription to divide by a vanishing chamber value at the given point.

\textbf{Shift on flags.} The new matrix is \(B_i(a)^{-1}GB_i(a')\). After elimination in positions \(1,\ldots,i-1\), the old and new blocks are
\[
  \begin{pmatrix}H&T\\ PH&PT+K\end{pmatrix},\qquad
  \begin{pmatrix}K&-PH\\aK&H-aPH\end{pmatrix},
       \qquad a'=-H^{-1}T .
\]
Thus the new pivots are \(K,H\), the other leading minors are unchanged and \(a\) is recovered as the new lower factor's entry at \((i+1,i)\). Reversing this computation gives an isomorphism. The reference flag \(E'\) is the unique neighbour of \(E\) in dimension \(N-i\) failing to be opposite \(F_0\). The last flag \(F_{m+1}\) is the unique neighbour of \(F_m\) in dimension \(i\) failing to be opposite \(E\), by the vanishing of \(Ha'+T\). Conversely \(E\) is the unique neighbour of \(E'\) of that type failing to be opposite \(F_{m+1}\), and \(F_0\) is the unique such neighbour of \(F_1\) in dimension \(i\) failing to be opposite \(E'\). This proves preservation of freeness.

\textbf{Shift on seeds.} List the occurrences of the first colour \(i\) as
\(1=l_1<\cdots<l_t\). Set \(X_p=C_{l_p}\), \(X_0=1\), \(N_0=1\), \(N_p=N_{i,l_{p+1}}\) for \(1\le p<t\), \(N_t=N_{i,m+1}\). Here \(X_p\) denotes a chamber minor only within this calculation. Other colours keep their variables on shifting. The new colour-\(i\) chambers, in order, are
\begin{equation}\label{eq:shift}
 \bar X_0=1,\qquad
 \bar X_p=\frac{X_{p+1}\bar X_{p-1}+N_p}{X_p}\quad(1\le p<t),
 \qquad \bar X_t=N_t/X_t .
\end{equation}
Indeed in a prefix ending at \(l_{p+1}\), left multiplication by \(B_i(a)^{-1}\) multiplies the leading minor of size \(i\) by the prefix lower entry \(L_{i+1,i}\). This entry increases by \(N_{q-1}/(X_{q-1}X_q)\) at \(l_q\), and is unchanged at other colours, by one step of elimination. Summing gives \eqref{eq:shift}. The last formula is the pivot swap above. These rational identities can be checked on the dense chamber torus.

Mutate the old slots \(l_1,\ldots,l_{t-1}\) successively. Just before step \(p\) its ratio is
\[
                   Y_p=X_{p+1}\bar X_{p-1}/N_p.
\]
For \(p=1\) this is \eqref{eq:ratio}. The preceding step multiplies the next ratio by \(1+Y_{p-1}=X_{p-1}\bar X_{p-1}/N_{p-1}\), giving the formula by induction. No earlier step changes that next ratio. The two monomials have disjoint support. These are exactly the exchanges in \eqref{eq:shift}. The final change \(\bar X_t=N_t/X_t\) is monomial on frozen variables.

We check the other ratios to justify iteration. A mutated ratio \(Y_p\) inverts and, if \(p+1<t\), is multiplied by \(1+Y_{p+1}\) at the next step. This gives \(\bar X_{p+1} N_p/(\bar X_{p-1} N_{p+1})\), also for \(p=t-1\) by the last frozen formula. For a mutable letter of adjacent colour let \(g,d\) count the occurrences of \(i\) before that letter and before its next occurrence. Its ratio contains \(X_g/X_d\). The steps \(g\le p<d\) multiply it by
\(Y_p/(1+Y_p)=X_{p+1}\bar X_{p-1}/(X_p\bar X_p)\), replacing this factor by \(\bar X_{g-1}/\bar X_{d-1}\). All other steps leave it unchanged. Nonadjacent colours are unaffected. This is precisely the shifted chamber rule. Thus the shift identifies the atlases in both directions, by the same exchange-ratio argument as for deletions. The calculation includes \(t=1\), when only the frozen change is required.
\end{proof}

\subsection{The free locus}
\begin{theorem}\label{thm:braid}
Every free gallery on \(N\) strands admits a sequence of shifts and end deletions through free galleries ending in a word containing each of the \(N-1\) generators exactly once. In particular every free complex point of \(\mathrm{BS}(\gamma)\) lies in a cluster torus.
\end{theorem}
\begin{proof}
Call a free point reducible if it has such a sequence. For a terminal word all variables are frozen and nonzero, and Lemma~\ref{lem:shorten} pulls the resulting torus back through the operations. For reducibility itself the argument works over any field with at least two distinct nonzero scalars.

Suppose there is a nonreducible free point of shortest word length, with \(N\) fixed. The case \(N=1\) is immediate. Call letters with nonzero parameter active. Freeness requires at least \(N-1\) active letters. All forward shifts are again shortest counterexamples.

Bring an active letter to the front, so \(a\ne0\). The first deletion is possible, as \(F_1\) is opposite \(E\). The shortened gallery must have a nonscalar automorphism by minimality. In the frame of
\[
                   L_0=1+a^{-1}e_{i+1,i},
\]
where \(e_{uv}\) denotes a matrix unit, \(F_1,E\) are standard and opposite. The automorphism is diagonal in this frame, with entries \(t_i\ne t_{i+1}\), since equality would make it preserve \(F_0\) too. Its entries are constant on cycles of \(s_iw\). Thus \(i,i+1\) belong to the same cycle of \(w\), as otherwise left multiplication by \(s_i\) would join their cycles. The permutation after shifting a prefix is conjugate to \(w\) by the prefix permutation. Since shifting keeps all subsequent parameters, every active letter in the original word therefore joins labels in the same cycle of \(w\). Connectivity implies that \(w\) is an \(N\)-cycle.

Still at an active first letter, the lower unitriangular representative of \(F_m\) in the \(L_0\) frame is \(L_0^{-1}L\). It commutes with the stabilizing diagonal by uniqueness, so its \((i+1,i)\) entry is zero. Hence
\[
                      L_{i+1,i}=1/a.
\]
For any first letter, \(F_m\) is opposite \(E'=B_i(a)E\) precisely when \(L_{i+1,i}\ne0\), as is seen by swapping the two rows for the leading-minor test. In that event shift once and drop the last flag. The remaining word has matrix \(R=B_{i_2}(a_2)\cdots B_{i_m}(a_m)\), in the \(B_i(a)\) frame. It has an LU factorization and the shortened point has a nonscalar stabilizing diagonal. Since \(s_iw\) has two cycles, separating \(i,i+1\), the diagonal takes different values on them. Both triangular factors \(L^R,U^R\) of \(R\) commute with it. In particular \(L^R_{i+1,i}=U^R_{i,i+1}=0\). Eliminating the first \(i-1\) columns in \(G=B_i(a)R\) gives
\[
             U_{ii}=aU^R_{ii},\qquad U_{i,i+1}=-U^R_{i+1,i+1}.
\]
Thus \(a\ne0\) and \(a'\ne0\). This proves that active first letters stay active on shifting, and that an inactive first letter has \(L_{i+1,i}=0\).

Choose a shift maximizing the number of active letters among all forward shifts. From this point on the active pattern is periodic of period \(m\), because this number can never decrease. In particular, at every cut where the first letter is inactive we have
\begin{equation}\label{eq:zero-pair}
                 L_{i+1,i}=U_{i,i+1}=0 .
\end{equation}
The matrices in this equation are those at that cut.

\medskip
\textbf{A tree obtained from the periodic pattern.}
Draw the \(m\) letters on a cylinder by joining equal positions at the two ends. Trace new paths by \emph{swapping at inactive letters and staying in position at active letters}. Make a graph whose vertices are the resulting closed paths, with one edge at each active letter joining the two paths there. It is connected, since swapping also at the active letters gives one cycle. Every edge is a bridge. Indeed cut at its active letter. The stabilizing diagonal just constructed for \(R\) gives two distinct colours at the positions of that letter. The colours propagate across the remainder, return to their original positions and agree at every other active letter. They therefore colour the closed paths, separating the ends of the chosen edge and agreeing across all other edges. This proves the bridge assertion, including exclusion of loops.

In more detail, at the chosen edge the paths \emph{stay} in their positions, so the two distinct values at its ends match up across the cut. Away from it an inactive crossing swaps the values along with the paths. At any other active crossing the values agree, so the two rules for continuing paths give the same colouring.

The graph is thus a tree with at most \(N\) vertices, since each path crosses a cut at least once. There are at least \(N-1\) active letters, so it has exactly \(N\) vertices, \(N-1\) edges and each path returns after one period. We now refer to the vertices as paths. Their order at a cut is their order in positions \(1,\ldots,N\).

\medskip
\textbf{Minors read on the tree.}
At any cut, expand a minor of \(G\) by Cauchy--Binet through its \(m\) factors, starting at the row subset and ending at the column subset. Regard the selected positions as occupied. An inactive letter forces the occupancy to follow the paths, up to a nonzero sign. At an active letter the choices are as follows.
\begin{itemize}
\item Occupancy of neither or both paths persists with coefficient 1.
\item A single occupation can transfer in either direction with coefficient \(\pm1\).
\item A single occupation can stay on the upper path (smaller position) with coefficient the nonzero parameter. It cannot stay on the lower path.
\end{itemize}
The transfers are forced by the initial and final subsets. Removing an edge of the tree and comparing the two occupancy totals on one side determines the net transfer at that edge, which is available just once. Consequently any feasible prescription has nonzero minor, with exactly one contributing term.

In a leading principal minor there are no transfers. All these minors are nonzero. Thus for each active edge its upper path at the active letter precedes its lower path at the cut. Otherwise a prefix would contain the lower alone. This holds at every cut, so the relative order of the ends of any tree edge never changes.

\medskip
\textbf{Excluding a branch.}
Suppose some path \(C\) has at least two neighbours below it. Each must be immediately adjacent to \(C\) at its own active letter. Thus the nearest among these neighbours must change during the period. At such a change two neighbours \(A,B\) swap at an inactive letter, with no neighbour of \(C\) strictly between \(C\) and the pair. Cut just before that swap. Let its positions be \(i,i+1\), let \(P=[1,i-1]\), and consider the two minors with row and column sets \(P\cup\{A\},P\cup\{B\}\) in either order, identifying paths with their positions at this cut. Both minors vanish by \eqref{eq:zero-pair}, since they are the leading minor of size \(i\) times \(U_{i,i+1}/U_{ii}\) or \(L_{i+1,i}\).

In fact one of them is nonzero. Of the two edges from \(C\) to the pair, let \(CX\) occur first, \(CY\) second, starting at the cut. Start with \(P\cup\{Y\}\), transfer from \(C\) to \(X\), then from \(Y\) to \(C\), and make no other transfers. This is feasible. While \(C\) is vacant, all its other neighbours below are vacant. Every other neighbour above either member of the pair is occupied and every other neighbour below it is vacant, by adjacency at the cut and the fixed orders along edges. The remaining occupations obey the prefix rule. This contradicts vanishing. If \(C\) has two neighbours above instead, take the nearest pair that exchanges places. Now \(C\) starts vacant. Transfer from \(X\) to \(C\) then from \(C\) to \(Y\). While \(C\) is occupied, all its other neighbours above are occupied, giving the same contradiction.

Thus each path has at most one neighbour on either side. The tree is a chain with its order fixed from one end to the other. No inactive swap is possible. Hence \(m=N-1\). Since \(w\) is an \(N\)-cycle, every generator occurs, so each occurs just once. In the chamber seed every variable is frozen and nonzero. The gallery was already terminal, a contradiction.
\end{proof}

\subsection{Passage to the Grassmannian}
For precision we recall the seed identification in this special case. Take \(N=n\) and the word with letters
\[
                 r+i-j,\qquad i=1,\ldots,k,\quad j=1,\ldots,r
\]
in lexicographic order of \((i,j)\). In \(G\) the first \(k\) columns have form \(\binom{M}{1_k}\) with \(M\) an arbitrary \(r\times k\) matrix, and the other columns are the first \(r\) coordinate vectors multiplied by \((-1)^k\). Indeed the \(i\)-th group moves the coordinate vector \(e_{r+i}\) up through the \(r\) remaining coordinate vectors, adding independent multiples of them. Reverse the order of ambient coordinates in the first \(k\) columns and take the plane they span.

The chamber minor at \((i,j)\) is the leading minor of size \(r+i-j\) of the prefix through that letter. In the unreversed plane its row set is
\[
              [r-j+1,r+i-j]\ \cup\ [r+i+1,n].
\]
Indeed, the first \(i-1\) columns are complete, followed in the prefix minor by \((-1)^{i-1}e_1,\ldots,(-1)^{i-1}e_{r-j}\) and the partly formed \(i\)-th column. Finishing it adds only multiples of those coordinate columns. Expanding, the sign from moving the coordinate columns to the front cancels their signs. After reversal and normalization by the first \(k\) rows these are precisely the rectangle minors, with zero-based indices as in \eqref{eq:grid}. The last occurrence of each generator gives its final leading principal minor, hence the open conditions are exactly nonvanishing of all cyclic minors. The chamber quiver rule of \cite[Section 4.7]{CGSS} gives the rectangle quiver up to global reversal. Indeed consecutive equal letters give \((i,j)\to(i+1,j+1)\) and between them the adjacent colours give arrows from \((i+1,j)\) and \((i,j+1)\) into \((i,j)\), ignoring frozen-frozen arrows. This proves the cluster identification in the normalization being used. The diagonal actions agree up to reversing coordinates, since a diagonal rescaling simply renormalizes the last \(k\) rows of the column frame.

It follows that every plane in the open stratum with trivial projective diagonal stabilizer is in a seed. The converse holds because each variable is homogeneous for the column torus, whose action is faithful modulo scalars. An element fixing a point with all variables nonzero acts trivially on every normalized seed coordinate, hence on the function field. The action on the Grassmannian is faithful modulo scalars, since an operator fixing all \(k\)-planes fixes every line by taking intersections. This proves the needed coverage criterion.

\subsection{The Fourier test}\label{sec:fouriertest}
A direct Fourier test works over \(\C\) and over any field containing the required distinct roots, of characteristic prime to \(2n\). Let \(\xi\) be a primitive \(n\)-th root. Write the entries of a diagonal operator as
\(d_\ell=\sum_{t=0}^{n-1}b_t\xi^{t\ell}\).
On the row \(v_z=(1,z,\ldots,z^{n-1})\) its action is
\[
                        v_z\longmapsto\sum_t b_t v_{\xi^t z}.
\]
Since all \(n\) rows in the root torsor form a basis, the span belonging to \(I\) is preserved precisely when every \(t\) with \(b_t\ne0\) stabilizes \(I\) by multiplication by \(\xi^t\). A nonzero period itself gives a nonscalar invertible diagonal stabilizer. By Section~\ref{sec:cover}, a Fourier point belongs to a seed if and only if its root set is aperiodic.

The algorithm can use a residue field. Choose a prime \(p\equiv1\bmod 2n\) and reduce via an element of order \(2n\). Try either deletion when its transversality and connectivity tests succeed, shifting if neither works. The proof of Theorem~\ref{thm:braid} uses only field operations and the two-colour test (one can use distinct nonzero scalars). It also gives a bound for the deterministic rule. At length \(m>N-1\), suppose neither deletion with free result occurs during \(m\) successive cuts. Applying the first-deletion argument to each active letter of the initial word shows that the permutation is one cycle, a property preserved by further shifts. At any subsequent cut the two-deletion argument uses only that cut and the next. While the rule keeps shifting, the active count cannot decrease. There are at most \(m\) strict increases, and \(m\) consecutive shifts without increase give the tree contradiction. Thus \(m(m+2)+2\) iterations more than suffice before a deletion. A successful path lifts to characteristic zero since all its divisions are by nonzero residues and all its connectivity witnesses are nonzero entries. The accompanying \texttt{gallery.py} implements this reduction. Section~\ref{sec:compute} gives the actual mutation slots and determinant coordinates, also implemented in \texttt{charts.py}.

In particular \(V_I\) lies in some cluster chart exactly when \(h(I)=1\). A nontrivial stabilizer has order dividing both \(k\) and \(n\) and forces \(\lambda_I=0\) by summing its orbits. The converse fails in general.

\section{A disk count for a normal toric limit}\label{sec:geometry}

The argument is related to the Newton polytope theorem of Galkin--Mikhalkin \cite[Theorem 1 and Remark 4.3]{GM} and the transport of basic disks in \cite[proof of Proposition 3.13]{CKKP}. Compare also the small-resolution construction for Grassmannians in \cite{Exotic}. Here we give the area computation directly using the projective polarization. This lets us include contacts with all toric strata and keep track of signs. Lattices of one-parameter subgroups and characters are denoted by \(N\) and \(M=N^\vee\). Long \cite[Theorem 1]{LongT} proves a signed toric limit theorem in this setting and applies it to plabic charts. We include a compactness proof, as the special fibres used here may be singular and the final example uses a non-Pl\"ucker chart.

\begin{lemma}\label{lem:limit}
Suppose a smooth simply connected polarized \(d\)-fold \(Y\) with minimal Chern number \(>1\) has a projective flat degeneration, trivial over the punctured base, with the following properties.
\begin{enumerate}
\item The polarization is \(-bK_Y\) for a positive integer \(b\). The special fibre is a normal toric variety with the monomial embedding of the lattice polytope \(b\Delta\subset M_\R\), where \(0\in\operatorname{int}\Delta\).
\item The polar \(P=\{v\in N_\R:\langle m,v\rangle\ge-1\ \text{for all }m\in\Delta\}\) is a lattice polytope with primitive vertices.
\end{enumerate}
In the form normalized by \(1/b\), the moment torus at zero transports to a monotone spin torus. Its disk potential has support in \((P\cap N)\setminus\{0\}\) and coefficient \(+1\) at each vertex, in the torus spin structure.
\end{lemma}

\begin{proof}
Choose the Fubini--Study form for the monomial coordinates, with positive diagonal weights, and divide by \(b\). The projection is a smooth submersion near the smooth locus of the central fibre, by flatness and smoothness of the fibre at those points. Symplectic parallel transport on compact subsets there is defined for sufficiently small real parameters \(t\ge 0\). Write \(T_0\) for the torus at zero and \(T_t\) for its transport. This gives the identification \(H_1(T_t,\Z)=N\). Transport the spin structure given by the translation framing.

For each vertex \(v\), the basic toric disk in direction \(v\) stays in the dense orbit and the open orbit of one prime toric divisor. Normality implies smoothness there. In the open chart for the ray this is the usual coordinate disk in \(\C\times(\C^*)^{d-1}\). It has Maslov index two and area one, the affine distance to the facet. Transport these finitely many disks as smooth maps of pairs. The periods of \(\omega-\mu/2\) vanish on their relative classes and on spheres. The boundaries span \(N_\Q\), and the relative homology sequence gives monotonicity. A Maslov-two disk cannot have zero boundary in \(N\), since then it would represent a spherical class with Chern number one. Here one can also use \(\pi_1(T_t)=N\) and cap the boundary inside the torus.

Consider a sequence of Maslov-two disks with \(t\to0\) and one boundary mark at the transport \(p_t\) of a fixed \(p_0\in T_0\). Use the induced complex structures. There is a way to use compactness with a \emph{fixed} totally real boundary condition, despite the motion of the tori and the singular central fibre.

In the ambient projective space \(\mathbb P^M\), thicken \(T_t\) smoothly to a maximally totally real submanifold \(\widetilde T_t\) near the torus. Indeed on \(T_0\) the complex span of the tangent spaces is a constant subspace in logarithmic coordinates of the dense projective torus, since the monomial orbit is a translate of a subtorus. Choose a complex complementary frame, extend it to \(T_t\) by continuity, and thicken in the real span of the frame. A small open thickening suffices. Use the real parameter on an open interval about zero, possible by smoothness along \(T_0\). Now take the maps \((u_t,t)\) into \(\mathbb P^M\times\C\). Their boundaries lie on the single submanifold
\[
  \{(p,s):s\text{ real},\ p\in\widetilde T_s\}.
\]
This is totally real of dimension \(M+1\), as one sees first in the last coordinate and then in the fibre. The boundaries remain in a compact subset of this submanifold. The ambient energy in the product metric with first factor scaled by \(1/b\) is one. Gromov compactness \cite[Theorem 1.1 and Sections 4.1--4.3]{FZ} now gives a stable limit of area one. Every component lies in the special fibre by closedness of the projective family, and every boundary lies on \(T_0\). This argument needs no boundary estimates at a singular point. Retract a tubular neighbourhood of the family of original tori onto the tori and identify them by transport. Boundary convergence off nodes and the shrinking diameters of necks then identify the eventual boundary class with the sum of the boundary classes of the limit components. The thickened directions have played no role in computing this class.

On each nonconstant disk component there are finitely many contacts with the toric boundary. At a contact, the orders of the characters define a vector \(u\in N\), in the relative interior of the cone of the orbit met. This follows by taking orders on the semigroup of a toric affine chart. The vector is nonzero. Put
\[
 h(u)=-\min_{m\in\Delta}\langle m,u\rangle .
\]
The total boundary winding is \(\sum u\) by the argument principle. The area of a disk component is the sum of \(h(u)\) at its contacts. Indeed, the section of weight zero of the embedding line bundle has order \(b h(u)\) at the contact, as seen by dividing by a nonvanishing vertex section. In its trivialization on the dense torus the connection form has zero restriction to \(T_0\) by the moment condition. The relative Chern number formula gives the asserted area after division by \(b\). This calculation uses a Cartier line bundle on the ambient projective space, including at singular points. A disk with no contacts is constant, by the maximum principle for the characters and their inverses.

Consequently the total winding \(v\) of the limit satisfies
\[
          v=\sum u,\qquad \sum h(u)\le1,\qquad u/h(u)\in P .
\]
The omitted area is that of sphere components. Thus \(v\in P\). This argument applies to varying boundary classes as well, since convergence gives the same total winding for all sufficiently late members of the convergent subsequence. It follows by contradiction that extra boundary exponents outside \(P\) cannot occur for sufficiently small \(t\).

If \(v\) is a vertex, this expression for \(v\) as a convex combination, with the remaining weight at zero, forces all \(u/h(u)=v\) and \(\sum h(u)=1\). There are no nonconstant spheres. Primitivity implies there is exactly one contact with \(u=v\). The disk therefore lies in the smooth ray chart. With one boundary mark there is no stable tree of extra constant components. In ray coordinates the disk through \(p_0\) is unique modulo reparametrization. The first component is a degree-one Blaschke product and all others are constant.

The linearized problem at this disk is the direct sum of the usual Maslov-two complex line problem and constant real-line boundary problems. It is regular and the one-mark evaluation is a local diffeomorphism. With the translation spin structure its degree is \(+1\), the toric orientation calculation of \cite{CO} and \cite[Theorem 11.1(3) and its proof]{FOOO}. Equivalently, it is the product calculation for a coordinate disk with the other circle factors constant. This orientation is independent of the integral choice of ray coordinates, since evaluation and the oriented target change together. The implicit function theorem on the smooth part of the family gives a unique nearby disk with the same sign. Compactness excludes all other disks through \(p_t\) in that winding. One may use small generic perturbations on a fixed smooth fibre to define the counts. Indeed monotonicity and the minimal Chern number exclude bubbling there at area one, and compactness preserves the exclusions and regular counts just obtained. This proves the lemma.
\end{proof}

\subsection{The Grassmannian polarization}
For an arbitrary Grassmannian seed \(s\), Rietsch--Williams \cite[Theorem 16.18, Lemmas 17.6 and 17.9, Corollary 17.11 and Theorem 19.1]{RW} identify the anticanonical Newton--Okounkov body, after translation, with
\[
 \Delta_s=\{m:\langle m,v\rangle\ge-1
                         \text{ for every exponent }v\text{ of }W_s\}.
\]
Indeed the anticanonical divisor is the sum of the cyclic Pl\"ucker divisors, with all coefficients one. Positivity permits the inequalities to be read from the union of the supports. Their degeneration is available for every seed, after a sufficiently divisible Veronese. More explicitly, the valuation semigroup for the Pl\"ucker polarization consists of all lattice points of its cone. Restricting to degrees divisible by \(nb\), translating by the valuation of the reference section, and choosing \(b\) sufficiently divisible gives the degree-one generated saturated semigroup of \(b\Delta_s\). The monomial embedding contains all its lattice points. The anticanonical normalization in Lemma~\ref{lem:limit} follows.

\section{Realizing an arbitrary seed by a monotone torus}\label{sec:uniform}
Two difficulties arise in using many charts. The Newton polytope can contain nonvertex lattice points and two charts can detect overlapping sets of idempotents. We use wall crossing for the disk potential and a Schubert incidence calculation to label the individual factors. For a comparison in rank two, see \cite{NU}.

\begin{theorem}\label{thm:seed}
Let \(s\) be a Grassmannian seed reached by a finite sequence of mutations. There is a monotone torus \(T_s\), with spin and coordinates on rank-one local systems, with \(W_{T_s}=W_s\). At a mirror critical point in this chart, the scalar closed--open values of \(c_j(Q)\), \(1\le j\le k\), on the primal \(\G(r,n)\) are the elementary symmetric functions of the \(k\) roots indexing the point. Here \(Q\) is the rank \(k\) quotient bundle. Under annihilator duality it becomes the dual tautological bundle on \(\G(k,n)\).
\end{theorem}

We give the details in stages. Throughout this section the primal coordinates are the network or \(\mathcal X\) coordinates, and the local-system coordinates are dual, i.e. the normalized mirror \(\mathcal A\) coordinates. Write \(d=kr\), \(D\) for the reduced sum of the \(n\) cyclic Pl\"ucker divisors on the primal side and \(U=\G(r,n)\setminus D\). Write \(\sigma\) for their product section of \(-K\). A positive metric gives a potential \(\phi=-\log\|\sigma\|^2\) on \(U\), with \(dd^c\phi=\omega\) in the normalized convention. We keep track of the primitive \(d^c\phi\).

\subsection{Tori at small coordinate radii}
We record explicitly the algebraic information from \cite{RW} used for comparing two seeds. For sufficiently large divisible \(b\), one can choose a basis \(f_m\) of \(H^0(-bK)/\sigma^b\) indexed by \(m\in b\Delta_s\cap\Z^d\), with \(f_0=1\). In the chart \(X\) of \(s\), and in every adjacent chart, the basis is pointed. Thus
\begin{equation}\label{eq:point}
            f_m=X^m\Big(1+\sum_{a\in\Z_{\ge0}^d\setminus\{0\}} c_a X^a\Big).
\end{equation}
The leading exponent in the adjacent chart is the tropical \(\mathcal A\) mutation of \(m\). To see this, take the theta basis in degree \(nb\) of the Pl\"ucker ring, use \cite[Theorems 16.13, 16.15 and Lemma 16.17]{RW}, and divide by the product of boundary sections. This product is monomial in both charts and its valuation is balanced, by \cite[Proposition 15.10]{RW}, so subtracting it commutes with tropical mutation. The valuation sets and the translation are those of \cite[Lemma 17.6 and Proposition 19.4]{RW}. The constant can also be used directly for the basis element of valuation zero. In particular any \emph{finite} list of integral leading exponents is available on increasing \(b\), since \(0\) is interior to \(\Delta_s\).

For \(h=(h_i)>0\) small, use the embedding coordinates \(h^{-m} f_m\) in the trivialization by \(\sigma^b\), and write \(X_i=h_i u_i\). On compact subsets of the \(u\)-torus they tend in every derivative to \(u^m\). With \(h_i=t\) this gives the toric degeneration used in Lemma~\ref{lem:limit}. Indeed take the flat limit in the Hilbert scheme of the diagonal one-parameter subgroup with weights \(-\sum_i m_i\). The displayed convergence places the monomial variety in that limit. Its degree-\(l\) coordinate space has basis indexed by \(lb\Delta_s\cap\Z^d\) by degree-one generation and saturation. This count agrees for large \(l\) with the Hilbert function of the smooth fibre by the valuation calculation. An additional nonzero ideal sheaf in the limit would have nonzero Hilbert polynomial. Thus the schemes coincide. The limiting local potential is
\[
           b^{-1}\log\sum_m c_m'|u^m|^2 ,
\]
where the diagonal weights \(c_m'>0\) may be chosen to have weighted mean exponent zero. Its differential vanishes along the unit torus. In particular the transported torus is exact in \(U\). One can see this directly by using the connection of the relative projective bundle in the chart of the weight-zero section. The primitive there has derivative the total transport form, up to a base form. Its periods on transported circles are unchanged by horizontality. The weight-zero section on the smooth fibres is \(\sigma^b\).

We will use the following local modification observation. When potentials on compact coordinate neighbourhoods are \(C^\infty\)-close to a fixed strictly plurisubharmonic potential, one may replace them by that potential on a smaller neighbourhood. Apply a smooth cutoff to the difference. Strict positivity persists by \(C^2\)-closeness. This changes a global metric by a compactly supported smooth factor on \(U\). Along the interpolation the nearby exact tori are identified by the local Moser vector field defined by
\(\iota_{V_a}dd^c\phi_a=-d^c\dot\phi_a\).
It preserves the primitives up to exact forms. Two sufficiently close exact tori that are graphs over the same zero section are Hamiltonian isotopic by the exact graph description. More generally, a smooth path of exact Lagrangians with these varying metrics gives a Hamiltonian isotopy after global Moser transport. Indeed the derivatives of differences of potentials are global, and the derivative of the restricted primitive computes precisely the flux after transport.

It follows that we can use the actual circles \(|X_i|=h_i\) for \(T_s\), with the metric locally adjusted as above. The choices of sufficiently small radii are connected by the same construction, since \eqref{eq:point} converges uniformly as \(\max h_i\to0\). If different metrics make the very same torus Lagrangian and exact, their convex interpolation retains both properties. These comparisons keep the winding marking. Orientations and spin structures are transported throughout.

For the initial disk calculation take the rectangle case. Put \(P_s=\Newt(W_s)\). Its only nonzero lattice points are the terms in the grid formula \eqref{eq:gridW}. The normalized change to the \(x\)-coordinates is integral unimodular by recursion on the grid. In these coordinates these are directed edge differences \(e_v-e_u\), with one ground vertex set to zero. Restoring the ground coordinate by zero total sum, any nonzero integral convex combination has one \(+1\) and one \(-1\), forcing a single directed edge. Hence the initial disk potential is the rectangle formula with all signs positive.

\begin{lemma}\label{lem:logvolume}
Every small-radius torus just constructed is monotone and satisfies
\(\mu(\beta)=2\beta\cdot D=2\omega(\beta)\).
\end{lemma}
\begin{proof}
Let \(\eta=\sigma^{-1}\), a meromorphic volume form on the primal Grassmannian. In any seed chart it is a unit times the ordered wedge of the \(d\log X_i\). That unit is a constant times a Laurent monomial, since the whole algebraic torus maps into \(U\). For an oriented totally real boundary in \(U\), the difference
\(\mu(\beta)/2-\beta\cdot D\)
is the winding of the phase of \(\eta\) on an oriented boundary frame. Indeed trivialize the determinant line over a disk. The frame has winding \(\mu/2\) in this trivialization and the meromorphic dual frame \(\eta\) has winding \(-\beta\cdot D\). This is a topological calculation also for a smooth disk, using a transverse representative.

On the rectangle torus exactness gives \(\omega(\beta)=\beta\cdot D\) by the relative Chern formula. Lemma~\ref{lem:limit} and the preceding exact isotopies give monotonicity there. Every coordinate circle bounds in the simply connected ambient space, so the exponent of the unit is zero in every coordinate. A network mutation preserves logarithmic volume up to sign. Indeed its first differential is \(-d\log z\) and every other logarithmic differential changes by a multiple of \(d\log z\), where \(z\) is the mutating variable. The identity of rational forms thus holds in all seed charts. Their angular frames have constant phase, and the exactness argument applies in each chart. This proves the assertion independently of any lattice-point condition on the other Newton polytopes.
\end{proof}

\subsection{A local model along an arbitrary mutation}
Fix a mutable index \(l\), put \(z=X_l\), and denote the remaining coordinates by \(\widehat X\). Write \(B=(b_j)_{j\ne l}\) for the corresponding row of the exchange matrix with the normalized frozen slot omitted. Put \(B_+=[B]_+\), \(B_-=[-B]_+\). The coordinate rule \cite[(6.4)]{RW} is
\[
   z'=z^{-1},\qquad X'_j=X_j z^{(B_-)_j}(1+z)^{b_j}.
\]
The row \(B\) is primitive. Indeed the adjusted matrix of \cite[Section 7]{RW} is unimodular at rectangles, also clear from the two triangular monomial changes in \eqref{eq:net}. Keep the frozen-frozen block. At a mutation of a matrix \(M\) with \(M_{ll}=0\), add \([M_{il}]_+\) times row \(l\) to row \(i\ne l\), then add \([-M_{lj}]_+\) times column \(l\) to column \(j\ne l\), and negate row and column \(l\). The resulting correction on the remaining entries is
\[
 [M_{il}]_+ M_{lj} + M_{il}[-M_{lj}]_+
 = [M_{il}]_+[M_{lj}]_+ - [-M_{il}]_+[-M_{lj}]_+ .
\]
These unimodular operations implement matrix mutation. The mutable rows agree with the ordinary exchange rows. The adjusted matrix uses a different omitted frozen column in some conventions. This does not affect primitivity. Indeed the full exchange row satisfies \(\sum d_j b_j=0\) for the Pl\"ucker degrees \(d_j\), and either omitted frozen variable has degree one.

Take a lattice basis \(u,u_1,\ldots,u_{d-2}\) of \(\Z^{d-1}\) with \(B u=-1,\ B u_i=0\). First use rescaled coordinates \(\widehat X=\epsilon\,\widehat U\), leaving \(z\) unchanged. The two open charts together have the local model
\[
 \mathcal M=\{(x,y):xy\ne1\}\times(\C^*)^{d-2},\quad
 x=\widehat U^u,\quad y=(1+z)/x,\quad w_i=\widehat U^{u_i}.
\]
Indeed \(z=xy-1\). The two torus charts are \(x\ne0\) and \(y\ne0\).

For instance write \(\widehat U_j=x^{-b_j}w^{t_j}\) for suitable integral rows \(t_j\). The formula for \(X'_j\) becomes \(\epsilon y^{b_j}z^{(B_-)_j}w^{t_j}\). This gives the stated second chart and its inverse since the change of monomial basis is unimodular. The transition agrees on \(xy\ne0\). The map to \(U\) on their union extends across \(x=y=0\) by normality and affineness of \(U\). We need it to be an embedding on prescribed compact regions for small \(\epsilon\), with control of the form there.

To verify this, in \eqref{eq:point} write \(m=(m_l,\widehat m)\). After division by \(\epsilon^{\sum\widehat m_j}\), the limit of \(f_m\) is
\begin{equation}\label{eq:rankone}
 z^{m_l}\widehat U^{\widehat m}(1+z)^{[B\widehat m]_+}.
\end{equation}
In fact the coefficient with other exponents exactly \(\widehat m\) is \(z^{m_l}P(z)\), with \(P(0)=1\). In the other chart it is \((z')^{m'_l}Q(z')\), \(Q(0)=1\). Substitution gives
\[
 P(z)=z^{B_-\widehat m-m_l-m'_l}(1+z)^{B\widehat m}Q(z^{-1}),
 \qquad m_l+m'_l=\min(B_+\widehat m,B_-\widehat m).
\]
When \(B\widehat m\ge0\), regularity at zero forces \(Q=1\). In the opposite case boundedness at infinity forces \(P=1\). The expansion is polynomial in \(\epsilon\) with coefficients regular on \(\mathcal M\). Indeed it is finite with no negative powers on the first chart and extends for each nonzero \(\epsilon\), so one can recover the coefficients by interpolation. This proves convergence on compacts including the missing codimension-two locus.

In particular among the limits are \(x,y,z^{\pm1},w_i^{\pm1}\). The corresponding global regular functions give, in the limit, an embedding of \(\mathcal M\) into affine space. Stability of embeddings on a slightly larger compact neighbourhood proves the required embedding assertion for the maps to \(U\).

We explain how to prescribe the local Liouville form in this model. On any fixed compact neighbourhood the potentials we use are positive multiples or sums of terms giving
\begin{equation}\label{eq:model}
 c(|x|^2+|y|^2)+a|z|^2-A\log |z|^2
            +\sum_i (|w_i|^2+|w_i|^{-2}),\qquad c,A>0,\quad a\ge0.
\end{equation}
They can be realized on the smaller neighbourhood up to an overall positive constant. In fact approximate the sum of squares \(S\) by using the regular functions above in \(\delta^{-1}\log(1+\delta S)\), and approximate the logarithmic term by \(A\log(\delta+|z^{-1}|^2)\) in the same way. These are plurisubharmonic on \(U\) and have growth at most \(C\phi_0+O(1)\) for a fixed positive reference metric with potential \(\phi_0\), since the regular functions have bounded pole orders along \(D\). Add a sufficiently small positive multiple of \(\phi_0\) to get strict positivity. Use the cutoff observation to obtain the precise model. Scale down so that the growth coefficient is less than one, add a large constant, and take a regularized maximum with \(\phi_0\). This agrees with the scaled model on the required compact set and with \(\phi_0\) near \(D\). It therefore defines a metric in the original class. All the choices can be made uniformly for a compact smooth family, by taking the small approximation parameters after specifying the family. This construction is local on the two-chart model but the resulting K\"ahler form is global.

\subsection{Comparison of the two tori and the signed wall crossing}

In \eqref{eq:model} put \(a=0,c=1\). In the first two factors the symplectic form is standard up to scale. Take the tori
\[
          |x|=|y|,\qquad z\in\gamma,\qquad |w_i|=1.
\]
Here \(\gamma\) winds once positively about zero, avoids \(-1\), and is simple. The circle rotating \(x,y\) with opposite weights has zero moment on this set. Write \(w=xy=1+z\) for the base variable, distinct from the spectator variables \(w_i\). With \(d^c=(i/4\pi)(\bar\partial-\partial)\), the primitive vanishes on the fibre circle. On the reduced plane its expression is
\[
        \frac{1}{2\pi}\left(|w|\,d\arg w-A\,d\arg(w-1)\right).
\]
Indeed \(|x|^2=|y|^2=|w|\) and the arguments of \(x\) and \(y\) sum to \(\arg w\). Thus we need two loops around 1 with the same reduced area, one enclosing 0 and the other excluding it \cite[Section 4.5]{PT}.

\begin{center}
\begin{minipage}[c]{.42\linewidth}\centering
\begin{tikzpicture}[scale=.46]
\draw[ink!40,thin,->] (-2.9,0)--(10.3,0) node[right,ink] {\(w\)};
\draw[teal,line width=1.2pt] (0,0) circle (2.35038);
\draw[ink,thick,densely dashed] (5,0) circle (4.5);
\draw[ochre,line width=2.5pt] (-2.35038,0)--(0,0);
\filldraw[ink] (0,0) circle (3pt);
\draw[fill=white,ink,thick] (1,0) circle (3.7pt);
\node[below left,inner sep=2pt] at (0,-.09) {\(\scriptstyle 0\)};
\node[below right,inner sep=2pt] at (1,-.09) {\(\scriptstyle 1\)};
\node[teal,above left] at (-.6,2.15) {\(\Gamma_+\)};
\node[ink] at (6.1,3.1) {\(\Gamma_-\)};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.56\linewidth}
For example, take \(\Gamma_-=\{|w-5|=9/2\}\) and \(\Gamma_+=\{|w|=A\}\). Put \(\alpha=\arcsin(9/10)\) and
\[
 A=\frac1\pi\int_{-\alpha}^{\alpha}
       \sqrt{81/4-25\sin^2\theta}\,d\theta .
\]
This is the reduced area of the first loop by polar integration. The portion \(|\theta|\le\pi/6\) alone gives \(A\ge\sqrt{14}/3>1\). Both lifts are therefore exact. The solid circle is of Clifford type and the dashed one of Chekanov type.
\end{minipage}
\end{center}

The segment \([-A,0]\) in the figure carries the explicit vanishing disk
\[
         y=-\bar x,\qquad |x|\le\sqrt A .
\]
The primitive restricts to zero on it. Its product with the spectator circles meets the Clifford torus cleanly along the boundary, with the \(x\)-circle collapsing at 0. This describes the local Lagrangian replacement underlying the exchange.

A sufficiently large regular sublevel of \eqref{eq:model} is a Liouville domain containing both tori. The potential is exhausting. Its critical set is bounded, since away from the origin in the two-dimensional factor stationarity gives \(|x|=|y|\) and \(|xy-1|=A\), and every spectator has modulus one. The local Floer computation of Seidel in \cite[Lemma 4.16 and Remark 4.7]{PT} applies there. With the standard complex structure the projected strips and lifts stay in a compact region by the maximum principle for this potential. The remaining factors just tensor with the Floer complex of identical zero sections with local systems. For the comparison with \(U\) use the integrated maximum principle of \cite[Section 3.1]{PT}. Take the perturbation supported inside the sublevel, with standard complex structure on its boundary collar. The part of an order-zero strip outside a regular cut in this collar is compact since the ends are inside and the strip misses \(D\). The model identifies the primitive up to the common positive scale. On a level set the primitive evaluated on the complex rotation of the outward normal is positive. For the exterior part with its boundary orientation the corresponding integral is nonpositive. Stokes' formula and positivity of energy exclude this part. This comparison needs only the collar, even for our singular divisor.

We check that these are the tori already constructed. Isotope \(\gamma\) in the punctured plane, keeping its type, to \(|z|=R\) with \(R\) small for Chekanov and large for Clifford. Vary \(A\) to keep the base action zero and use the compact-family construction above. For the final circles choose
\[
 c=(1+R)^{-1},\qquad a=R^{-2},
\]
varying continuously to these values and again imposing exactness. Set \(Z=z/R\), \(X_*=x/\sqrt{1+R}\). Apart from constants and the unchanged factors the potential becomes
\[
 |X_*|^2+\frac{|1+R Z|^2}{(1+R)^2 |X_*|^2}
                 +|Z|^2-A\log |Z|^2 .
\]
As \(R\to0\) or \(R\to\infty\) this converges on an annulus about the unit torus to a strictly plurisubharmonic torus-invariant potential critical on that torus. Indeed the middle term limits to \(|X_*|^{-2}\) or \(|Z/X_*|^2\), and the zero-action equation gives \(A\to1\) or \(2\), respectively. The tori converge smoothly to the unit torus. In the small-\(R\) case these coordinates and \(w_i\) are rescaled integral monomials in the old chart. In the large-\(R\) case the new coordinates, divided by their positive scales, approach integral monomials with unimodular exponent matrix, by \(z'=z^{-1}\) and \(X'_j=X_j z^{(B_+)_j}(1+z^{-1})^{b_j}\). The limiting monomial marking is also the winding marking for finite sufficiently large \(R\). Choose the two radii first, then \(\epsilon\) small enough that the other chart radii are all small, even after the fixed rescalings. The cutoff and exact-graph observations from the preceding subsections now identify the two ends with \(T_s\) and \(T_{\mu_l s}\). In particular both are monotone. All paths here keep the tori exact for the indicated primitives on the fixed divisor complement.

\subsection{Pinning down the signs in the local model}
We use the same two base curves and the same \(x,y\) model in all dimensions, up to positive symplectic scale. Parametrize either torus by the positive base parameter, the phase of \(x\) and the phases of the \(w_i\). Use the spin given by this product framing. It agrees at the two ends of the comparison above with the coordinate spin structures. Indeed the transformations on the limiting tori are integral monomials, with constant derivative in angular coordinates, and the actual maps at small or large radius are \(C^1\)-close. The exact graph identifications are isotopic to the near-identity maps. If one reverses the orientation of a torus the reflection is applied to both the framing and the evaluation target, with no change of disk degree. In the Floer nonvanishing test this only shifts the grading.

Write \(H_-,H_+\) for holonomies along the positive \(z\)-loop at fixed \(x\)-phase and fixed \(w_i\) on the small (Chekanov) and large (Clifford) sides. Write \(T_-,T_+\) for the corresponding holonomies along the positive \(x\)-phase at fixed base. These definitions work on the original two loops and are preserved on isotoping to circles. We use only the following consequence of \cite[Lemma 4.16]{PT}. The pairs with nonzero exact Floer cohomology in the two-dimensional model project to a Zariski dense set of local systems on the small side. This follows from the birational graph in that lemma, and is unaffected by inversion of conventions or by spin changes. Products with arbitrary \emph{identical} spectator systems still have nonzero exact Floer cohomology by the product formula. We will determine the actual relation, including signs, without a choice of bases from the local Floer calculation.

First recall why on these pairs the two compact disk potentials agree. Take Floer data with Hamiltonian perturbations supported off \(D\) and standard complex structure near \(D\). Filter by total intersection with \(D\). Positivity holds component by component by local holomorphic defining equations. No nonconstant sphere occurs in orders 0 or 1 by the minimal Chern number \(n\). Exactness shows that disk area is intersection with \(D\), and a strip has area given by its intersection plus the fixed end actions and the usual Hamiltonian terms. Thus order zero computes exact Floer cohomology. In order one the curved strip identity reads
\[
      d_0d_1+d_1d_0=(W_{T_s}-W_{T_{\mu_l s}})\,\mathrm{id}
\]
up to an overall sign. This is the anticanonical argument of \cite[Section 2]{PT}. In these orders there is no component contained in the divisor, since disks and strips have boundaries away from it and spheres have been excluded. Regular data can be varied off the divisor. The equality follows on order-zero cohomology.

For the calibration take \(\G(2,4)\). Denote the four normalized rectangles by \(H,A,B,C\), where \(H\) is the one-box minor and \(C\) the full rectangle. The mutation replaces \(H\) by \(H'=(AB+C)/H\). The two signed disk potentials, with the coordinate spins, are
\begin{align*}
 W_- &=H(1+C^{-1})+H^{-1}(A+B)(1+C/(AB)),\\
 W_+ &=(H')^{-1}(AB+C)(1+C^{-1})+H'(A^{-1}+B^{-1}).
\end{align*}
The first is the rectangle formula \eqref{eq:gridW}. To justify the second without assuming wall crossing, apply Lemma~\ref{lem:limit} to its seed. In the exponent slice of \(H'\)-degree \(-1\), the \(A,B\) exponents agree and are zero or one. For zero the \(C\) exponents are \(0,1\), and for one they are \(-1,0\). Thus this face has only its four vertices as lattice points. The face at \(+1\) is a primitive segment. In the middle slice all remaining coordinates have absolute value at most \(1/2\). This proves the requisite lattice condition and hence the second signed formula.

Here the mutable row is \((1,1,-1)\) on \(A,B,C\). For the rescaled primal variables take
\[
       x=U_C,\qquad w_1=U_AU_C,\qquad w_2=U_BU_C .
\]
A positive \(x\)-circle at fixed \(w\) has windings \((-1,-1,1)\). The two spectator holonomies are \(A,B\). Keeping them identical, the other old data satisfy \(H=H_-\), \(C=T_- AB\), while the new data satisfy \(H'=AB/H_+\), \(C'=T_+ AB\). Indeed on a large positive \(z\)-circle at fixed \(x\)-phase and \(w\), the new coordinates have windings \((-1,1,1,0)\), by the network mutation. For a fixed pair of two-dimensional systems with nonzero exact Floer cohomology, equality for every \(A,B\) therefore gives
\[
 H_-\left(1+\frac{1}{T_- AB}\right)+\frac{(1+T_-)(A+B)}{H_-}
 =
 H_+(1+T_+)\left(1+\frac{1}{T_+ AB}\right)+\frac{A+B}{H_+}.
\]
Comparing the coefficients of \(1\) and \(1/(AB)\) gives
\begin{equation}\label{eq:loc}
                   T_+=T_-,\qquad H_-=H_+(1+T_-).
\end{equation}
In particular there is no sign ambiguity. The relation holds for the original two-dimensional pair and so can be used in every product.

Return to any seed. Write \(a_*\) for its other holonomies and \(H,H'\) for those at the mutating index before and after mutation. The fibre circle at fixed \(w\) has winding \(-B\) in the other old coordinates, by \(Bu=-1,\ Bu_i=0\). The basis of fibre and spectator loops has the same windings in the other new coordinates when the base is fixed. Thus their systems agree by \eqref{eq:loc}, and \(T_-=a_*^{-B}\). On the large positive base circle the new windings are \((-1,B_+)\). Therefore
\[
           H_-=H,\qquad H_+=(H')^{-1}a_*^{B_+},\qquad
           HH'=a_*^{B_+}+a_*^{B_-}.
\]
This proves the signed exchange rule on a Zariski dense subset of the overlap with the coordinate spin on each side. For density, the small-side coordinates are a monomial change of basis from the two local parameters and the \(d-2\) free spectator parameters. The relation obtained above then determines the large-side coordinates. Equality of the two potentials on this graph is a rational identity, so induction from rectangles gives \(W_{T_s}=W_s\) for every seed.

At any Fourier point in that chart the potential is Morse. The torus theorem \cite[Theorems A and C]{Smith} gives nonzero self-Floer cohomology and a scalar quantum character at this system. Its value on \(c_1(TY)\) is fixed by the potential. We next identify the remaining values, including when the eigenvalue is repeated.

\subsection{Incidence and breaking at Floer ends}\label{sec:mark}
On the primal Grassmannian let \(Z_j\) be the Schubert locus where projection of the tautological \(r\)-plane to the last \(r+j-1\) coordinate directions has rank \(<r\), for \(1\le j\le k\). It has codimension \(j\) and represents \(c_j(Q)\) by the degeneracy locus formula. It lies in \(j\) distinct cyclic divisors, from the length-\(r\) windows in those directions. In particular \(j<n\).

We give a common comparison for these tori and the periodic branes of Section~\ref{sec:fixed}. Write \(D'\) for the reduced divisor, \(H\) for the integer such that \(-K\sim H D'\), and \(o(\beta)=\beta\cdot D'\). Use \(1,D\) for the tori and \(h,D_h\) for the unitary products. On either brane \(L\) we will have
\[
               \omega(\beta)=\mu(\beta)/2=H o(\beta)
\]
and exactness off \(D'\) for the corresponding primitive. Write \(N=2H\). We work with the polygon and cap operations of \cite[Sections 2.3--2.6]{She}, retaining transports with the convention of Section~\ref{sec:cardy}. Section~\ref{sec:coeff} specifies the change of signs when passing to left bar operations. Up to that change the operators here are the geometric ones. In particular there is just one self strip differential throughout the comparisons.

\paragraph{Data and order.}
Use small self Floer data with chords capped inside a Weinstein neighbourhood disjoint from \(D'\). For example, a small graph of a Morse differential, generated with a time cutoff, gives the critical points as chords, of ordinary cochain degrees \(0,\ldots,d\). Use perturbations equal to the fixed Floer data on the indicated ends. Hamiltonian one-forms vanish near \(D'\), and all almost complex structures there are the ordinary complex structure. Choose compatible time-dependent end structures, so the limiting operators are self-adjoint in the compatible metrics. The preimage of a local branch is counted by zeros of its holomorphic defining function. Even for a singular component this gives nonnegative orders. A component with boundary cannot be contained in a divisor, since its boundary misses it. A sphere has \(H o\ge n\) by area, even if contained in the divisor. Thus in the orders \(Ho<n\) we use below there is no nonconstant sphere. A nonconstant unperturbed disk has positive order by exactness. Orders add on gluing since the asymptotic chords and all the little caps miss \(D'\). For mixed strips and triangles we use intersection on the punctured surface itself.

\paragraph{Coherence along the boundary.}
For each geometric boundary label \(A\) fix an \(\omega\)-compatible almost complex structure \(J_A\) on the whole target. Use it for all coefficient systems on \(A\). Fix regular pair data \((H_{AB,t},J_{AB,t})\) with \(J_{AB,t}\) compatible, \(J_{AB,0}=J_A\), \(J_{AB,1}=J_B\). For a categorical surface with Hamiltonian one-form \(K\) take compatible \(J_z\) and prescribe
\[
 \begin{aligned}
 J_z&=J_A\ \text{as a structure on }X\quad (z\text{ on an arc labelled }A),\\
 K|_{T\partial\Sigma}&=0,\qquad
 (K,J)=(H_{AB,t}\,dt,J_{AB,t})\quad\text{on an }AB\text{ end}.
 \end{aligned}
\]
The restriction on \(K\) is pullback. It allows this \(dt\) component and makes the boundary term from \(K\) in the energy identity zero. An unmarked boundary bubble sees \(J_A\) throughout. These are the boundary conditions of \cite[Section 2.3, especially (2.3.5) and the paragraph following (2.3.10)]{She}.

For the divisorial comparison choose \(J_A\) standard near \(D'\) and regular for the necessary Maslov-two problems. When \(N=2\), each such disk has a unique simple contact, so the injective-patch argument in Lemma~\ref{lem:cap} applies. Compatible variations suffice there. In a unitary frame an infinitesimal variation is represented by a complex symmetric antilinear map. It can send a given nonzero vector to any vector, by aligning the input with the first basis vector, prescribing the first column and completing symmetrically. After choosing \(J_A\), arrange that the chord endpoints are regular values for the Maslov-two evaluations used in the strip square. For a small self graph move the finitely many Morse critical points into the regular-value set. For a transverse pair one can move the endpoints locally by small Hamiltonian variations near the two ends of the chord paths. The nondegenerate chords persist. Variations for strip regularity can then be made in \(0<t<1\) with the boundary structures fixed.

For polygons and the disks defining closed--open, use the lower data on collars of faces, with the matching chord data on the necks. At corners the chosen coordinates and cutoffs on disjoint necks agree in either order. Extend relative to the collars, boundary arcs and ends by interpolation of one-forms and contractibility of the space of compatible structures, keeping the prescribed values fixed. Use interior patches for transverse variations. In particular the cap and triangle on a face in Section~\ref{sec:mixcap} are precisely the ones chosen earlier. The divisor conditions are imposed on the low-order comparisons in question. Extend the face prescription to higher operations by the same induction, with generic interior data there. Comparisons in different ambient presentations are transported by continuation. A common perturbation preserving every transported divisor is unnecessary.

On auxiliary parametrized surfaces the boundary structure can vary with the comparison parameter, returning to the prescribed choice at a categorical endpoint. Keep the pair data fixed on any remaining Floer ends. On these auxiliary compact cores we also allow tame structures. No density of compatible structures in tame ones is needed.

The energy bounds in these assertions are uniform under the neck insertions below. The area is the divisor contribution plus the boundary primitive terms, including the end actions. The Hamiltonian correction is bounded by the integral of the oscillation of the curvature of the perturbation. The extra cylinders have data \(H_t\,dt,J_t\) independent of the longitudinal variable, hence zero curvature. The cutoffs are translates of fixed ones. This gives the usual Floer compactness with the stated order bookkeeping.

We recall the regularity argument to specify the scope of the data. For a domain-dependent problem one can vary the Hamiltonian one-form in a small patch of the core mapping off \(D'\). Such a patch can be chosen in the interior close to a boundary arc of the core, disjoint from the evaluations. An adjoint solution annihilating these variations vanishes on that patch, hence off the marked points by unique continuation. For point constraints start with \(W^{1,p}\), \(p>2\), so an \(L^{p/(p-1)}\) annihilator cannot be supported on those points. Independent variations of the map at the evaluations now dispose of their cokernel. This argument works relative to fixed regular ends and endpoints of paths.

\paragraph{Translation-invariant strips.}
The regular-point argument of \cite[Theorem 4.3]{FHS} concerns twisted cylinders. Here is the interior argument for a strip. On a nonstationary solution \(u\), arbitrarily far towards either end, there are interior patches off \(D'\) with \(\partial_s u\ne0\) by unique continuation. The map \(F(s,t)=(u(s,t),t)\) is an immersion there. Pick a smaller embedded patch with compact closure away from the two asymptotic graphs, possible by dimension. Its other preimages lie in a compact substrip by convergence at the ends and preservation of \(t\).

The image of the critical part of this compact set is closed and has zero surface measure by the area formula. To test for repetitions on the regular part, cover pairs of distinct regular preimages by countably many products of disjoint compact coordinate patches on which \(F\) is embedded. The corresponding equal-image sets project to closed sets in the first patch. If repetitions filled an open subset, Baire's theorem would give a second sheet on an open subpatch. By the local smooth inverse on that sheet the equality would read
\[
                  u(s,t)=u(\phi(s,t),t),\qquad \phi(s,t)\ne s .
\]
Subtract the two strip equations. The Hamiltonian terms cancel and
\[
          (\phi_s-1)v+\phi_t J_t v=0,\qquad
          v=(\partial_s u)(\phi(s,t),t)\ne0 .
\]
Thus \(\phi=s+c\) locally with \(c\ne0\). Unique continuation would make the strip periodic, impossible for positive finite energy. A regular point without repeats has a neighbourhood of such points by local injectivity and the compactness just proved. Compatible variations of \(J_t\) supported near its image in \(X\times(0,1)\) therefore test an arbitrary vector against the adjoint solution, since \(\partial_t u-X_{H_t}\ne0\) there. Unique continuation gives the required surjectivity in the universal problem. For stationary strips the invertible asymptotic operator gives regularity. Ordinary disks with a unique simple contact are treated separately below. After transversality we may raise the Sobolev order by elliptic regularity.

\paragraph{Moving evaluations.}\label{sec:moving}
The argument with evaluation multipliers uses fixed points on the source surface for maps of class \(W^{1,p}\). For a mark \(z(t)\) in the interior choose, locally in \(t\), a smooth family of domain diffeomorphisms \(\phi_t\), equal to the identity outside an interior patch, carrying \(z(t_0)\) to \(z(t)\). Use the unknown map on this fixed marked surface and pull back the domain complex structure, \(K\) and \(J\) by \(\phi_t\). The parameter enters the coefficients of the equation smoothly, and evaluation is now at \(z(t_0)\). No differentiability of a reparametrization action on \(W^{1,p}\) is used. This gives the same solutions and the same constrained linearization at smooth solutions, by the change of variables. For example the derivative in the original coordinates is
\[
                 (\xi,\dot t)\longmapsto
           \xi(z(t))+du_{z(t)}\big(z'(t)\dot t\big),
\]
followed by the normal projection. Indeed these are the two terms in the variation of the pulled-back map at the fixed mark. The change is triangular with identity parameter block and preserves the determinant orientation. Equivalently, evaluation with one moving point is \(C^1\) on \(W^{2,p}\times(0,1)\) for \(p>2\), by the embedding into \(C^{1,\alpha}\) for \(0<\alpha<1-2/p\). We use the fixed-mark charts for parameter transversality and the uniform nonlinear estimates. Finitely many suffice on a compact subinterval. Escape of the mark to the boundary is a compactness question, treated separately in Lemma~\ref{lem:firststrip}.

\paragraph{The end comparison used below.}\label{sec:endargument}
We recall the precise gluing argument for the zero-dimensional limits needed here. A cap is a parametrized disk with a single incoming or outgoing strip-like end. When a boundary value is prescribed on its core we fix the marked point and the end coordinate. On all components use parametrizations, or the usual slices to translations for unparametrized strips. All joining ends carry the \emph{same nondegenerate Hamiltonian chord} with the same strip data. At a broken configuration the core problems include the indicated evaluations, and may contain an ordinary finite-dimensional parameter such as the height of a divisor contact. For the applications below each such problem is regular of index zero after the constraints and slices. There is no fibre product over a positive-dimensional space of asymptotic constants.

Here is the regular case of Floer gluing we use, in the notation of \cite[Sections 3.1--3.6.3]{Zap}. For each prescribed sufficiently long neck there is exactly one glued solution near each such tuple. This holds as well with two or three prescribed lengths tending to infinity together. We spell out the extension to the evaluation constraints.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item Put the equations and the evaluation normals in one operator on each piece. For a moving core parameter include it in the domain of this operator. The augmented operators are isomorphisms by the index and regularity assertions. Work, for example, in \(W^{2,p}\) to \(W^{1,p}\) with the finite-dimensional factors included. In end coordinates and moving frames the limiting operator is \(\partial_s+A_x\), with \(A_x\) self-adjoint and invertible. Its gap is positive. The pieces converge exponentially to their chords. Splicing the maps with a cutoff on a unit interval in the middle of each neck of length \(2T\) gives error \(O(e^{-\delta T})\) for some \(\delta>0\). The evaluation errors are zero.
\item Choose cutoffs \(\chi_v\) for the vertices of the tree with \(\sum_v\chi_v^2=1\), one on their respective cores, vanishing towards the other cores, with first two derivatives \(O(1/T)\) on the middle half of each neck. For a right hand side multiply by \(\chi_v\), extend by zero, solve on the \(v\)-piece and splice the answers with the same cutoffs. Assign each finite-dimensional entry to its own core. The resulting right parametrix has uniformly bounded norm. Its error is \(O(T^{-1})+O(e^{-\delta T/2})\), from commutators and the difference of the two linearizations on the long overlaps. There is no evaluation error since the cutoffs are constant on the cores. A Neumann series gives a right inverse. The glued index is zero by Fredholm additivity at an invertible end. Equivalently the same cutoff estimate applied to a kernel element and the inverses on the pieces gives injectivity.
\item The local nonlinear estimate is uniform. On unit charts it follows by multiplication in these Sobolev spaces, using coordinates respecting the Lagrangian boundary and finitely many target charts. Summing the estimates uses bounded overlap and the uniform local Sobolev bound. The implicit function theorem gives existence and uniqueness in a fixed small ball. Conversely a sequence converging to this broken tuple enters that ball. On each fixed core this is smooth convergence. On the neck, after fixing large core cutoffs, the strip stays in a small chord neighbourhood by the exclusion of further breaking and bubbling. In that neighbourhood the positive and negative spectral projections for \(A_x\) give decay from the two ends. More explicitly, the linear homogeneous propagators on the two half-spectra are bounded by \(e^{-\gamma |s-s'|}\) in the decaying direction, where \(\gamma\) is the gap. The error in the equation for the difference from the chord is bounded by an arbitrarily small constant times its local first-order norm. Interior and boundary elliptic estimates on overlapping unit strips, followed by the two variation-of-constants estimates, absorb this error with the weight \(e^{\delta\,\mathrm{dist}(s,\{\text{ends}\})}\), \(0<\delta<\gamma\). Indeed the weighted convolution has norm bounded by the integral of \(e^{-(\gamma-\delta)|s|}\), independently of length. This gives a sum of two exponentially decaying tails, with the same conclusion for the derivatives by regularity. The \(W^{2,p}\) norm on the remaining neck is thus as small as desired on taking large core cutoffs. This proves exhaustion. The same construction with a slice for a free translation gives the ordinary breaking faces.
\end{enumerate}

At a self chord the two tangent planes in an initial frame can coincide. Use Hamiltonian naturality on both joining ends, pulling back by the inverse of the time-\(t\) flow. In the resulting fibre the end planes are \(T_{x(0)}A\) and \((D\varphi_H^1)^{-1}T_{x(1)}B\). They are transverse by chord nondegeneracy. Use the same end trivialization on both sides, transporting the complex structure, the entire linearized operator including its order-zero part, the capping paths and the spin data. Equivalently choose unitary frames for the transported metrics with transverse endpoint planes and extend along the interval. The adjacent ends then satisfy the matching condition of \cite[Definition 4.2.1]{WW}. The change of frame on the two paired orientation lines is dual.

For signs use the determinant gluing at strip-like ends of \cite[Theorem 4.3.1(d) and Corollary 4.3.2]{WW}, with the adjacent-end order (reorder first if necessary). Equivalently, give each chord its orientation line and contract that line against its dual on joining ends. The stabilized determinant map is obtained by splicing kernel representatives with the above cutoffs, using stabilizations on the cores. The constraint normal factors remain on the cores. This is the determinant identification of \cite[Sections 3.2 and 3.4]{Zap}. In particular the signs for reordering the ends and the normals depend only on their order, ranks and index parities. Replacing one cap by a cap with the same ends and an extra \emph{even} interior constraint, compensating its codimension by the Maslov index, leaves this gluing sign unchanged. The relative sign of the two counts on the cap is retained. The comparison uses the same spin trivializations on the two ends of every neck. A change of chord orientation occurs twice and cancels. The weights multiply under the same identifications of the local-system lines.

All necks in this argument are at Floer ends. In particular we use no assertion about gluing an ordinary boundary node on an unstable Floer strip. At finite length the cutoffs on a glued domain can be deformed to any other allowed data with the same ends, using the compactness and transversality arguments for the indicated order.

\begin{lemma}\label{lem:cap}
Let a rank-drop incidence \(Z\) of complex codimension \(p<n\) as above or in Sections~\ref{sec:fixed} and~\ref{sec:retained} be contained in \(\lceil p/H\rceil\) of the determinant divisors. Its length-zero closed--open image is zero if \(H\nmid p\). If \(p=Hj\), the image is \(F_Z\,1_L\). Here \(F_Z\) is the signed, holonomy-weighted count of order-\(j\) disks with one interior mark on \(Z\) and one boundary mark at a prescribed point of \(L\). The count is defined also for systems with vanishing Floer cohomology. It is invariant along the marked exact deformations used here.
\end{lemma}
\begin{proof}
Use the compact resolution of failure of injectivity by a line in the kernel. For failure of surjectivity in Section~\ref{sec:retained}, use a line in the kernel of the dual map. It maps with degree one over the corank-one stratum. Each indicated determinant must vanish at the interior mark. The marked component thus has order at least \(\lceil p/H\rceil\). For a rigid output in the small self-Floer model the ordinary output degree is \(2p-2H o\). This follows from the disk index with the real codimension \(2p\) constraint, using small Hamiltonian chords capped in the Weinstein neighbourhood. Thus \(H o\le p\), and only equality, with \(H\mid p\), is possible. At equality the output is in degree zero and every indicated determinant has one simple zero at the mark and no other zero. A rank defect of at least two from full rank would force order at least two in each determinant. Indeed, even after adding the extra column in the surjectivity test, the rank is still at most the determinant size minus two. The incidence therefore lies on the smooth stratum.

First consider the ordinary disk problem with interior point \(0\) and boundary point \(1\), which rigidify the domain. Before the output is fixed its constrained index is \(d+2Hj-2p=d\). A simple zero gives an injective derivative and a unique preimage of the marked value. By compactness of the domain there is an injective patch with image off \(D'\) arbitrarily near this point. At the prescribed order there can be no other positive disk or sphere. A constant boundary component misses the incidence, and there is no stable tree of extra constant components with these markings. Compactness therefore holds in the rigidified parametrization. The same holds over a compact path of the indicated data. In particular only finitely many relative classes occur.

For the transversality assertion, first use the integrable structure, or a chosen path of structures standard near \(D'\). Choose finitely many such patches covering its compact solution set in the space of maps, and fix a sufficiently thin neighbourhood of \(D'\) disjoint from the smaller patch images. Variations of the almost complex structure on each injective patch give transversality with the two evaluations. Indeed an annihilator of these variations solves the adjoint equation away from the evaluations and vanishes on the patch, hence everywhere off those points by unique continuation. The evaluation terms then vanish by independent map variations at the points, in the usual first-order Sobolev setup with exponent \(>2\). All sufficiently close solutions are covered by compactness. The same proof with a parameter gives independence of the chosen point and invariance of the degree under the deformations, with the boundary class transported. For a nontransverse compact problem we use this degree after a small transverse perturbation.

We now identify the coefficient of the actual length-zero operation. Use connected \(L\) and choose the small self Hamiltonian with just one minimum. Such data exist on all the branes here. In particular there is one degree-zero chord \(x_0\). Write \(C_Z\) for the cochain obtained from the disk with one outgoing Floer end and an interior point constrained by the resolution of \(Z\), as in \cite[Section 2.5]{She}. Write \(C_X\) for the same operation with an unconstrained point, representing the closed unit. For the latter the degree equation forces order zero. Both cochains are supported on \(x_0\), whether or not that chord survives to cohomology.

Fix \(p_0\in L\) and take the reverse cap with an incoming end and an ordinary boundary point constrained to \(p_0\). Specify the boundary coordinate, including its scale in a local half-disk, and the perturbation on this parametrized cap. Its order-zero count defines a functional \(B_{p_0}\) on the degree-zero chord line. Indeed its constrained index on an input \(x\) of ordinary degree \(q\) is \(-q\) at order zero. Glue the two caps at their Floer ends. The resulting domain is a smooth disk with one marked interior and one marked boundary point. There is no free translation or conformal parameter to divide out at fixed length. Varying the length varies the Floer data in the unique marked conformal type.

For \(C_Z\) take total order \(j\). At any fixed length we can turn the perturbation off and interpolate the almost complex structure to the regular ordinary disk data. The mark on the core consumes the entire order. In particular it cannot escape onto a boundary bubble, and a sphere at the mark is excluded by \(Hj=p<n\). There are no other nonconstant bubbles or stable constant trees. The oriented count at fixed length is therefore the signed ordinary evaluation degree \(F_Z\), using the order of normals \(N_Z,T_{p_0}L\). The unconstrained comparison at total order zero gives the constant disk at \(p_0\), with degree \(+1\).

At infinite length the marked cap still consumes the whole order. For a chord of degree \(q\) the two cap indices at their respective orders are \(q\) and \(-q\). Every intervening nonstationary order-zero strip increases degree strictly, by regularity and free translation. Hence both chords must be \(x_0\) and there is no intervening breaking. Apply the end comparison above. In the determinant conventions of the cap operations the two identities read
\[
      F_Z=\epsilon\, B_{p_0}(C_Z),\qquad
      1=\epsilon\, B_{p_0}(C_X)
\]
with the same \(\epsilon\in\{1,-1\}\). Indeed the two gluings contract the same chord line, and the only extra normal has even real dimension \(2p\), with its complex orientation. Before the incidence constraint the two cap indices differ by \(2p\). Thus the order of determinant factors is the same modulo even exchanges. There is no change of the spin framing or of the convention at the boundary evaluation. Relative classes can be retained throughout, as the weights of the two pieces multiply. The second equation shows that \(B_{p_0}\) is nonzero on this one-dimensional line. Consequently
\[
              C_Z=F_Z C_X
\]
as cochains for the chosen data. This argument never divides by a Floer unit in cohomology.

For precision, the divisor restriction on the data does not change the categorical operation. In the rigid cap problems the output degree bounds the total order from above even for arbitrary sufficiently close data, because it is a topological index formula. A limit with the restricted data must satisfy the lower bound at the incidence. At equality the preceding compactness and index argument leaves just the transverse unbroken solutions, and below it the limit is empty. Energy is bounded uniformly by monotonicity and the compactly supported perturbation terms. Thus nearby generic data compute the same cap counts with the same chords. Equivalently one can keep the Hamiltonian ends fixed and take a generic extension on the remaining domains. The invariant length-zero class is the one of \cite[(2.5.2)--(2.5.7)]{She}. Its closed unit acts by \(1_L\). This proves the lemma, with the ordinary orientation test of \cite[Appendix A, (40)]{Sym}.
\end{proof}

\subsection{The comparison on a mutation overlap}\label{sec:mixcap}
Let \(L_0,L_1\) denote the two tori of Section~\ref{sec:uniform} in their common form, with systems on the exact Floer support. In this paragraph \(H=1\). Write \(C_0\) for their intersection-zero strip complex and \(d_0\) for its differential. Its cohomology is nonzero by the local calculation. Take the same small self data as in Lemma~\ref{lem:cap} for each torus, and use transverse mixed chords in the sublevel. The order-zero triangles and units act on the order-zero strip complexes. Here all orders refer to intersection with \(D\), including on the mixed domains.

\begin{lemma}\label{lem:overlap}
On this support the two holonomy polynomials \(F_{Z_j}(L_i)\) agree, in the markings of the signed exchange rule.
\end{lemma}
\begin{proof}
Use the compactified domain interval for the one-input closed--open operation, with one incoming and one outgoing boundary puncture and one interior point. In the interior of the interval one may put the point at \((0,q)\) on a strip, \(0<q<1\). At its two ends the stable domains have the following pieces:
\[
 \begin{array}{cl}
 i=0 & \text{outgoing self cap on }L_0
       \quad+\quad \text{triangle with inputs mixed, self},\\
 i=1 & \text{outgoing self cap on }L_1
       \quad+\quad \text{triangle with inputs self, mixed}.
 \end{array}
\]
They are the two compositions with a length-zero operation in the Hochschild equation of \cite[Section 2.5]{She}. Choose compatible strip-like ends also at the new punctures of these stable domains. Near an endpoint take the perturbation obtained by gluing the corresponding cap and triangle with \emph{self Floer data on the intervening neck}. The moduli of the four real markings on the double have one real parameter, and boundary plumbing gives a collar at each endpoint. Equivalently glue the two half-disk coordinates with positive real plumbing parameter. After the translation normalizing the interior point, these collars fill the two ends of the height interval. Interpolate on its compact remainder relative to the mixed strip ends. In particular the equation near the approaching mark is allowed to depend on \(q\).

Impose \(Z_j\) and take total order \(j\). At a fixed smooth domain the incidence subtracts \(2j\) real dimensions. Varying the domain adds one, so the rigid parametrized count uses strips of index \(2j-1\) and the one-dimensional count uses index \(2j\), before the constraint and parameter. For \(q\) in a compact subinterval a boundary bubble cannot contain the interior mark. At the ends the mark is retained on the cap core. In each case its component has order at least \(j\), so all other parts have order zero. The data on the added neck have bounded energy contribution as above. No sphere or further unperturbed nonconstant disk is possible. Regularity on the compact part is obtained by the domain-dependent variations already described. A generic path is chosen relative to the regular end data. At the two domain faces the sum of constrained indices of the pieces is zero. Thus only rigid caps and triangles occur there, with no additional nonstationary strip. Their gluings have the prescribed-end description above. In the interior the remaining codimension-one faces are the breakings at either mixed end, with the unmarked strip of order zero. In particular the argument does not require that the two full curvatures coincide.

For clarity about the signs, make the same construction with no interior constraint and total order zero. Let \(U_i\) be the resulting two end maps, including the end ordering signs, with the two interval boundary signs written as a difference. These are the two unit actions up to the signs for suspension of the mixed input. Each is invertible on \(H(C_0)\). Indeed the order-zero cap represents the unit there. The proof is the unit homotopy of \cite[Section 2.4]{She}, with the order-zero triangle on one end and translation-invariant strip data on the other. All components in this homotopy have order zero, and a regular strip of index zero is stationary. One may equivalently use the disk with an unconstrained interior point as the unit cap throughout. Fixing an extra unconstrained point to prescribe its coordinates changes no count. An interpolation between such cap data has no contribution to a degree-zero chord from a degree-\((-1)\) chord.

The interval boundary gives \([U_0]=[U_1]\) in the unconstrained case. In the constrained case Lemma~\ref{lem:cap} multiplies the corresponding cap cochain by \(F_{Z_j}(L_i)\). The end chord is still the degree-zero self chord. The mixed input and output parities are unchanged, the interior normal is even, and the gluing signs are therefore identical to those in the unconstrained case, separately at each end. Pairing a closed mixed input with a closed dual output kills both kinds of strip breaking. We obtain
\[
        F_{Z_j}(L_0)[U_0]=F_{Z_j}(L_1)[U_1]\quad\text{on }H(C_0).
\]
The common map is invertible and the space is nonzero. This proves the claim.
\end{proof}

\subsection{The ordinary-degree part of the strip complex}\label{sec:ordinary}
We specify the filtration used to compare the other disk counts with the category. This will also fix the normalization of the degree-one tangent classes and of the trace. The letter \(L\) here denotes a torus of this construction or a product of unitary groups as in Section~\ref{sec:matrix}. Use \(N=2H\) as above. In this subsection write \(\mu^1\) for the raw strip operator in the convention of \cite[Section 2.3]{She}. The conversion to \(d\) will multiply it by a fixed scalar in each parity.

\begin{lemma}\label{lem:ordinary}
One can choose small self Floer data so that the ordinary part of the complex with equal systems has zero differential and identifies with \(H^*(L;\C)\). Under this identification the order-zero product is the ordinary cup product up to the fixed degree signs of the cap convention, the unit is the ordinary unit, and the trace in top degree is the integral up to one dimension sign. The derivative of the ordinary differential at equal systems, acting on the unit as the second character varies, gives the infinitesimal character in degree one up to one uniform sign. All these statements concern the same strip, triangle and cap data.
\end{lemma}
\begin{proof}
Use a perfect Morse function. On a circle take a height function. On \(U(h)\) one can use \(\operatorname{Re}\mathrm{tr}(AU)\) with \(A\) positive diagonal and distinct diagonal entries. The critical equation says that \(AU\) is Hermitian. Its square is then \(A^2\), so the solutions are the diagonal signs. At such a diagonal \(D\) the Hessian on skew-Hermitian matrices \(B\) is \(\mathrm{tr}(AD B^2)\). The coefficients are nonzero signed diagonal entries and nonzero sums of pairs of signed entries. There are \(2^h=\dim H^*(U(h);\C)\) critical points. Take sums on products. A small graph of the differential gives exactly these chords.

Close every self chord by its short path. With respect to ordinary chord degrees the strip and triangle contributions of order \(a\) have degree \(1-Na\) and \(-Na\), respectively. This is the relative Fredholm index formula, since the closed boundary problem differs from the local one by Maslov index \(Na\). The order-zero equations give a complex and its cohomological product, by taking order zero in the strip and polygon identities. We identify them directly.

Let \(A\) be a smooth cycle in \(L\) of codimension \(p\), representing a cohomology class by duality. One may use a finite smooth singular chain with its faces, with the evaluation problems transverse to every face. All chain formulas below use the corresponding signed sum, so internal faces cancel. Denote by \(P(A)\) the order-zero outgoing cap with a fixed boundary marking constrained to \(A\), and by \(B(C)\) the reverse cap with a boundary marking constrained to a complementary cycle \(C\) of codimension \(d-p\). The parametrizations and end coordinates are fixed as for \(B_{p_0}\). The indices for a chord of degree \(q\) are \(q-p\) and \(p-q\), respectively. Thus \(P(A)\) and \(B(C)\) are supported on chords of degree \(p\). They are a cycle and a dual cycle. Indeed the one-dimensional cap problems have only simplex faces and order-zero strip breaking. With an arbitrary chain this is the chain map equation, with a degree sign for the simplex boundary. The sign depends only on the dimensions, by ordering the simplex, the evaluation normal and the chord line. Fix signs successively in the input degrees so that the differential of the outgoing cap is the outgoing cap of the cochain boundary. Normalize degree zero by the unit cap.

Glue the two ends at prescribed length, then deform to the ordinary disk with these two fixed boundary evaluations. All domains in this deformation are parametrized. At order zero there is no nonconstant bubble. The unperturbed maps are constant, with surjective real disk operator and kernel \(T L\). Transverse evaluation on the diagonal therefore counts \(A\cap C\) with a common sign. At infinite length there is no additional strip, since the inequalities on the degrees of the two cap chords force both to be \(p\). By the end comparison of Section~\ref{sec:mark}, the pairing \(B(C)P(A)\) equals the intersection pairing up to a sign depending only on the degrees and dimension. Nondegeneracy gives injectivity on ordinary cohomology. The chord count gives equality of dimensions already on chains, so the ordinary differential vanishes and \(P\) is an isomorphism on cohomology.

Joining two outgoing caps, an order-zero triangle and a reverse cap with complementary constraint gives the triple intersection test for the product. The glued domain has three fixed boundary evaluations. The same argument gives ordinary multiplication with the prescribed degree signs. Similarly join the outgoing cap in degree \(d\) to the incoming cap with unconstrained interior point defining \(\langle\OC^0(-),1\rangle\). The constant disks count the degree of the zero-cycle in \(L\). For the unit, join the reverse point cap to the unconstrained outgoing cap as in Lemma~\ref{lem:cap}. The long-neck limits in these tests consist only of rigid pieces. The total fixed-length index is zero, a nonstationary intermediate strip would use positive index and the other regular pieces have nonnegative index. All signs in the tests are common for given degrees and dimension: on the constant disk the comparison is the direct orientation of \(T L\) with its evaluation normals. On the broken disk the matching chord lines appear once in each duality order, and the signs of the permutations depend only on the ranks and index parities. In particular no auxiliary choice of basis in a chord line can change the result. These comparisons are natural under transport of a brane and its orientation. One can also absorb the product signs by the usual graded cup conventions. For the exterior generators used below it suffices to keep the fixed signs: two orderings of complementary cycles differ by the ordinary graded interchange, and all the primitive degrees are odd. In the latter assertion the operation signs are determined by the degrees modulo two, apart from the rescalings of \(P\), whose product is symmetric in the two input degrees.

In the test for the trace a term of order \(a\) requires ordinary input degree \(d+Na\). Hence the trace vanishes below degree \(d\) and has no positive-order term. All order-zero local transports in the constant-disk comparisons cancel for equal systems. The fundamental class input and the unit cap agree by forgetting the unconstrained boundary evaluation and interpolating on the parametrized cap, or by testing both against \(B_{p_0}\) as above.

Finally use two characters on labelled copies of \(L\). At the ordinary boundary mark of an outgoing cap change the label and insert a coefficient in the Hom line. The two boundary arcs transport that coefficient to the ends. For order zero this gives the same cap chain map from cochains with the ratio system. Along a simplex trivialize the Hom line on the simplex itself. The transport at a face is that of the restricted coefficient, and gluing at a chord composes transports. Thus the chain map equation just proved holds also over the dual numbers. The order-zero strip operator squares to zero there even for different characters, since the curvature difference has positive order. Take the system ratio with holonomy \(1+\epsilon\,\xi(\gamma)\), \(\epsilon^2=0\). In the short exact sequence with submodule \(\epsilon\C\) and quotient \(\C\), the connecting map sends \(1\) to \(\xi\) with the sign of the transport convention. This can be computed by lifting the constant value along a loop and taking the difference at its endpoints. Naturality of the connecting map and the central cap isomorphism give the derivative assertion. This argument only uses the order-zero complexes over the dual numbers. In particular it requires no exchange of cohomology with a nonflat scalar extension.
\end{proof}

The preceding proof also gives the ordinary calculation for the quaternionic brane of Section~\ref{sec:quaternion}. There use Maslov order, with minimal number \(2n\), and a perfect Morse function from a diagonal height on quaternionic planes. Its critical planes are coordinate planes and the Hessian weights are differences of distinct heights, each repeated four times. The zero-class comparisons can be made with perturbations small enough that there is no bubbling. In fact the areas of disks in nonzero relative classes are nonzero integer multiples of \(n\), and the end actions and curvature integrals in the comparisons can all be made arbitrarily small independently of neck lengths. Negative orders are excluded by energy. Inserting a transverse closed cycle in the constant-disk test gives restriction to \(L\), up to the fixed degree convention. The argument for this brane will need only the vanishing and generation of these restrictions.

\subsection{The initial incidence polynomial}
Write \(P_\lambda\) for the primal Pl\"ucker section whose column set is the set of south steps of \(\lambda\) in an \(r\)-by-\(k\) rectangle, with \(P_{\max}\) the minor of the first \(r\) columns. Let \(v_\lambda\) be the leading exponent of \(P_\lambda/P_{\max}\) on the rectangles network. By \cite[Proposition 14.4]{RW},
\[
 (v_\lambda)_\mu=\operatorname{MaxDiag}(\mu\setminus\lambda).
\]
In particular for the single row \(\mu=(j)\) of width \(j\) the entry is \(1_{\lambda_1<j}\). The first south step has zero-based index \(k-\lambda_1\), so this is precisely the condition that all south steps be among the last \(r+j-1\) columns. Put \(w_\lambda=1_{\lambda_1<j}\). All the sections with \(w_\lambda=1\) vanish on \(Z_j\). Among the cyclic sections exactly \(j\) have this property, and \(w_{\max}=0\).

Use the small-radius rectangle torus with its adjusted K\"ahler metric. All Pl\"ucker sections are nonzero there by pointedness. For an integrable holomorphic disk in the count with boundary winding \(\nu\), let \(b_\lambda\) be its intersection with the zero divisor of \(P_\lambda\). Then \(b_\lambda\ge w_\lambda\), with equality for cyclic sections by the total intersection order. In particular \(b_{\max}=0\). The argument principle on the boundary, where the leading term dominates, gives
\[
        \langle v_\lambda,\nu-e_{(j)}\rangle=b_\lambda-w_\lambda\ge0 .
\]
For the rectangle valuation the convex hull of the \(v_\lambda\) is the Pl\"ucker polytope of the valuation \cite[Lemma 16.2 and Theorem 16.12]{RW}. Multiplying it by \(n\) and subtracting the sum of the cyclic valuations gives the anticanonical body containing zero in its interior. The pairing with this sum is zero by the cyclic equalities. The displayed inequalities therefore imply \(\nu=e_{(j)}\). This exclusion also holds for generic data sufficiently close to the integrable data, by compactness and the minimal-order argument excluding bubbles. Thus \(F_j\) is a constant times the single holonomy variable \(A_{(j)}\).

To fix the constant, use the \(k\) roots closest to 1. They uniquely maximize the real part of the root sum. More explicitly, use the ordered roots \(\exp(2\pi i(j-(k-1)/2)/n)\), \(0\le j<k\). At increasing column indices \(l_1,\ldots,l_k\) the alternant is
\[
       (2i)^{\binom k2}\prod_{\alpha<\beta}
                   \sin\!\left(\frac{\pi(l_\beta-l_\alpha)}n\right).
\]
All normalized minors are positive. Positivity of the exchange rule places this point in every seed, and the strict maximum gives a simple eigenvalue. The quantum character at it takes \(c_j(Q)\) to the \(j\)-th elementary symmetric function of the roots, by the ordinary Grassmannian quantum presentation under annihilator duality. The normalized mirror minor for the single row in our west-step convention is the same elementary symmetric function, by the alternant formula. Its value is nonzero, so the constant is \(+1\).

Write \(F_j=F_{Z_j}\). By Lemma~\ref{lem:overlap}, \(F_j\) transforms by exactly the same coordinate change as the potential at each mutation. Equality on the dense mutation overlap is an equality of rational functions and both chart expressions are regular. It follows that in every chart \(F_j\) is the expression of that normalized mirror minor. This proves Theorem~\ref{thm:seed}, since the \(c_j(Q)\) generate and their elementary symmetric values recover the root set. In particular all primitive factors indexed by points in the union of the cluster tori are detected, even when no single seed contains the whole eigenvalue fibre.

\section{Periodic sets and matrix coordinates}\label{sec:matrix}
If \(h>1\) is the stabilizer order, \(I\) is the inverse image of an aperiodic \(k/h\)-set under the power map \(z\mapsto z^h\) on the root torsor. For even \(h\) we may treat all such orders at once. For odd \(h\) we use the precise value of \(h\) to specify a unitary group.

\subsection{All sets stable under negation}\label{sec:quaternion}
We recall Long's quaternionic detection calculation \cite[Theorem 2]{LongH}.

Let \(k=2a\), \(n=2b\). The quaternionic real form
\[
             H=\G_{\mathbb H}(a,b)\subset\G(2a,2b)
\]
is the fixed set of the anti-symplectic involution induced by a quaternionic structure. It is Lagrangian. Its Schubert cells have real dimensions divisible by four, with no cells of dimensions 1, 2 or 3. It is simply connected and spin, with \(\pi_2(H)=0\). Consequently its minimal Maslov number is \(2n\) and it is monotone, with \(m_0=0\). Use the trivial local system.

The Oh spectral sequence collapses by parity. In the filtered cohomology model, \(\CO^0(c_i(S^*))\) has classical leading term the restriction of this Chern class, where \(S\) is tautological. There is no positive-area contribution of degree \(2i<2n\). The odd-index classes restrict to zero. The even-index classes generate \(H^*(H;\C)\) by the quaternionic Grassmannian cohomology presentation (equivalently the equal-rank homogeneous-space presentation for \(\mathrm{Sp}(b)/(\mathrm{Sp}(a)\times\mathrm{Sp}(b-a))\)). The leading product is cup product, so filtered induction gives surjectivity of \(\CO^0\) onto \(\HF^*(H,H)\). Thus it hits exactly \(\binom{b}{a}\) characters. Vanishing of every odd-index elementary symmetric function says that the root polynomial is even. Exactly \(\binom{b}{a}\) sets have this property. This gives all of them, including any with a larger even stabilizer.

In particular
\[
 \QH^*(X)/(c_1,c_3,\ldots,c_{2a-1})
 \ \xrightarrow[\ \cong\ ]{\ \CO^0_H\ }\ \HF^*(H,H).
\]
This is the quotient by odd \emph{indices} of the Chern generators. All classes involved have even cohomological degree. The quotient can be smaller than \(\QH_0\), as Section~\ref{sec:six} illustrates.

\subsection{The scalar problem for an odd stabilizer}
Suppose \(k=ha,\ n=hb\), with \(h>1\) odd. Write
\[
 c=b-a,\qquad u=ac,\qquad Y_1=\G(c,b),\qquad Y_h=\G(hc,hb).
\]
Take a root set with stabilizer exactly \(\mu_h\). Write it as the full inverse image of \(J\) under \(z\mapsto z^h\). Then \(J\) is an aperiodic \(a\)-element set of roots of \(z^b=(-1)^{a-1}\). The sign uses oddness. We construct a monotone \(U(h)^u\) in \(Y_h\) from a torus for \(J\) in \(Y_1\). We use the specific seeds produced by Section~\ref{sec:cover}.

Let \(U_h\subset Y_h\) be the open set where every interval of \(c\) consecutive \emph{blocks} of \(h\) coordinates gives an invertible projection. Denote the sum of these \(b\) reduced determinant divisors by \(D_h\). Then \(-K_{Y_h}\sim h D_h\). The diagonal action of \(U(h)\) on the \(b\) blocks preserves \(U_h\). Let \(\mathbb T=(S^1)^h\subset U(h)\) be the diagonal torus.

\subsection{Controlling the scalar radii}
Choose the reduction of Theorem~\ref{thm:braid} for the Fourier plane of \(J\). Every deletion removes a generator that still occurs in the shorter word, since a missing generator would preclude freeness.

Use the product descriptions proved in Section~\ref{sec:operations}. First or last deletion introduces the extra coordinate \(A\) or \(B\), respectively, and the extra mutable ratio is a monomial on the shorter seed times \(A^{-1}\) or \(B\). The other mutable ratios agree on corresponding seeds. For a shift, use the sequence of exchanges in \eqref{eq:shift} before identifying the ratios with those of the shifted seed.

Following the reduction backwards gives \(u\) multiplicative parameters on the open \(\G(a,b)\), monomially equivalent to a mirror seed containing \(V_J\). Choose radii on the shorter chart, then \(A\) sufficiently small or \(B\) sufficiently large. This makes \emph{all} mutable \(y_l\) arbitrarily large. Shifts preserve this condition.

To pass to \(Y_1\), take the annihilator with alternating coordinate signs, so complementary minors agree up to a common scalar, then apply the left twist of \cite[Section 7]{RW}. By \cite[Theorems 7.2--7.3 and Propositions 7.4 and 7.8]{RW} the seed torus is identified monomially with its primal network torus, including after mutations. The mutable network parameters are \(y_l^{-1}\), since the rectangles quiver of \cite[Definition 3.8 and Figure 4]{RW} is reversed from the chamber convention above. In detail the rectangle arrows increase one grid index and decrease both diagonally. A change of normalizing frozen minor does not affect these ratios. Thus the mutable network radii can all be made small. The remaining \(b-1\) radii can be set as desired by column rescaling. Indeed mutable ratios are invariant, and the column torus modulo scalars acts by translations on the chart torus, faithfully and with dimension \(b-1\). The twist intertwines column scaling with inverse scaling. These rescalings can be applied after the construction. We obtain the scalar torus of Theorem~\ref{thm:seed} in its small-radius description.

\subsection{From a reduction word to holonomies}\label{sec:compute}
We give an explicit formula that includes the frozen coordinates. This works for the scalar Grassmannian by itself as well. Let \(A\) denote normalized mirror seed variables on the \(\G(a,b)\) input, and \(X\) the network coordinates of its image under signed annihilator and left twist. Superscripts on tuples below are integer exponent matrices acting by rows. In the rectangles seed put
\begin{equation}\label{eq:net}
 R_{ij}=\frac{A_{ij}A_{i-1,j-1}}{A_{i-1,j}A_{i,j-1}},\qquad
                  X_{ij}=\frac{R_{ij}}{R_{i+1,j+1}} .
\end{equation}
Use \(A_{0j}=A_{i0}=1\) and \(R_{ij}=1\) when \(i>a\) or \(j>c\). Denote the resulting matrix in \(X=A^{\mathcal B}\) by \(\mathcal B\).

Here is a verification of \eqref{eq:net}. We know the transformation is monomial by \cite[Theorem 7.3]{RW}. Compute the inverse by the right twist on the output frame \(M\), writing \(N\) for the right-twisted frame. The column \(N_s\) pairs to one with \(M_s\) and to zero with the next \(c-1\) columns. Thus the wedge of the first \(j\) right-twisted columns starting at \(s\) is dual, up to the volume form, to the wedge of the remaining \(c-j\) original columns of this window, divided by the window determinant. Indeed the first \(j\) columns pair triangularly with diagonal one and annihilate the remaining columns. In particular consecutive maximal minors invert.

For the \(i\)-by-\(j\) rectangle the south-step set consists of the first \(j\) positions of the window starting at \(a-i\), and the first \(c-j\) positions of the window starting at \(a+j\), using zero-based cyclic indices. Apply the wedge identity to both. The numerator of the resulting minor of \(N\) is the minor of \(M\) on the two remaining intervals. Its partition is \((a^j,i^{c-j})\), using exponents for row multiplicities. The two denominator windows have partitions \((i^c)\) and \((a^j)\). For normalization one multiplies by the window minor for \(\emptyset\). The signs are positive in increasing Pl\"ucker conventions, also seen by taking positive network data. Applying the valuation formula of \cite[Proposition 14.4]{RW}, the exponent of \(X_{pq}\) in \(A_{ij}\) is therefore
\[
  \min(p,q)-\min((p-i)_+,q)-\min(p,(q-j)_+)
                      +\min((p-i)_+,(q-j)_+).
\]
This formula includes the boundary cases by cancellation. It counts positive integers \(l\) with \(0\le p-l<i,\ 0\le q-l<j\). Taking the two first differences gives \(R_{ij}=\prod_{l\ge0}X_{i+l,j+l}\), ending at the grid boundary, which proves \eqref{eq:net}.

Mutate the full matrix \(\mathcal B\) by the ordinary exchange-matrix rule at each actual mutation, keeping even the frozen-frozen part. This follows by substituting the two coordinate mutation formulas, as in \cite[Proposition 7.8]{RW}. The mutable ratios in \eqref{eq:ratio} are inverses of the corresponding network parameters. The shift instructions in \eqref{eq:shift} specify the actual mutations, with the new slot for \(\bar X_p\) inherited from \(X_p\), \(p<t\). A deletion just puts aside one mutable slot, which is never mutated again. Both operations keep the ratio identities for the remaining slots by Lemma~\ref{lem:shorten}.

List the multiplicative coordinates \(s_\nu\) in deletion order and then terminal letter order. The deletions and shifts in Section~\ref{sec:operations} give \(s=A^P\) in the resulting ambient mirror seed for an integral unimodular matrix \(P\). To implement this, carry each chamber variable as a monomial in the ambient seed. At a shifted exchange the two numerator terms have exponent rows \(v,w\) with difference equal to the signed ambient exchange row. Remove the common Laurent monomial of exponent \(\min(v,w)\) componentwise. The remaining sum is the ambient exchange numerator, so the new chamber variable is again an explicit monomial. All changes are invertible over the integer lattice. The terminal letters are their own chamber coordinates because each colour occurs only once.

Evaluate \(s\) by the shortening operations directly on \(V_J\). These expressions are defined even when some intermediate ambient seed variables vanish. With \(\mathcal B\) the \emph{final} matrix, the two answers are
\begin{equation}\label{eq:hol}
 \boxed{\displaystyle A(V_J)=s(V_J)^{P^{-1}},\qquad
     \rho_{\mathrm{prod}}=A(V_J)^{(\mathcal B P^{-1})^t}.}
\end{equation}
In fact \(X=s^{\mathcal B P^{-1}}\), and the columns of that exponent matrix are the winding vectors of the product circles. Fixed rescalings change none of the windings. The first answer gives the scalar network holonomies, the second the product-circle or determinant holonomies below. The script \texttt{charts.py} implements the formulas using \texttt{gallery.py} and \texttt{cyclotomic.py}. It outputs actual one-based mutation slots, exact holonomies and, with \texttt{--json}, the integer matrices.

\subsection{Lifting the coordinate maps}
Replace every scalar letter by an \(h\times h\) complex matrix and use
\[
              B_i(A)=\begin{pmatrix}A&-1_h\\1_h&0\end{pmatrix}_{i,i+1}.
\]
Use block LU factorization with unit lower triangular factor, defined by invertibility of the leading block submatrices. This defines the matrix version of \(\mathrm{BS}(\gamma)\). All its LU entries and the inverses of the diagonal pivots are regular functions there. For the rectangle word the same column calculation as in Section~\ref{sec:cover}, now with blocks, gives the open set on the complementary Grassmannian where all cyclic block projections are invertible.

All shifts are biregular in this setting. Use \(A'=-U_{ii}^{-1}U_{i,i+1}\). Indeed, if the two-by-two block after elimination of the first \(i-1\) positions of \(G\) is
\(\left(\begin{smallmatrix}H&T\\ PH&PT+K\end{smallmatrix}\right)\),
the corresponding block of \(B_i(A)^{-1}G B_i(A')\) is
\[
                   \begin{pmatrix}K&-PH\\ AK&H-APH\end{pmatrix}.
\]
The new pivots are \(K,H\), since subtracting \(A\) times the first block row from the second leaves \((0,H)\). The parameter \(A\) is recovered as the new \((i+1,i)\) entry of the lower factor. Reversing the calculation gives the inverse. The first deletion works as before, since an upper factor with diagonal blocks \(D_j,D_{j+1}\) and block \(T\) above them passes through a letter \(Z\) by replacing it by \((D_jZ+T)D_{j+1}^{-1}\) and swapping the diagonal blocks. This is invertible successively. The last deletion uses the same \(B=a_m+H^{-1}T\) in the written order. The block of the prefix upper factor after the last multiplication is \(\left(\begin{smallmatrix}HB&-H\\K&0\end{smallmatrix}\right)\), making the product description immediate. At the terminal word the space is a product of \(b-1\) copies of \(GL_h\), since at each cut between positions only one generator crosses it, and its parameter must be invertible.

To specify the annihilator convention, reverse the ambient block order in the first \(a\) block columns of the rectangle product, and renormalize the top \(a\) blocks of the resulting frame to the identity. If this gives \(\binom{1}{V}\), take the row frame \((-V\ \ 1)\) and multiply block column \(i\) by \((-1)^i\). For the block left twist, in an \(hc\)-row frame \(M\) with block columns \(M_i\), define columns \(N_i\) by
\[
             N_i^t M_i=1_h,\qquad N_i^t M_{i-j}=0\quad(1\le j<c).
\]
All cyclic block projections of \(N\) are invertible by block triangularity. The right twist is inverse by the transposed equations. These formulas are independent of the frame as maps of Grassmannians. All maps respect block direct sums. In particular their restrictions to diagonal data give \(h\) separate scalar maps. They are equivariant for simultaneous conjugation and the corresponding change of basis on the \(h\)-dimensional factor, allowing for the dual action under transposition. The two dualizations cancel. In column-frame notation, replacing every parameter by \(gA g^{-1}\) left multiplies the output column frame \(N^t\) by \(1_b\otimes g\), up to right multiplication by \(1_c\otimes g^{-1}\). Column rescalings used above are scalar on each block.

This gives a regular open embedding
\[
                   \Phi_h:(GL_h)^u\longrightarrow U_h .
\]
Only the specified reduction word is used. The function \texttt{frame} in \texttt{blocks.py} evaluates this map by reversing the operations on the word. Its tests include recovering noncommuting inputs, equivariance, the inverse twist and restriction to diagonal data.

\subsection{Making the compact group exact}
Let \(\rho_\nu>0\) be the radii in the product coordinates built above, and write the matrices there as \(\rho_\nu M_\nu\). Consider the compact group \(K_h=\prod_{\nu=1}^u U(h)\) in the \(M_\nu\) coordinates. We need a positive metric on the compact Grassmannian for which its image is exact in \(U_h\).

On a fixed compact neighbourhood of the unitary matrices in the rescaled coordinates, the entries of \(M_\nu^{\pm1}\) can be approximated arbitrarily closely by regular functions on \(U_h\). We may use slightly larger compact neighbourhoods and then take derivatives on the smaller ones by Cauchy estimates. The assertion holds at the terminal word and is invariant under regular isomorphisms. For a first deletion the global lower-factor entry on the longer word is
\[
                         C=L_{i+1,i}=A^{-1}+L^{\rm short}_{i+1,i}.
\]
With the shorter compact set fixed, take the radius of \(A\) so small that \(\|CA-1\|<1/2\). Then \(A^{-1}=(CA)^{-1}C\) is approximated by the geometric series, using global regular functions. For a last deletion \(B^{-1}=-U_{ii}^{-1}U_{i,i+1}\) is globally regular on the longer space. For \(B\) sufficiently large we have \(\|a_m B^{-1}-1\|<1/2\). Approximate \(B=(a_m B^{-1})^{-1}a_m\) the same way. Every regular function from the shorter factor pulls back to a function regular on the deletion open set, a principal localization. For a first deletion one only inverts \(\det A\). For a last deletion one only inverts the preceding principal minor of size \(ih\), which is the final one times \(\det(B^{-1})\). These inverses are approximable by what was just proved. This completes induction. All size requirements are compatible with the choices of scalar radii.

Apply the metric construction of \eqref{eq:model} to approximate, then impose exactly, a small positive multiple of
\[
                  \sum_\nu \big(\|M_\nu\|_{\rm HS}^2+
                                   \|M_\nu^{-1}\|_{\rm HS}^2\big)
\]
near \(K_h\), using the primitive associated to the section with divisor \(hD_h\). Here HS denotes the Hilbert--Schmidt norm. The potential is strictly plurisubharmonic and critical along the unitary matrices. The construction is global by the same growth estimate and regularized maximum. Average the metric potentials over \(U(h)\) if necessary, using the invariant reference metric, so the form is invariant. The prescribed potential already is invariant. Its primitive is zero on \(K_h\), which has half the real dimension of \(Y_h\). This proves exactness and the Lagrangian property.

In what follows \(K_h\) denotes the image with these radii. It is parallelizable. Its fixed locus for \(\mathbb T\) is the product of \(h\) copies of the scalar torus \(K_1\), inside the component \(Y_1^h\) of \(Y_h^{\mathbb T}\). Indeed all the chart formulas separate on diagonal matrices. Choose the left translation framing on the compact group. The scalar product framing gives the spin of Theorem~\ref{thm:seed} since it is related to the network framing by an integral monomial map. Explicitly, if the scalar network coordinates in the product parameters \(s_\nu\) are \(X_l=\mathrm{const}_l\prod_\nu s_\nu^{M_{l\nu}}\), give determinant circle \(\nu\) holonomy \(\prod_l A_l(V_J)^{M_{l\nu}}\) in normalized seed coordinates. Each diagonal copy induces the same isomorphism \(H_1(K_1)\to H_1(K_h)\), given by the determinants.

For every relative disk class,
\begin{equation}\label{eq:blockmaslov}
       \omega(\beta)=h\,\beta\cdot D_h=\mu(\beta)/2 .
\end{equation}
The first equality follows from exactness and the relative Chern formula. For the second, the difference vanishes on spheres. It suffices to check a finite-index sublattice of boundary loops, since \(Y_h\) is simply connected. Take a scalar disk and repeat it identically on all \(h\) diagonal factors. The boundary represents \(h\) times the corresponding determinant winding. Each block determinant restricts to the \(h\)-th power of the scalar one. The tangent bundle pair of the repeated disk is the scalar pair tensored with \((\operatorname{Mat}_h(\C),\operatorname{Herm}_h)\), so its Maslov index is multiplied by \(h^2\). To see the boundary assertion, differentiate the chart at scalar matrices. Products and inverses differentiate by the scalar derivative tensored with the identity. Transposition on matrix entries preserves the real space of Hermitian matrices, and the two transpositions cancel. A tangent \(i\R\) of a scalar circle is thus replaced by \(i\operatorname{Herm}_h\). This proves \eqref{eq:blockmaslov} by the scalar assertion. A scalar Maslov-two disk in one diagonal factor with the other factors constant gives a relative class of order one, since block determinants on the fixed component are products of scalar ones. Thus the minimal Maslov number is \(2h\) and \(m_0=0\).

There is a useful distinction between the two diagonal tests in the Maslov argument. The repeated disk has boundary winding \(h\) times a determinant generator and computes the phase defect on a finite-index subgroup. Once the defect vanishes, a disk on a \emph{single} diagonal factor computes the minimal positive Maslov number. For the second test one only needs a relative class. The rectangle potential is nonzero, and every seed expression represents that same nonzero rational function, so the scalar torus has a class of Maslov index two. The diagonal product map carries it to a class with total block order one, independently of the choice of almost complex structure.

\section{Periodic disk counts}\label{sec:fixed}
We compute two operations for \(K_h\) by ordinary torus localization on finite-dimensional reductions. The reductions here have compact zero sets, no boundary strata and a fixed parametrization of the disk. We give details because neither the regularity of all moving directions nor an equivariant transversality theorem can be assumed.

Write \(z=(z_\nu)_{\nu=1}^u\) for holonomies in the determinant coordinates. Use the same holonomies on \(K_1\) in the scalar product coordinates, with the translation framing on both groups. Let \(W_1(z)\) and \(F_j^1(z)\) be its signed disk and incidence polynomials. Thus a given scalar seed critical system is specified in these coordinates by the monomial change of basis. We weight by positive boundary winding, using the inverse parallel-transport convention as needed in \cite[Remark 3.5.4]{Sym}.

\begin{prop}\label{prop:period}
If \(z\) is a Morse critical system for \(K_1\), then \(K_h\) with holonomies \(z\) has self Floer cohomology of dimension \(2^{hu}\). For the rank \(ha\) quotient \(Q_h\) on \(Y_h\),
\[
 \CO^0(c_p(Q_h))=
 \begin{cases}
   0 & h\nmid p,\\
   F_j^1(z)\,1 & p=hj,\quad 1\le j\le a .
 \end{cases}
\]
We use the incidence orientation of \cite[Appendix A, (40)]{Sym}.
\end{prop}

\subsection{The two compact disk problems}
Take the boundary output \(p_0\in K_h^{\mathbb T}\) to be the same scalar point on every diagonal factor. Write \(t\) for total intersection with \(D_h\), so the Maslov index is \(2ht\). Use almost complex structures close to the integrable one, equal to it near \(D_h\).

\emph{The first differential.}
For \(t=1\), each disk meets a unique determinant divisor at one simple interior point, since all boundary loops lie in \(U_h\). The zero is in its smooth locus. Put this point at 0 and the output at 1, fixing all disk automorphisms. Require the output to be \(p_0\). The parametrized Fredholm index before constraints is \(\dim_\R K_h+2h\). Subtracting the boundary point constraint and the normal complex line to the divisor gives \(2h-2\). The order-one term of the geometric strip differential on a class \(\alpha\in H^{2h-1}(K_h)\), with output in \(H^0(K_h)\), is given up to the common sign by integrating
\begin{equation}\label{eq:tau}
                      \int_{S^1}\operatorname{ev}_{\partial}^*\alpha
\end{equation}
over this problem, weighting each class by holonomy. Here \(\operatorname{ev}_{\partial}(v,\theta)=v(e^{i\theta})\). The second boundary mark runs over the entire boundary minus the output. Its evaluation extends over the collision by the value \(p_0\). The extra interior marking is canonical and transverse in the domain variable, with its complex orientation. Lemma~\ref{lem:firststrip} below proves the formula in this strip model.

\emph{The closed--open operation.}
Represent \(c_p(Q_h)\) by rank drop for projection onto the last \(hc+p-1\) ordinary coordinates, ordering first by blocks and then within a block. This locus lies in \(\lceil p/h\rceil\) distinct block divisors, by taking the length-\(c\) block intervals contained in these coordinates. As in Section~\ref{sec:uniform}, the output degree is \(2p-2ht\), and a disk with the incidence requires \(t\ge\lceil p/h\rceil\). Spheres are excluded in the relevant range by \(p<hb\). In particular the result is zero unless \(p=hj\), in which case the only contribution is at \(t=j\), with scalar output. Put the incidence at 0 and the output \(p_0\) at 1. This problem has index zero. If desired, impose the incidence by its compact smooth resolution recording a line in the kernel of the projection. This gives the same fundamental cycle, is an isomorphism at corank one and is \(\mathbb T\)-equivariant. At \(t=j\) corank two is already impossible, since it would give vanishing order at least two at each of the \(j\) block divisors.

Both problems are compact for the indicated data. At the indicated order no positive disk splitting is possible, since the marked component consumes the entire order. The same holds for \(t=1\). A sphere has area at least \(hb\), greater than \(ht\). With a single boundary and interior mark there are no additional stable constant components. This proves compactness also for maps in the fixed parametrization. Constant disks cannot meet an incidence. In each problem a simple zero of a divisor equation, the only zero of that equation, gives the injective patch of Section~\ref{sec:uniform}.

For the closed--open operation the comparison with the category is precisely Lemma~\ref{lem:cap}, with \(H=h\). We now give the corresponding comparison for the first differential, using the same self Floer data. It is important that the order-one calculation be valid also for noncritical characters.

\subsection{Fixing the translation by the unique contact}\label{sec:firststrip}
Write \(N=2h\), so \(N\ge6\) here. Denote the order-one part of the geometric strip operator by \(\mu^1_{[1]}\). Under the order-zero identification of Lemma~\ref{lem:ordinary} it induces the first possible differential, of degree \(1-N\).

\begin{lemma}\label{lem:firststrip}
For \(\alpha\in H^{N-1}(K_h;\C)\) the coefficient of the ordinary unit in \(\mu^1_{[1]}P(\alpha)\) is the sum of \eqref{eq:tau} with the disk weights, up to a single sign independent of the disk class, \(\alpha\) and the system. Here \(P(\alpha)\) denotes the cap on a dual cycle for \(\alpha\).
\end{lemma}
\begin{proof}
Choose a smooth cycle \(A\) of codimension \(N-1\) in \(K_h\) dual to \(\alpha\), disjoint from \(p_0\). Smooth chains and generic intersections with their faces suffice, as before. Pair the desired output with the order-zero reverse cap \(B_{p_0}\). Its value on the ordinary unit is a sign by the constant-disk calculation.

\paragraph{A parametrized family.}
Use the strip \(\R\times[0,1]\) compactified at its two ends by ordinary boundary points. Write \(s,t\) for its coordinates in this proof only. Call the two points input and output. Require the input value to lie on \(A\) and the output value to equal \(p_0\). Keep the parametrization. For order one the additional condition is
\begin{equation}\label{eq:cutstrip}
                        v(0,t)\in D_h,\qquad 0<t<1,
\end{equation}
with \(t\) free, using the fixed-mark charts on page~\pageref{sec:moving}. There is exactly one simple contact, and it is in the smooth locus of exactly one component. The expected dimension for fixed data is
\[
        d+N-(N-1)-d-2+1=0.
\]
At one end of the family take ordinary disk data. At the other end insert a central strip of length \(2T\) with the fixed translation-invariant self Floer data, the origin at its midpoint. Attach the two fixed cap cores at its ends by translation. The core at the input is the outgoing cap with constraint \(A\), the core at the output the incoming one with constraint \(p_0\). Outside these cores the equation extends smoothly over the two ordinary points. The added datum is exactly the self strip datum on the growing middle, including near \(s=0\). On an initial compact parameter interval interpolate from the ordinary data to this form. This is a family of equations on parametrized disks, with no quotient by translations at finite length.

At the ordinary end \eqref{eq:cutstrip} fixes the free translation on the strip with two boundary points. To see its relation to the insertion in \eqref{eq:tau}, map the strip to the upper half-plane by \(z=\exp(\pi(s+it))\). With output at \(\infty\), the map
\[
                   z\longmapsto\frac{z-e^{\pi it}}{z-e^{-\pi it}}
\]
sends the contact to \(0\), the output to \(1\) and the input to \(e^{2\pi it}\). Interchanging the two strip ends reverses the circle parametrization. This is a bijection with the disk problem in \eqref{eq:tau} intersected with \(A\) at the second boundary evaluation. The collision value \(p_0\) misses \(A\). Conversely, in a translation-invariant Floer strip, a unique simple contact gives a unique translate satisfying \eqref{eq:cutstrip}. In both uses of the slice the normal derivative in the two variables translation and \(t\) is complex linear and nonzero in the holomorphic contact coordinate, up to the fixed choice of sign of translation. Its real determinant therefore has constant sign.

\paragraph{Finite lengths.}
At the ordinary end use a small transverse variation of the complex structure off \(D_h\), and choose \(A\) transverse to the second evaluation on the regular output problem. At bounded lengths use the core variations of Section~\ref{sec:mark}. Include also the problems obtained by omitting the contact and taking order zero. Their index with the two boundary constraints is \(1-N\), negative even after allowing the family parameter. At the ordinary end no constant disk satisfies the constraints. A sphere costs at least \(hb>h\). If the contact remains in the interior, it consumes order one and no other positive component can occur. If \(t\) tends to an endpoint, the value in \(D_h\) cannot converge to a boundary value in \(K_h\). A bubble at the limiting boundary point \((0,0)\) or \((0,1)\) must carry the contact and all the order. The remaining disk solves precisely the excluded order-zero problem. The two boundary constraints stay on the core since their locations are distinct from these points. Bubbling at a constrained boundary point alone would leave the contact on a component of order zero, also impossible. This proves compactness at finite lengths, including over the initial homotopy. With chains the possible face terms cancel.

\paragraph{The long central strip.}
For large \(T\) use the prescribed glued data. The energy bound is uniform. Pass to a broken limit retaining the middle \(s=0\) and the two cap cores. If the contact escapes to the boundary of the middle, its bubble consumes all the order. The input cap of order zero would have to emit a chord of degree at least \(N-1\). The reverse cap at the output would require a chord of degree at most zero. Every regular order-zero strip between them has nonnegative degree change, including the central strip with its now fixed boundary location. This is impossible. These inequalities are just the two cap indices \(q-(N-1)\) and \(-q\) and the index of a strip before translation. A sphere or additional component of positive order is again impossible.

It follows that the middle retains the contact. Its order is one and all other components have order zero. Write \(q_-,q_+\) for the input and output chord degrees of the middle in cochain order. Its unquotiented index is \(q_+-q_-+N\). It is nonstationary and translation invariant, so this index is at least one. Equivalently the slice with the free \(t\) has nonnegative index. The two cap inequalities and any intermediate breakings now give
\[
       q_-\ge N-1,\qquad q_+\le0,\qquad q_+-q_-+N\ge1 .
\]
All three inequalities are equalities, the two caps are rigid and there are no further nonstationary strips. Thus the middle is exactly a rigid strip modulo translation contributing to \(\mu^1_{[1]}\).

The central linearization augmented by \eqref{eq:cutstrip} is regular: the unquotiented kernel is the translation line, and translation together with \(t\) maps isomorphically onto the complex normal. The regular-end argument of Section~\ref{sec:mark} applies to both necks with the one prescribed length \(T\). In particular all sufficiently long problems are regular and exhausted by the gluings. This also justifies taking a generic interpolation relative to one fixed sufficiently long endpoint. There is no extra length to integrate over.

\paragraph{Orientation and transports.}
In the broken count contract the two pairs of matching chord lines in the order input cap, middle, output cap. The two matching degrees are fixed at \(N-1,0\). The orientation of the central translation line relative to the contact slice was computed above. The other finite-dimensional factors are the chosen normal of \(A\), the oriented tangent space at \(p_0\) and one complex line. Thus the permutation sign in this contraction is common to all the rigid triples. At the ordinary end the change of domain coordinates is orientation preserving on the disk and has the same circle sign everywhere. The framing is the same throughout the path. In particular no sign can depend on which determinant contains the contact. The weight of a glued disk is the product of the weights on the three pieces, by contraction of the same two Hom lines. In a short-path trivialization it is just the determinant holonomy around the closed boundary. We conclude that, up to the single orientation sign, the ordinary intersection number is
\[
                         B_{p_0}\,\mu^1_{[1]}P(A).
\]
This proves the assertion for the ordinary transverse problem. For the invariant data the continuation from it is made in the compact finite-dimensional reduction below.
\end{proof}

\subsection{Fixed disks and the moving indices}
Choose a small \(\mathbb T\)-invariant perturbation of the integrable structure having the following property. On \(Y_1^h\) it is split, with each diagonal entry tamed by a scalar K\"ahler form for which \(K_1\) is exact, and when all other factors are at the chosen point it induces the same generic scalar structure on the remaining factor. Here a split structure can depend on the full point of the product. To construct it, choose a generic small scalar variation supported in a compact subset disjoint from both the scalar divisor and \(K_1\), and in the other variables cut it off outside a neighbourhood of \(K_1^{h-1}\), using a cutoff identically one near that set. Use the usual chart of almost complex structures by small anticommuting endomorphisms. Extend the variation by zero on normal directions along the product, then extend equivariantly to a tubular neighbourhood. Use identical cutoffs on permuted factors, and make the extension permutation invariant using a permutation-invariant tubular neighbourhood and averaging the small endomorphisms. The support misses \(D_h\), and smallness ensures tameness on \(Y_h\). For scalar regularity use the injective patches given by the simple divisor contacts. They can be taken disjoint from \(K_1\), since the contacts themselves are on the divisor. The inactive tangent problems therefore have constant complex structure. In the linearized diagonal equations a derivative of the cutoff in a constant factor is zero, and variation of the structure multiplying a constant map derivative has no effect. In the order-one case the location of the divisor point can equivalently be fixed after imposing the output, since the zero is simple. The evaluation at the output may be prescribed by the same transversality with evaluation.

A fixed map takes values in \(Y_1^h\), since the output is there and the domain has been rigidified. Each block determinant restricts to the product of scalar determinants. The \(h\) intersection orders are nonnegative and sum to \(t\). Each order-zero factor is constant by the scalar area identity and tameness, even with the above dependence of the structure on the other variables.

For the first differential there is exactly one active scalar factor, of order one, and its index in the fixed problem is zero. For the incidence with \(p=hj\), the last \(h(c+j)-1\) coordinates use \(c+j-1\) positions for the first diagonal factor and \(c+j\) positions for each of the others. Rank drop in a factor of the latter kind needs at least \(j+1\) intersections, or is impossible for projection to all positions. Hence only the first factor can be active, and it carries precisely the scalar \(Z_j\) incidence at order \(j\). All fixed solutions are regular as fixed solutions and isolated, by the scalar choices. The constant factors have the constant real boundary problem with one fixed boundary evaluation.

Let \(x_i\) denote the degree-two class of the \(i\)-th circle character. Along this product the ambient tangent is the sum of the bundles \(\operatorname{Hom}(S_i,Q_l)\) of weights \(x_l-x_i\), where \(S_i,Q_i\) denote the scalar tautological and quotient bundles. The diagonal bundles give the fixed problem. Each unordered pair of distinct indices gives one real isotypical part, with weights the two opposite differences. The boundary condition on that part is obtained by differentiating the matrix chart on the corresponding pair of off-diagonal entries. It depends only on those two scalar factors. Indeed multiplication and inversion at diagonal data have this property, as does transposition. Thus pairs of inactive factors have constant boundary condition, and after the fixed output is imposed they have index zero. The normal principal symbol along the fixed product is the unperturbed one. The pair of inactive factors has constant bundle and boundary framing even when another factor moves. Deforming the equivariant lower-order terms to zero gives the constant operator, invertible after boundary evaluation.

For an active index \(i\) the \(h-1\) pairs \(i,l\) are identical after relabeling the inactive indices. Before the interior constraint, after the boundary evaluation, the total index is \(2ht\) and the fixed index \(2t\). Each such pair therefore has real index \(2t\). For the first differential the interior constraint is a smooth divisor equation with trivial weight, so each pair retains real index 2. For the second problem the normal to the rank locus is \(\operatorname{Hom}(\ker,\operatorname{coker})\). Its kernel line belongs to the active factor. The cokernel has dimension \(j\) in every scalar factor, including the active one. The moving constraint therefore subtracts real dimension \(2j\) from each active pair, leaving index zero.

\subsection{Localization and signs}
For clarity, here is the finite-dimensional argument justifying localization. Work separately on each contributing homotopy class. Only finitely many occur by compactness and local constancy of class. Impose the boundary evaluation and the interior constraint on the Banach manifold of sufficiently high Sobolev order parametrized maps, taking the fibre product with the smooth incidence resolution if needed. The evaluations on the space of maps are submersive by independent localized variations. We have a smooth equivariant Fredholm section \(s=\bar\partial\), with compact zero set, oriented using the framing and constraint orientations. The torus acts on the target only.

Take a finite-dimensional oriented real torus representation \(V\) of auxiliary sections such that
\[
                         s(v)=\eta(v,\xi),\qquad \xi\in V
\]
is transverse near the compact zero set at \(\xi=0\), with \(\eta\) linear in \(\xi\). For existence, choose smooth local sections spanning the cokernels, extend by cutoffs and take finitely many by compactness. Replace these by finite Fourier sums for the compact torus action on sections, using convolution by trigonometric approximate identities. This approximates their values uniformly on the compact zero set, preserving surjectivity, and their translates span a finite-dimensional representation. Thus we have a smooth invariant finite-dimensional manifold \(M\) near the compact zero set, with obstruction map \(f:M\to V,\ f(v,\xi)=\xi\). Take an invariant relatively compact neighbourhood of that zero set in \(M\). A Thom form on \(V\) with sufficiently small support pulls back with compact support in this neighbourhood. The integral of the given evaluation class times this pullback computes the ordinary perturbed count. This follows by taking a small regular value, or by deforming the Fredholm section to regular nearby data and applying the same construction to the deformation. There is no loss at the boundary of the neighbourhood because \(f\) is bounded away from zero there.

There are two points about this reduction worth recording. One may work in \(W^{s,2}\) for \(s\ge3\) and with sections of order \(s-1\). Smooth cutoffs are available and the compact group acts by smooth postcomposition, with no action on the domain variable. In proving surjectivity for point evaluations by the usual adjoint argument one may first use \(W^{1,p}\), \(p>2\), and then use elliptic regularity. For an auxiliary section \(a\), the averaging operation is applied to \(g\,a(g^{-1}v)\) as a function of \(g\). Convolution with a trigonometric polynomial produces a section in a finite sum of character spaces. The span of its translates is finite-dimensional even when the full space of sections is infinite-dimensional. Compactness and openness of surjectivity give a single such representation for the entire zero set.

For the insertion in \eqref{eq:tau}, joint evaluation on the boundary circle times the map space need only be continuous. Pull back the equivariant class topologically and take the slant product with the oriented circle. Restrict this class to the finite reduction and choose a smooth equivariant representative there. Restriction to the fixed set and passage to ordinary cohomology commute with both operations. This construction requires no smooth joint evaluation at a moving point in a fixed finite Sobolev norm.

To compare the invariant data with the ordinary compatible transverse choice, take a compact path of tame structures back to the integrable structure and out to that choice, retaining the prescribed divisor neighbourhood. The same order and evaluation bounds give compactness over the path. Stabilize the parametrized problem over its compact zero set, including enough sections for the two endpoint reductions. Enlarging a stabilization leaves the ordinary integral unchanged by the Thom isomorphism in the extra directions. Take an isolating neighbourhood relative to the parameter endpoints, with the obstruction norm bounded away from zero on the remaining boundary. Stokes' theorem with the supported Thom form and the evaluation class identifies the two ordinary integrals. Only the invariant endpoint uses equivariant data.

To compare a stabilized integral with a transverse count, include a small ordinary perturbation parameter in the reduction. On the resulting finite-dimensional manifold the obstruction map on the zero parameter slice has no zero on the boundary of a relatively compact isolating neighbourhood. The same is true on nearby slices. Its ordinary Thom integral, with the closed evaluation insertion pulled back from the space of maps, is unchanged by the resulting cobordism. By compactness for nearby almost complex structures no new solutions can appear outside this neighbourhood in the original problem. On a transverse slice the integral is the geometric correspondence. This proves the comparison for the individual weighted relative classes and does not require equivariant perturbations to be transverse in moving directions.

Use the equivariant Thom class and an equivariant lift of the evaluation class in this integral. Its degree after integration is zero, so it equals the ordinary count. Choose the invariant isolating neighbourhood with smooth boundary by a regular level of an invariant cutoff. Double its closure using an invariant collar. Extend the product with the supported Thom form by zero over the other half, which contributes nothing. By finite-dimensional equivariant localization on this compact oriented double \cite[(3.8)]{AB}, each fixed solution contributes its fixed signed count times the restricted insertion divided by the Euler class of the moving virtual index. Indeed the restriction of the Thom class supplies the moving Euler class of \(V\) in the numerator, and the moving tangent of \(M\) gives the denominator. To see the last step locally, at a fixed solution the derivative of \(s\) on the fixed Banach spaces is an isomorphism by regularity and fixed index zero. Hence \(df:T M^{\mathbb T}\to V^{\mathbb T}\) is an isomorphism there. Shrinking the support of the Thom class leaves just these neighbourhoods in the fixed integral, each with the degree sign of this fixed isomorphism. The virtual moving tangent is \(T M_{\rm mov}-V_{\rm mov}\), the moving index of the constrained linearization. This derivation allows moving cokernels.

We specify how to orient this Euler quotient. In each active pair \(i,l\) use the complex structure on the real weight space for which the weight is \(x_l-x_i\). Its equivariant Euler class in this orientation is \((x_l-x_i)\) to the power one for the first problem and to the power zero for the second, by the index computations. Inactive pairs give 1. The comparison with the spin orientation can be made pair by pair, for the following reasons.
\begin{itemize}
\item In the left translation trivialization along a diagonal boundary loop the real boundary frame splits into the translation frames of the diagonal circles and the real two-planes of skew-Hermitian entries for unordered pairs, in each matrix factor. This is a splitting of the actual framing used for spin orientations, up to a constant basis change. Any change of orientation of the full frame occurs also at the fixed output point and cancels.
\item The orientation of a disk operator with framed boundary is compatible with direct sum, using the graded determinant isomorphism \cite[Remark 4.1.3(b) and (38)]{WW}. Equivalently one can pinch off the complex interior and use the boundary frame for the constant real problems and the complex orientations for the sphere problems. Here the moving parts and the interior normal constraints all have even real dimensions or indices. The output constraints split with the same frames. A pair of inactive factors has positive comparison sign, by deformation to the constant operator with evaluation at 1. In the diagonal part each constant factor cancels its output by that same evaluation. One may put the active factor first in both the source and the output.
\item For a given scalar solution the comparison signs of the \(h-1\) active pairs are identical. Permuting the inactive factors identifies their framed bundle pairs, operators and constraints, carrying the chosen character \(x_l-x_i\) to the corresponding character. In particular orientation changes in the boundary frame under such an identification also occur at the output. For the first problem the active index itself can be changed by permutation, transporting the character convention as well.
\end{itemize}
The product of the active comparison signs is \(+1\) since \(h-1\) is even. Thus even a sign depending on the scalar disk in an individual moving pair disappears. For the incidence count the orientation test on a regular solution is the orientation of
\[
       D\operatorname{ev}_0\oplus D\operatorname{ev}_1:
       \ker D_v\longrightarrow N_{Z,v(0)}\oplus T_{p_0}K_h ,
\]
where \(Z\) is the rank locus, its normal has the complex orientation and \(D_v\) is the disk operator before the two constraints. This is the fibre product convention of \cite[Appendix A, (40)]{Sym}. Only the linear orientation comparison from that appendix is being used. Its homogeneous regularity hypotheses are replaced here by the fixed-locus argument and stabilization. The same determinant identity holds with a stabilizing space on both sides. The normals are even-dimensional, so the reordering into fixed and moving tests incurs no sign. Each constant diagonal factor gives the identity evaluation, and the remaining fixed test is exactly the scalar test. Thus the incidence count has the scalar sign. For the first differential we only use the answer up to an overall sign for ordering the second boundary mark. This proves the asserted incidence comparison in Proposition~\ref{prop:period}, once nonvanishing of Floer cohomology is established.

In particular the comparison permits a cokernel of any dimension in a moving summand. It is the virtual weight multiplicity that enters. To use the compact-manifold version of localization, choose a smooth invariant cutoff equal to one near the compact zero set, supported in the finite-dimensional reduction, and take a regular intermediate level. The equivariant Thom form can be supported so close to zero in \(V\) that its pullback on this neighbourhood vanishes near that level. Double the resulting compact manifold with boundary and extend the integrand by zero on the second half. The usual localization formula on the double has precisely the fixed contributions described above.

\subsection{Computing the first differential}
Over \(\C\), \(H^*(U(h))\) is exterior on the transgressions of \(c_1,\ldots,c_h\), in degrees \(1,3,\ldots,2h-1\). For the degree \(2h-1\) generator on matrix factor \(\nu\), use the following equivariant lift. Clutch a rank \(h\) bundle over \(S^1\times K_h\) by the \(\nu\)-th matrix, acting on the standard representation, and integrate its equivariant \(c_h\) over that circle. This is equivariant for conjugation and is the ordinary transgression on forgetting the action. On the diagonal torus its restriction is
\[
               \sum_i \left(\prod_{l\ne i}x_l\right)\theta_{\nu i},
\]
where \(\theta_{\nu i}\) is the degree-one generator of the indicated circle. Indeed the bundle there splits into lines with first Chern classes \(x_i+[S^1]^*\theta_{\nu i}\), for a choice of circle orientation.

For a fixed disk with active factor \(i\) and scalar winding \(m\in\Z^u\), \eqref{eq:tau} therefore inserts \(m_\nu\prod_{l\ne i}x_l\). The local-system weight is \(z^m\) for every \(i\), by the determinant description. Summing the Euler quotients over the possible active factors gives
\[
                    \sum_i \prod_{l\ne i}\frac{x_l}{x_l-x_i}=1
\]
by interpolation of the constant polynomial at zero. Thus on this generator the order-one geometric differential is, up to the common sign of Lemma~\ref{lem:firststrip},
\[
                         z_\nu\,\frac{\partial W_1}{\partial z_\nu}.
\]
It vanishes at the prescribed scalar critical system. The first differential has degree \(1-2h\), so vanishes on all smaller generators. It is a derivation in the cochain convention of Section~\ref{sec:coeff}, by taking the first positive order of the two-input polygon equation. The parity rescaling of the geometric differential is invertible and its vanishing is unaffected. Inductively higher differentials vanish by degree on every generator and hence on the entire algebra \cite[Section 4.1]{Sym}. This gives the asserted dimension and finishes the proof of Proposition~\ref{prop:period}.

For comparison, \(hu=d/h\) has the same parity as \(d=h^2u\). Once the single-field support below is known, the self-Floer algebra is even isomorphic as a superalgebra to \(\Cl_{hu}\). Indeed the exterior algebra on the first page has equal parity dimensions, which survive to cohomology. In the even case a matrix superalgebra of dimension \(2^{hu}\) must therefore have equally sized even and odd defining spaces. In the odd case the matrix size in the queer type is \(2^{(hu-1)/2}\). Both give the stated Clifford algebra. The passage to \(\Cl_d\) in \eqref{eq:equivalence} is graded Morita equivalence.

\subsection{Counting the periodic factors}
For each aperiodic \(J\) of size \(a\) at level \(b\), choose the system corresponding to \(V_J\) on the scalar seed. By Theorem~\ref{thm:seed}, \(F_j^1(z)=E_j(J)\). The Chern generators on \(K_h\) all act by scalars. Since the Floer unit is nonzero, this is one quantum character. For \(I=\{x:x^h\in J\}\) one has
\[
          \prod_{x\in I}(1+tx)=\prod_{z\in J}(1+t^h z)
\]
by oddness of \(h\). Consequently the character is precisely that of \(I\). Inverse image under \(x\mapsto x^h\) is a bijection from the aperiodic \(J\)'s to the root sets with stabilizer exactly \(\mu_h\), so this exhausts them.

For coverage alone there is also a check independent of any overall convention for ordering the incidence constraints. Even replacing the scalar values by \(\epsilon_j E_j(J)\) for fixed signs depending on \(a,b,h,j\) gives distinct characters as \(J\) varies. The stabilizer order of a set is the gcd of the positive indices with nonzero elementary symmetric value. Indeed rescaling the roots by \(t\) multiplies each coefficient of index \(p\) by \(t^p\), and the coefficients recover the set. This gcd is \(h\) here, so counting again proves coverage.

\section{Proof of the fibrewise equivalence}\label{sec:assembly}
\begin{proof}[Proof of Theorem~\ref{thm:all}]
Fix \(\lambda\). The following choices give pairwise disjoint supports covering the fibre.
\begin{enumerate}
\item For each \(I\) of trivial stabilizer, use the chart of Section~\ref{sec:cover} and the torus and holonomies of Theorem~\ref{thm:seed}. The Morse critical point gives nonzero Floer cohomology and the Chern values give precisely the character of \(I\). This includes aperiodic sets of zero sum.
\item If there are sets of even stabilizer, use the single quaternionic real form of Section~\ref{sec:quaternion} with trivial system, once at \(\lambda=0\). Its support is exactly all these sets.
\item For each remaining set of odd order \(h>1\), use the embedded product of unitary groups of Section~\ref{sec:matrix}, with \eqref{eq:hol} applied to \(J=\{z^h:z\in I\}\). Proposition~\ref{prop:period} and the polynomial calculation after it give one nonzero block over \(I\), of curvature zero.
\end{enumerate}
All the K\"ahler forms can be moved to the invariant monotone form by Moser transport along the convex segment in the fixed class. The resulting cohomology identifications are the identity, with the stated annihilator identification where required. In particular the labels computed separately are labels in the same quantum ring.

Lemma~\ref{lem:cat} gives split-generation. In a minimal model the morphism spaces between distinct objects of this collection vanish, and each endomorphism algebra is intrinsically formal. Splitting the central idempotents gives one Morita factor of type \(\Cl_d\) for each \(I\). If \(N_\lambda=0\), unitality and the action of \(c_1(TX)\) force every object to vanish. This proves the first equivalence.

The mirror stratum is smooth and affine. Its fibre has just the \(N_\lambda\) Morse singularities computed in Section~\ref{sec:input}. The formal Morse lemma identifies the completion along this finite singular locus with a disjoint union of completed quadratic hypersurfaces. Equivalently we may take the corresponding disjoint union of affine quadratic cones as a comparison scheme. Both affine schemes are separated Noetherian schemes of finite dimension with enough locally free sheaves. Orlov's completion theorem \cite[Theorem 2.10]{Orlov} identifies their idempotent-completed singularity categories. For the passage between each hypersurface singularity category and matrix factorizations, use \cite[Theorem 3.9]{OrlovLG}. The ambient varieties are smooth affine and the functions are flat over the line. Indeed each is nonconstant on its integral component, hence the coordinate ring is torsion free over \(\C[t]\). The local matrix factorization calculation for a nondegenerate quadratic form in \(d\) variables gives \(\Perf_{\zz}(\Cl_d)\) at each point \cite[Sections 4--5, especially Section 5.5]{Dyc}. This proves the second equivalence, choosing a Morita identification at each common label.
\end{proof}

In particular every nonzero fibre is generated by tori. If \(\gcd(k,n)=1\), every stabilizer is trivial, so tori suffice in every fibre. This supplies the Grassmannian case of the generation prediction of \cite[Conjecture 7.1]{CGSS} when the deep locus is empty. We now construct a single kernel inducing the equivalences simultaneously, including on families of branes with varying holonomies.

\Needspace{12\baselineskip}
\section{From geometric generators to families}\label{sec:finput}
From now on the mirror is \(\Y=\Y_{k,n}\), with Fourier point \(p_I\) represented by \(V_I\). Keep \(Y\) for the primal Grassmannian when using a network. Put \(\eps=(-1)^{k-1}\). By Section~\ref{sec:input} the identifications of rings are
\begin{equation}\label{eq:label}
 \QH^*(X)\simeq \prod_I\C\simeq\Jac(W),\qquad
 c_j(S_X^*)\longleftrightarrow\big(E_j(I)\big)_I .
\end{equation}
Here \(S_X\) is tautological. The isomorphism on the right is evaluation at all \(p_I\). It specifies the comparison also when \(\lambda_I\) is repeated.

\begin{prop}\label{pr:geometry}
Use the finite collection of branes \(G\) of Section~\ref{sec:assembly} over all curvatures. Write \(\lambda_G=m_0(G)\), \(A_G=\HF^*(G,G)\). They have the following properties. The holonomy statements apply also at the other systems in each chart used in the construction.
\begin{enumerate}[label=\textup{G\arabic*.}]
\item In each curvature the branes split-generate. Different members of this collection at the same curvature are orthogonal. Their supports partition the labels, and the actions on their endomorphisms are those of \eqref{eq:label}. Each single-label algebra is simple as a superalgebra with graded centre \(\C\).
\item For trivial stabilizer the selected generator is a torus at a chart critical system. Its potential is \(W\) on the chart. For odd \(h>1\) write \(I=\{x\mid x^h\in J\}\), with \(J\) aperiodic for \(\G(a,b)\). The corresponding \(G\) is \(U(h)^u\) with the determinant system in \eqref{eq:hol}. It has zero potential. Its minimal Maslov number is \(2h\). The critical systems in the scalar chart are precisely the systems with nonzero self Floer cohomology, and have the indicated labels.
\item For these two kinds of critical systems the ordinary-degree filtration on \(A_G\) has
\begin{equation}\label{eq:gr}
 \gr A_G=\Lambda\left(\bigoplus_{j=1}^h V_j\right),
 \qquad \dim V_j=u,\quad |V_j|=2j-1 .
\end{equation}
The grading modulo \(2h\) survives in the product and corrections lower degree by positive multiples of \(2h\). In the torus case use \(h=1,\ u=d\).
\item When \(k,n\) are even one brane \(H=\G_{\mathbb H}(k/2,n/2)\) has
\(
 A_H=\prod_{-I=I}\C e_I
\)
via the closed--open map and has curvature zero.
\end{enumerate}
\end{prop}
\begin{proof}
The first and last assertions are Lemma~\ref{lem:cat} and Sections~\ref{sec:quaternion} and~\ref{sec:assembly}. For the other two, the chart and determinant calculations are Theorem~\ref{thm:seed} and Proposition~\ref{prop:period}. At every scalar critical system the corresponding scalar Fourier plane is aperiodic by Section~\ref{sec:fouriertest}, so the lift has stabilizer exactly \(\mu_h\).

For \(h>1\), Lemma~\ref{lem:firststrip} and Section~\ref{sec:fixed} give the vector of logarithmic derivatives of the scalar potential on the degree \(2h-1\) generators, times a common nonzero scalar. The conversion of Section~\ref{sec:coeff} multiplies the raw differential on odd inputs by \(-\mathrm i\). This has no effect on its kernel or image.

For \(h=1\) there is a useful independent calculation, which avoids applying the dimension exclusions in Lemma~\ref{lem:firststrip} when \(N=2\). Vary the second character in the mixed self strip differential \(d_s\), keeping the first fixed at \(s_0\). Use the same chord model also at equality. Let \(e\) be the unit cap at equality. By Lemma~\ref{lem:ordinary}, the vectors \((\partial_\xi d_s)e\) at \(s_0\) span the ordinary degree-one chord space, since positive-order contributions on the minimum have negative output degree. Differentiating \eqref{eq:d2} gives
\[
     d_{s_0}\big((\partial_\xi d_s)e\big)=-(\partial_\xi w)e .
\]
The only possible differential on these degree-one chords goes to degree zero and is of order one. Thus this first differential vanishes on the generators at a critical system and hits the unit off the critical set.

In either case, when the first differential hits the unit its cohomology vanishes by the derivation rule. At a critical system it vanishes by degree on the remaining generators. Every higher differential has degree \(1-2hi\) for \(i\ge2\), so vanishes on all generators and then on the algebra. The order-zero product of Lemma~\ref{lem:ordinary} gives \eqref{eq:gr}: the odd primitives anticommute in the ordinary product and their ordered products are an exterior basis. Every positive-order term lowers the degree by a multiple of \(2h\). With the perfect data there is no ordinary cancellation to perform. Equivalently use the transfer of Section~\ref{sec:cardy}. These arguments give the assertions also at the other systems in each scalar chart.
\end{proof}

\subsection{Floer operations over a coefficient ring}\label{sec:coeff}
It is necessary to distinguish the sign for a geometric polygon from the sign for applying an operator on a tensor word. We specify the conversion, since mixing the two leads to incompatible unit laws.

\paragraph{Geometric input.}
Use only the positive-arity operations \(\mu^r\) of \cite[Sections 2.3--2.4]{She}, written in the order \(a_r,\ldots,a_1\), with the insertion sign from the \emph{right} of \cite[(A.1.4)--(A.1.5)]{She}. The two inputs from the strip and polygon boundaries are
\[
 (\mu^1)^2|_{\CF(A,B)}=(w_A-w_B)\id,\qquad
            (\mu^{\ge1}\circ\mu^{\ge1})^r=0\quad(r\ge2).
\]
The first is (2.3.9) there, with the same signed boundary holonomy used for \(w\). Let \(e_A\) be the closed unit cap. Use composition \([a][b]=(-1)^{|b|}[\mu^2(a,b)]\), as in (A.1.8) there. Both unit actions are homotopic to the identity in this product convention. The homotopies use the one-parameter unit surfaces of \cite[Section 2.4]{She}. The proof works on a mixed strip as well: the end labels are fixed in each such family. On a smooth member the domain parameter is retained. A Maslov-two bubble in a one-dimensional family would leave a main problem of index \(-1\) including the parameter, so it is excluded. At the translation-invariant endpoint the rigid index-zero strips are stationary. At the other endpoint one has a unit cap and a triangle. The other faces are the two strip breakings. These are precisely homotopies between even maps of the same morphism factorization, whether or not the square on that factorization vanishes.

\paragraph{Unit signs.}
The two displayed prescriptions in \cite[(4.3.6), (5.1.2)]{She} for the formal unit have opposite signs on the odd symbol \(f\). In the right-insertion convention (A.1.8) gives \(\mu^2(e^+,a)=(-1)^{|a|}a\) and \(\mu^2(a,e^+)=a\) for a strict unit. In particular the two values on \(f\) would be \(-f,f\) in that order. Using the other prescription as well would give \(2f=0\). We do not adjoin \(f\). In Section~\ref{sec:modules} we obtain strict units as identity transformations on modules, starting from the geometric unit homotopies just described. Nor do we insert a formal nullary term into the geometric polygons.

\paragraph{Left tensor convention.}
Write \(\bar a=sa\), with \(s\) of degree \(-1\), put \(u_i=|a_i|-1\bmod2\) with values \(0,1\), and let \(\mathrm i=\sqrt{-1}\). Define, for \(r\ge1\),
\begin{equation}\label{eq:conv}
 b_r(\bar a_r,\ldots,\bar a_1)
    =\mathrm i^{\,2-r}(-1)^{\sum_i u_i}\,s\mu^r(a_r,\ldots,a_1).
\end{equation}
The rule for applying \(b_r\) uses the suspended degrees to its \emph{left}. Thus
\[
 b_1(sa)=-s(da),\quad d a=\mathrm i(-1)^{|a|}\mu^1(a),
 \qquad b_2(sa,sb)=(-1)^{|a|}s(ab),\quad
              ab=(-1)^{|b|}\mu^2(a,b).
\]
In particular the product is unchanged on cohomology. The factors in \(d^2\) on successive parities multiply to \(1\). Hence
\begin{equation}\label{eq:d2}
 d^2|_{\CF(L_0,L_1)}=(w_0-w_1)\id,\qquad w_i=m_0(L_i).
\end{equation}

For the higher identities, in a term with inner arity \(q\) and outer arity \(p\) let \(l,v,r'\) be the sums of suspended parities on the left, in the inner block and on the right. The converted coefficient is
\[
 (-1)^l\,\mathrm i^{\,2-q}(-1)^v
          \,\mathrm i^{\,2-p}(-1)^{l+v+1+r'}
       =\mathrm i^{\,6-p-q}(-1)^{r'} .
\]
This differs from right insertion by a common factor depending only on total arity. Equivalently the two word-operator conventions are conjugate by the following scalar on length \(m\), including \(m=0\):
\[
      (-1)^{m-1+\sum_{i<j}u_i u_j}\,\mathrm i^{\sum_i(u_i-1)} .
\]
Indeed replacing a block by its odd output changes the cross terms with its complement by \(l+r'\), which turns the right insertion sign into the left one. The internal ratio is the coefficient in \eqref{eq:conv}: for \(v\) odd entries the output parity is \(v+1\bmod 2\), and the internal pair term is \(\binom v2\). For clarity, up to an overall minus sign this word map is the product of one scalar per letter and the Koszul sign \((-1)^{\sum_{i<j}u_i u_j}\). Across a cut the extra sign is \((-1)^{|U||V|}\) for suspended subwords \(U,V\). This is the tensor identification between right and left sign rules, so the calculation is compatible with decomposing a word into consecutive blocks. This is a change of tensor and suspension conventions. The underlying cycle and boundary subspaces and the cohomology composition above agree. A geometric unit homotopy \(H\) for the raw unary operation becomes \(a\mapsto\mathrm i(-1)^{|a|}H(a)\), since both \(H\) and \(\mu^1\) change parity.

As a check, at a \emph{strict} model in the left convention the nullary term would be \(b_0(A)=s(w_A 1_A)\). For \(a:A\to B\) the two insertions contribute \(w_B\bar a\) and \(-w_A\bar a\), cancelling \(b_1^2\). In the right convention with (2.3.9) and (4.3.6), the corresponding formal nullary term would therefore be \(-w_A1_A\), as is also seen by substituting \(r=0\) in the conversion. The curvature \emph{label} throughout is the geometric number \(w_A\). In particular the strict left model uses the geometric label itself, without changing the signed disk potential. Tensor products, duals and opposites below use the Koszul rule with \(d\).

\paragraph{Holonomy coefficients.}
Here is the coefficient extension used in the proof. Choose the Floer data for the underlying branes and, if needed, distinct labelled copies of the same brane. For fixed inputs and output the expected dimension determines the total index, and monotonicity bounds energy. Indeed differences of polygons can be capped along the individual branes since \(\pi_1(X)=0\). The ordinary compactness and regularity used for the monotone operations therefore give finite counts, with the same bounds for a continuation equation. Retain the transports along the boundary arcs in these counts. After choosing reference paths they are Laurent monomials in the universal rank-one characters. Gluing multiplies these monomials. The identities hold already over the character rings, either from their oriented boundaries or by checking on all complex characters. The latter argument is valid because a group algebra of a finitely generated abelian group over \(\C\) is a finite product of Laurent rings. At a repeated label use the diagonal specialization. We can now substitute characters valued in \(B^\times\), even with nilpotents in \(B\). Invertible \(B\)-modules at base points are handled by tensoring these formulas with their Hom lines. Thus all morphism modules are finite projective, and the operations and the comparisons commute with arbitrary extension of scalars. This construction requires no perturbation varying with the local system.

The degree and trace comparisons used for the geometric generators were established in Lemma~\ref{lem:ordinary}. Over general coefficient rings we use the finite polygon complex itself. The only infinitesimal identification of the geometric unit needed later is the connecting map of that lemma.

\section{A triangular correspondence inside the zero fibre}\label{sec:triangle}

Normalize a point of \(\Y\) as \([1_k\mid M]\), using its first \(k\) columns. Thus \(R\) is a localization of a polynomial algebra in \(d\) variables. Extend its columns by \(v_{j+n}=\eps v_j\). If \([v_{\ell-k+1},\ldots,v_\ell]^{-1}v_{\ell+1}\) has last entry \(w_\ell\), then
\begin{equation}\label{eq:rec}
 W=\sum_{\ell\bmod n}w_\ell .
\end{equation}
Indeed Cramer's rule replaces the final column by the next column. The sign \(\eps\) cancels the reordering sign when the replaced column crosses the cut.

Suppose \(h>1\) is odd, \(k=ha,\ n=hb\), and put \(c=b-a\). Group rows and columns by their indices modulo \(h\), numbering from zero. Write \(M_{rs}\) for the resulting \(a\times c\) blocks, \(0\le r,s<h\). For \(D=[1_a\mid D']\in \Y_{a,b}\) put
\begin{equation}\label{eq:triangle}
 Z_h(D)=\{M\mid M_{rs}=0\ (r>s),\qquad M_{rr}=D'\ (0\le r<h)\}.
\end{equation}
The strictly upper blocks are arbitrary. Allowing \(D\) to vary defines \(Z_h\subset \Y\times \Y_{a,b}\), with section \(\delta_h(D)\) given by zero upper blocks. For example, at \(h=3\),
\[
 M=\begin{pmatrix}
 D'&B_{01}&B_{02}\\
 0&D'&B_{12}\\
 0&0&D'
 \end{pmatrix}.
\]
Each consecutive window of \(k\) columns, grouped by residues, is block upper triangular with \(a\) consecutive scalar columns in each diagonal block. Thus every point in \eqref{eq:triangle} belongs to \(\Y\). The family is a trivial affine bundle of rank
\[
 f=\binom h2u,\qquad u=ac,\qquad d=h^2u,\qquad m=d-2f=hu .
\]

\begin{lemma}[Telescoping]\label{lem:tel}
The restriction of \(W\) to \(Z_h\) is identically zero, including over noncritical scalar planes.
\end{lemma}
\begin{proof}
Write \(v^0_j\) for the scalar columns of \(D\), so \(v^0_{j+b}=\eps v^0_j\). Write \(\ell=h t+r\). If \(r=h-1\), the next column belongs to residue zero and is supported in the first row block. The bottom coefficients of the triangular solve vanish. If \(r<h-1\), the next column belongs to residue \(r+1\). Solving the two adjacent block rows suffices to find \(w_\ell\). All lower block rows of the solution vanish.

In row block \(r+1\) the solve is
\[
 v^0_t=\sum_{j=t-a}^{t-1}\beta_j v^0_j .
\]
In block \(r\) let \(\alpha_t\) extract the last coordinate in the basis
\(v^0_{t-a+1},\ldots,v^0_t\).
Write \(\dot v_j\) for the columns of the single off-diagonal block \([0\mid M_{r,r+1}]\), with the same twisted extension. Then
\[
 w_{ht+r}=\alpha_t\left(\dot v_t-\sum_{j=t-a}^{t-1}\beta_j\dot v_j\right).
\]
These are exactly the variations of the scalar columns in one fixed direction of the scalar matrix chart. Differentiate the displayed scalar solve in that direction. Since \(\alpha_t v^0_{t-a}=1/\beta_{t-a}\), the result is
\[
 w_{ht+r}=\frac{\dot\beta_{t-a}}{\beta_{t-a}},\qquad
 \beta_{t-a}=(-1)^{a-1}\frac{D_t}{D_{t-1}},\qquad
 D_t=\det[v^0_{t-a+1},\ldots,v^0_t].
\]
The logarithmic derivatives of \(D_t\) are periodic in \(t\) of period \(b\), since the possible sign relating \(D_{t+b}\) and \(D_t\) is constant. Hence the sum over \(t\) vanishes for each \(r\). This proves the identity without taking logarithms or choosing branches.
\end{proof}

\begin{lemma}[Critical support]\label{lem:support}
The only critical points on \(Z_h\) occur at \(D=p_J\) and \(M=\delta_h(p_J)=p_I\) with \(I=\{x\mid x^h\in J\}\).
\end{lemma}
\begin{proof}
The twisted shift of coordinates acts on Fourier rows with eigenvalue \(x\). Its \(h\)-th power preserves each residue space and on that space is the scalar twisted shift on \(b\) coordinates. If a plane in \eqref{eq:triangle} is critical it is invariant under this power. Intersect it with the decreasing flag of sums of residue spaces \(r,r+1,\ldots,h-1\). In the normalized row basis the associated graded consists of \(h\) copies of \(D\). Therefore \(D\) is invariant under the scalar shift, which has simple spectrum, and \(D=p_J\). Each \(z\in J\) occurs with multiplicity \(h\) in the spectrum of the power on the original plane. Among the \(n\) Fourier rows there are exactly \(h\) with \(x^h=z\). All must occur. Conversely, the discrete Fourier transform on each orbit of these \(h\) rows separates their residues and gives \(h\) diagonal copies of \(p_J\). This proves both directions.
\end{proof}

\subsection{Even periods and the ordinary charts}
For \(k,n\) even, let \(F=\Y^{\mu_2}\) be the fixed locus of the scaling \(v_j\mapsto(-1)^j v_j\). In normalized coordinates this is the linear slice with the two off-parity blocks zero, localized at the cyclic minors. The two diagonal blocks vary \emph{independently}. Its dimension is \(d/2\). The scaling sends \(W\) to \(-W\), so \(W|_F=0\). Its critical points in the ambient mirror are exactly the \(p_I\) with \(-I=I\).

For \(h=1\) set \(Z_1(D)=\{D\}\) and \(\delta_1=\id\). The family is the graph and the vanishing function is now \(W(y)-W(D)\). This convention covers the projective-space cases as well. We will use a single factorization for all the even periods and one slice for each of the remaining labels.

\section{Explicit matrix factorizations and their tangent operators}\label{sec:koszul}

We record the matrix factorization details to control the shift, the algebra and its first derivatives. A finite matrix factorization of a function \(P\) is a finite projective supermodule with an odd operator \(D\) satisfying \(D^2=P\). The differential on morphisms is the supercommutator. We use the split pretriangulated enhancement, as in \cite{Dyc,Orlov}.

Let \(Z\) be one of the above loci with ordered equations \(x_1,\ldots,x_l\) and \(P|_Z=0\). For \(l=d-f\), choose \(g_i\) with \(P=\sum x_i g_i\). Set
\begin{equation}\label{eq:K}
 \eqdag_Z=\kk^!(x,g)=
 \left(\Lambda^\bullet\mathcal O^{l},\
 D=\sum_{i=1}^{l}x_i\we_i+\sum_{i=1}^{l}g_i\an_i\right).
\end{equation}
Here \(\we_i\) is exterior multiplication and \(\an_i\) is contraction. The two operators satisfy \(\{\we_i,\an_j\}=\delta_{ij}\). To compute \(g_i\), clear the cyclic denominators, telescope the resulting numerator by setting the equations to zero one at a time, then divide back by the denominator. This also works for a moving graph. The equations are part of affine coordinates over the parameter ring before localization. Changes of decomposition are skew Koszul syzygies and conjugate \eqref{eq:K} by the exponential of a quadratic in the contractions. For instance
\(
 [\an_i\an_j,\we_s]=\delta_{js}\an_i-\delta_{is}\an_j
\).
A change of linear frame gives the exterior change of basis. For a global frame, this model is the usual contraction-equation Koszul stabilization shifted by \(l\), up to the choice of a volume for that frame.

For the parity assertion one can use the explicit invertible operator
\[
             T=\prod_{i=1}^{l}(\we_i-\an_i).
\]
It has degree \(l\bmod 2\), and \(T\we_j=(-1)^l\an_j T\), \(T\an_j=(-1)^l\we_j T\). Thus it identifies the exterior-equation model with the contraction-equation model shifted by \(l\). Equivalently the former is the graded dual of the contraction-equation model for \(-P\), using partners \(-g_i\). To see the latter statement, pair the exterior basis with its dual and rescale the dual of a degree-\(a\) basis vector by \((-1)^{a(a+1)/2}\). The sign in the Hom differential then makes the dual of the contraction term exterior multiplication by \(x_i\), and that of the exterior term contraction by \(g_i\).

\begin{lemma}[Augmentation test]\label{lem:augment}
If \(P=P_0+\sum_i x_i g_i\), the \(x_i\) form a regular sequence, \(V\) is a finite factorization of \(P_0\), and \(T\) is a finite factorization of \(P\), then
\[
 \om(\kk^!(x,g)\ot V,T)\ \longrightarrow\
 \om_{\mathcal O_Z}(V|_Z,T|_Z)
\]
is a quasi-isomorphism. The map restricts the component on exterior degree zero. Dually, for the contraction-equation model \(\kk_*(x,g)\) there is a quasi-isomorphism
\[
 \om(T,\kk_*(x,g)\ot V)\longrightarrow
 \om_{\mathcal O_Z}(T|_Z,V|_Z).
\]
\end{lemma}
\begin{proof}
In both cases the morphism complex has the contracting Koszul differential for \(x\), together with terms preserving or increasing exterior degree. The unperturbed complex resolves its degree-zero quotient because the coefficients are projective. The proof uses only this resolution property, so it also applies to a sequence whose ordinary Koszul complex resolves the quotient locally at all points. Split this resolution as a complex of vector spaces, choosing a homotopy raising exterior degree by one. Perturbing by the remaining terms uses a finite geometric series, since each perturbation followed by that homotopy raises exterior degree. Only the degree-preserving term survives on the quotient, and the projection to degree zero modulo \(x\) is unchanged. This proves the assertion for the displayed module maps. The argument also works with arbitrary affine coefficients.
\end{proof}

\subsection{Endomorphisms read directly from a slice}
For a fixed affine slice in the smooth \(d\)-fold \(\Y\), suppose that \(P=W-\lambda\) and \(p\in Z\) is an ambient Morse critical point. Put \(T=T_p\Y\), \(N=T_p Z\) and
\(q(v)=\tfrac12\Hess_p W(v,v)\).
Set \(C=\operatorname{span}_\C\{\we_i,\an_i\}\) with quadratic form given by squaring. Thus \(\Cl(C)=\En_\C(\Lambda^\bullet\C^l)\). At \(p\), the equations and all \(g_i\) vanish, the latter because \(dP(p)=0\) and the \(dx_i\) are independent. The first derivative
\[
 L\colon T\longrightarrow C,\qquad
 v\longmapsto \partial_v D(p)
\]
satisfies \(L(v)^2=q(v)\) and is an isometric embedding. Write \(C_0=L(T)^\perp\).

\begin{lemma}\label{lem:cl}
Evaluation at \(p\) identifies the local cohomology algebra of \(\En(\eqdag_Z)\) with \(\Cl(C_0)\subset\Cl(C)\). Its space of Clifford vectors has dimension \(m=d-2f\), and there is a natural isometry
\begin{equation}\label{eq:res}
 (N^\perp/N,-q)\ \simeq\ C_0.
\end{equation}
Globally the endomorphism cohomology is the product of these algebras over the ambient critical points on \(Z\).
\end{lemma}
\begin{proof}
The supercommutator of \(D\) with the generators \(\an_i,\we_i\) is \(x_i,g_i\), respectively. Ordered square-free monomials in the \(2l\) generators are a module basis. The complex in this basis is the ordinary folded Koszul complex for \((x,g)\). Its support lies in \(Z\cap\Crit(W)\). At \(p\) the differentials of these \(2l\) functions span the cotangent space because \(L\) is injective. Choose \(d\) functions forming regular parameters and subtract combinations of those from the others. Locally this gives \(d\) contracting Koszul generators and \(2l-d\) closed generators. The change of generators preserves the ordered-monomial basis property by the filtration by word length.

The values of the closed generators at \(p\) form the kernel of the map to the cotangent space, precisely \(C_0\) by the Clifford pairing. Their products have independent evaluations by the Clifford basis theorem. This proves the algebra assertion, including that the cohomology at \(p\) is killed by its maximal ideal. The global description follows by finite support.

For \eqref{eq:res} let \(U=\operatorname{span}(\an_i)\). Then \(U\) is maximal isotropic, \(U\cap L(T)=L(N)\) and \(U\cap C_0=0\), the last by independence of the \(dx_i\). The orthogonal projection of \(U\) to \(L(T)\) is \(L(N^\perp)\), by orthogonality and dimension. Hence for each \(v\in N^\perp\) there is a unique \(c(v)\in C_0\) with
\begin{equation}\label{eq:cv}
 L(v)+c(v)\in U .
\end{equation}
Its kernel as a function of \(v\) is \(N\) and \(c(v)^2=-q(v)\).
\end{proof}

A scalar function on \(\Y\) acts on each local algebra by evaluation. More generally, on any finite factorization for \(W(y)-t(s)\) the partial derivatives of \(W\) act nullhomotopically. Differentiate the square of the odd operator using a connection on its underlying projective module, obtained by projection from a free module. For a coordinate derivation \(\partial_j\),
\begin{equation}\label{eq:jac}
 [D,[\nabla_j,D]]_{\rm s}=(\partial_j W)\id .
\end{equation}
Here the brackets are supercommutators. The same statement passes to homotopy summands.

\subsection{The tangent map of a moving slice}
Let \(Z(s)\) be a family from Section~\ref{sec:triangle} and \(p=p(s_0)\) the critical point on \(Z(s_0)\), with \(p(s)=\delta_h(s)\). Take \(P=W(y)-w(s)\), where \(w=0\) for \(h>1\) and \(w=W|_S\) for \(h=1\). At \(s_0\), \(dw=0\). Differentiation in the parameter yields an odd closed endomorphism of the central factorization. For \(\xi\in T_{s_0}S\), put \(v=d\delta_h(\xi)\). Differentiating the equations \(x_i(p(s),s)=0\) shows
\[
 L(v)+(\partial_\xi D)(p,s_0)\in U .
\]
The second term belongs to \(C_0\), since it is a closed linear Clifford operator. Thus \(v\in N^\perp\) and its tangent class is exactly \(c(v)\) in \eqref{eq:cv}. In the triangular case these \(u\) vectors are independent modulo \(N\), since their blocks are diagonal. They are isotropic since \(W|_{Z_h}=0\). For the ordinary graph they give all of \(C_0\).

\subsection{The mirror generators}
Use the following finite factorizations \(E_G\) on \(\Y\), each of square \(W-\lambda_G\).
\[
\begin{array}{lll}
\toprule
G & E_G & \text{critical support}\\
\midrule
\text{torus at }p_I&\eqdag_{\{p_I\}}&p_I\\
H&\eqdag_F&\{p_I\mid -I=I\}\\
U(h)^u\text{ at }p_J&\eqdag_{Z_h(p_J)}&p_I\quad (I=\{x\mid x^h\in J\})\\
\bottomrule
\end{array}
\]
For \(H\), \(m=0,\ f=d/2\). The algebra is the product of one copy of \(\C\) at each indicated point. For the other rows the algebra is \(\Cl_m\). Write \(B_G=H^*\En(E_G)\). For distinct \(G\) at equal curvature all the mutual morphism cohomology vanishes by disjoint support. Indeed the identity of a Koszul factorization is locally exact if any \(x_i\) or \(g_i\) is a unit.

\Needspace{12\baselineskip}

\section{Matching the infinitesimal local systems}\label{sec:pairing}

A graded algebra isomorphism \(\alpha_G\colon A_G\to B_G\) will enter the kernel. We choose it using the \emph{actual} tangent classes of the local-system families. This is stronger than matching graded Morita types.

\subsection{Floer tangent classes}
Let \(G=\sG(s_0)\) be one of the selected torus or unitary systems, where \(S\) is the corresponding local-system torus and \(w\) its potential. After choosing a local frame, differentiate the differential \(d_s\) of \(\CF(G,\sG(s))\) at \(s_0\). Since \(dw(s_0)=0\), the derivative in direction \(\xi\) induces a closed odd operator on \(A_G\). It is independent on cohomology of the frame, because changing the frame adds a commutator with \(d_{s_0}\). Differentiating the right module identity shows that it is right-linear in the usual graded-module convention for left multiplication. Denote its value on the unit by \(\theta(\xi)\). Differentiating \(d_s^2=\lambda_G-w(s)\) twice gives
\begin{equation}\label{eq:ks}
 \theta(\xi)^2=-\tfrac12\Hess_{s_0}(w)(\xi,\xi)\,1 .
\end{equation}
Equivalently, evaluate the second derivative on cycles and discard the commutator with the second derivative of \(d_s\).

We specify how the leading class is normalized. Work first on the geometric morphism space with a labelled copy for the varying second system. At the central value the two labels are identified by the unit. With identical underlying data this is the ordinary self complex. More generally, continuation or the binary product with the identification of the copies has the same effect. Differentiating a chain comparison at a critical parameter intertwines the induced endomorphisms, since terms involving the derivative of the comparison are boundaries on cycles.

Let \(P\) denote the order-zero cap of Lemma~\ref{lem:ordinary} and write \(\chi\) for the infinitesimal character
\(\rho_\epsilon(\gamma)=\rho_0(\gamma)(1+\epsilon\chi(\gamma))\).
The unit \(P(1)\) is the degree-zero cap. In the perfect model the degree-one term of \(\theta(\xi)\) is
\begin{equation}\label{eq:tangnorm}
            \operatorname{gr}_1\theta(\xi)=
                        \mathrm i\,\epsilon_{\rm tr}\,P(\chi).
\end{equation}
Here \(\epsilon_{\rm tr}\) is the fixed sign of transport of the coefficient on the cap, \(+1\) when the connecting map on \(1\) is read as transported lift minus initial lift with the ratio target over source. Reversing the ratio reverses this sign. Indeed the dual-number connecting calculation gives the derivative of the raw \(\mu^1\) on \(P(1)\), and \eqref{eq:conv} multiplies it by \(\mathrm i\) on even inputs. A contribution of Maslov index \(\mu>0\) on the minimum would have output degree \(1-\mu<0\). Thus there is no lower term to choose or discard. In particular the actual tangent directions identify the tangent space with the degree-one primitives. Equation~\eqref{eq:ks} uses the converted differential and the unaltered product throughout.

For a torus the elements \(\theta(\xi)\) generate \(A_G\) by \eqref{eq:gr}. Equation~\eqref{eq:ks} and equality of dimensions give the Clifford presentation. Thus for \(h=1\) there is a unique isomorphism \(\alpha_G\) satisfying
\begin{equation}\label{eq:match}
 \alpha_G(\theta(\xi))=c(d\delta_h(\xi))
\end{equation}
where a seed parametrization is understood. For \(h>1\), \(w=0\) and the same requirement specifies an isotropic space of dimension \(u\).

\subsection{Removing the decomposable corrections}
\begin{lemma}[Filtered Clifford pairs]\label{lem:pbw}
Let \(A\) be a unital superalgebra satisfying \eqref{eq:gr}, the filtration and congruence in G3, and with graded centre \(\C\). Assume \(h>1\) is odd. It has a Clifford presentation in which the prescribed degree-one lifts are Clifford vectors. Primitive degrees \(s\) and \(2h-s\) pair perfectly. The remaining middle-degree form is nondegenerate.
\end{lemma}
\begin{proof}
Put \(M=2h\). Lift a basis of the exterior primitives homogeneously for the congruence grading. The ordered square-free products give a filtered basis. A supercommutator of elements of filtration degrees \(r,s\), homogeneous in the corresponding residue classes, belongs to filtration \(r+s-M\). Indeed its leading term vanishes and only the prescribed congruence is possible.

Take the smallest remaining generator degree \(r<M/2\). The largest is \(M-r\). A degree-\(r\) generator anticommutes with all generators except possibly those of degree \(M-r\), with which its anticommutator is scalar. The scalar pairing is perfect. A nonzero vector in the left radical would be odd and supercentral, and the two spaces have equal dimensions.

Choose a pair \(x,y\) with \(\{x,y\}=1\), arranging that the other generators \(z\) anticommute with \(x\), and that \(y\) pairs trivially with the other generators of degree \(r\). One has \(x^2=0\). One hyperbolic plane splits off by the substitutions
\begin{equation}\label{eq:splitting}
 y'=y-xy^2,\qquad z'=z-x\{y',z\}.
\end{equation}
Indeed \(y^2\) commutes with \(x,y\), so \((y')^2=0\) and \(\{x,y'\}=1\). The even element \(\{y',z\}\) commutes with \(x,y'\), hence \(z'\) anticommutes with both. The correction \(y^2\) has filtration at most \(M-2r\), and \(\{y',z\}\) has filtration at most \(|z|-r\), where \(|z|\) here denotes ordinary generator degree. Accordingly the substitutions on the associated graded preserve the primitive linear parts and add only products of lower-degree generators. The other degree-\(r\) generators are unchanged.

The new ordered monomials still form a filtered basis. The simultaneous supercentralizer of \(x,y'\) is spanned by the monomials in the \(z'\) alone, as is seen by applying the two supercommutators to that basis. It has the remaining exterior associated graded. Its graded centre is scalar, since any supercentral element in it also supercommutes with \(x,y'\). This permits the induction to continue. At degree \(M/2=h\), all anticommutators are scalars, and a radical vector would again be odd supercentral. This finishes the presentation. At the first stage the prescribed basis of degree one can be kept throughout by choosing the dual basis at the top.
\end{proof}

It follows that \eqref{eq:match} extends to an algebra isomorphism also for the unitary systems. Extend the given identification of isotropic spaces by choosing dual isotropic partners and then an isometry of the nondegenerate complements over \(\C\). For \(H\) use the unique label-preserving isomorphism from G4. This constructs all the \(\alpha_G\) by linear algebra and the Floer product. In particular no additional formula for disks with two higher-degree insertions is assumed.

\subsection{A check using the stabilizer weights}
The residual space in Lemma~\ref{lem:cl} admits the same pattern of pairs. Scale column \(j\) by \(\eta^j\), \(\eta^h=1\). The coordinate variation in block \(rs\) has weight \(s-r\bmod h\), and \(W\) has weight one. Each weight space of \(T\) has dimension \(hu\). The strictly upper tangent \(N\) has multiplicities \(n_0=0\), \(n_j=(h-j)u\) for \(1\le j<h\). The Hessian pairs weights \(j,1-j\). Hence
\[
 \dim (N^\perp/N)_j=hu-n_j-n_{1-j}=u
 \qquad(j\in\Z/h).
\]
The moving diagonal fills the weight-zero piece. Assigning weight \(j\) the odd degree \(1-2j\bmod 2h\) matches the complementary pairs of Lemma~\ref{lem:pbw}. Thus the linear extension can even respect these residues. This calculation does not require an equivariant upgrade of the entire category.

\needspace{15\baselineskip}
\section{Families, coefficients and detection}\label{sec:families}

\subsection{The relative source}
Use fixed underlying monotone spin branes of Section~\ref{sec:cardy} with algebraic rank-one systems on \(S=\Spec B\). Denote a family by \(L\) and its scalar disk count by \(w_L\in B\). Allow in addition objects \(L\bt V\) where \(V\) is a finite projective supermodule over \(B\) with odd operator \(d_V\) of scalar square \(b_V\). Its curvature is \(w_L-b_V\). The morphisms to \(K\bt U\) are
\[
 \CF_B(L,K)\otimes_B\om_B(V,U),
 \qquad d=d_{\rm Floer}\otimes1+1\otimes [d_{(-)},-]_{\rm s}.
\]
Here the coefficient differential is \(a\mapsto d_U a-(-1)^{|a|}a d_V\). For \(r\ge2\) the higher operations compose the coefficient maps in boundary order. More explicitly, under \(s(a_j\otimes c_j)=(sa_j)\otimes c_j\) use
\[
 b_r^{\rm coeff}\big((\bar a_r\otimes c_r),\ldots,(\bar a_1\otimes c_1)\big)
 =(-1)^{\sum_{i>j}|c_i|(|a_j|-1)}
       b_r(\bar a_r,\ldots,\bar a_1)\otimes c_r\cdots c_1 .
\]
In particular the unsuspended binary operation uses interchange sign \((-1)^{|c_2||a_1|}\). The cap unit on an object with coefficient \(V\) is \(e_L\otimes1_V\), and the geometric unit homotopies tensor with the identity on coefficient morphisms. The square of the displayed differential is \((w_L-b_V)-(w_K-b_U)\) as required. The remaining identities follow from the Leibniz rule for the coefficient differential and associativity of composition. This definition involves no infinite bounding-cochain series.

At fixed \(t\), take the full subcategory of curvature \(t\), remove the common scalar curvature and take finite twisted complexes and homotopy summands. This is \(\F_X^\pi(S,t)\). In particular \(G\bt V\) belongs to it whenever \(d_V^2=\lambda_G-t\). At a point this enlargement gives exactly the usual split pretriangulated category. If \(b_V\ne0\), \(d_V/(2b_V)\) contracts the identity in the coefficient endomorphism complex. For \(b_V=0\) the coefficient complex over the field splits. The same construction works for further finite projective Floer families provided their fibres are in the split-generated category, their morphism complexes commute with base change, and they admit these coefficient operations.

\subsection{A module model with different curvatures}\label{sec:modules}
We spell out an enhancement so that a summand of the representing object gives a functor on all strings of morphisms. This also resolves a base-change issue with infinite products in module Hom complexes.

For a category \(\mathcal C\) with geometric unit homotopies as above, denote object curvatures by \(w_A\). Work over any of our coefficient rings. We use suspended arrows \(\bar a=sa\), where \(s\) has degree \(-1\), in the order \((\bar a_r,\ldots,\bar a_1)\) for a string from \(A_0\) to \(A_r\). Use \(b_1(sa)=-s(da)\), \(b_2(sa,sb)=(-1)^{|a|}s(a b)\), where \(a b\) denotes unsuspended composition. The bar operator \(b\) here uses only positive arities, with the graded tensor rule from the left. On a word its square is
\[
                         b^2=(w_{A_0}-w_{A_r})\id .
\]
This is the positive-arity relation of Section~\ref{sec:coeff}. Only unary squares survive, and the differences telescope. We use all words and allow all components of a transformation, including those with a geometric unit in the tail.

A right module \(M\) of label \(t\) has words
\[
          m\otimes \bar a_r\otimes\cdots\otimes \bar a_1,\qquad m\in M(A_r),
\]
with the module entry unsuspended. Its bar operator \(B_M\) uses \(b\) on the tail and the module operations \(\rho_M\) on prefixes containing \(m\). It satisfies \(B_M^2=(w_{A_0}-t)\id\). For \(h_L(A)=\CF(A,L)\) the operator is \(-s^{-1} b s\), suspending and desuspending the first entry only. Thus \(h_L\) has label \(w_L\). A coefficient operation \(M\otimes V\) adds \(d_V\) to this operator, using graded interchange, and changes the label to \(t-d_V^2\).

Let \(\mathcal H(M,N)\) consist of all collections of multilinear maps \(F\) from module words to \(N(A_0)\). Their comodule extensions \(\widehat F\) apply the maps to every prefix containing the module entry and leave the suffix unchanged. Use ordinary composition of these extensions and differential
\[
             \widehat{\partial F}= B_N\widehat F-(-1)^{|F|}\widehat F B_M .
\]
The displayed square formulas give \(\partial^2=(t_M-t_N)\id\). This is a differential graded category at each fixed label, with factorization-valued Hom between labels. Direct sums and cones of closed even maps at a fixed label are the ordinary block constructions on modules.

\begin{lemma}[Evaluation at a geometric unit]\label{lem:bar}
Let \(M\) belong to the closure of representables under coefficients, shifts, finite cones and homotopy summands, or more generally suppose that the action of \(e_L\) on \(M(L)\) is a homotopy equivalence. Evaluation
\[
      \mathrm{ev}:\mathcal H(h_L,M)\longrightarrow M(L),
             \qquad F\longmapsto F_0(e_L)
\]
is a homotopy equivalence of factorizations of \(w_L-t_M\). For a finite projective factorization \(V\) one has
\(\mathcal H(h_L\otimes V,M)\simeq\om(V,M(L))\).
\end{lemma}
\begin{proof}
We give the argument without requiring that higher polygons vanish on an input \(e_L\). On representable words put
\[
 u(x,\boldsymbol a)=(e_L,\bar x,\boldsymbol a),\qquad
 j(m)(x,\boldsymbol a)=(-1)^{|m|+1}\rho_M(m,\bar x,\boldsymbol a).
\]
Evaluation is closed since \(d e_L=0\), and \(j\) is closed by the module equation on the word \((m,\bar x,\boldsymbol a)\). In this last equation the scalar square projects to zero in tail length zero because the word has at least one arrow. The same argument, with the target representable, gives the one-input Yoneda map of \eqref{eq:yoneda} below.

Write \(D=j_{h_L}(e_L)\). When composing on words use the comodule extensions. The terms not involving the inserted \(e_L\) cancel, and the remaining prefixes give
\[
           B_{h_L}u+u B_{h_L}=-\widehat D,\qquad
                  D_0(x)=e_L x .
\]
By the left unit homotopy, \(D_0\) is homotopic to the identity on every \(h_L(A)\), including unequal labels. Extend these homotopies as a transformation \(H\) with only zero-tail component. Then \(\widehat D-\widehat{\partial H}=1+T\) where \(T\) lowers tail length strictly. This closed map has closed inverse \(\sum_{k\ge0}(-T)^k\), a finite sum on each word. Thus \([D]\) is invertible. It is also idempotent. The two-input Yoneda equation, verified directly below independently of evaluation, identifies \([D]^2\) with the class of the image of \(e_L e_L\), and the unit homotopy gives \(e_L e_L\simeq e_L\). Consequently \([D]=[1]\).

Define \(K(F)=(-1)^{|F|+1}F u\) on the output components. Expanding
\[
 \widehat F u(x,\boldsymbol a)
   =\widehat{F u}(x,\boldsymbol a)+F_0(e_L)\otimes\bar x\otimes\boldsymbol a
\]
in the Hom differential gives
\[
                  \partial K+K\partial
                     =(-)\circ D-j\,\mathrm{ev}.
\]
Here \((-)\circ D\) denotes \(F\mapsto F\circ D\). Thus \(j\,\mathrm{ev}\simeq 1\). The other composite is
\[
        \mathrm{ev}\,j(m)=(-1)^{|m|+1}\rho_M(m,\bar e_L).
\]
This is the right unit action for a representable and is homotopic to the identity by the right unit homotopy. In general it suffices that this action be a homotopy equivalence, since it is now idempotent up to homotopy. That condition is preserved under tensoring by a coefficient factorization and by shifts. On a cone it is triangular with the two actions on the diagonal, so is a homotopy equivalence by the cone triangle. It passes to a homotopy retract: closed module maps intertwine these actions up to homotopy by their one-arrow equation applied to \(e_L\). This proves the first assertion for precisely the modules needed here. Moving the finite projective coefficient past the tail with the graded tensor rule identifies the second evaluation with \(\om(V,\mathrm{ev})\). All arguments take place over the coefficient ring itself.
\end{proof}

For clarity, the Yoneda maps on arbitrary strings can be given in this convention. For a nonempty suspended string \(U\) of total degree \(D_U\), the component on a representable test word \((x,\boldsymbol a)\), before suspending its output as a module map, is
\begin{equation}\label{eq:yoneda}
       (-1)^{D_U+1}s^{-1}\operatorname{pr}_1
                           b(U,\bar x,\boldsymbol a).
\end{equation}
Here \(\operatorname{pr}_1\) retains one output. For one input this is \(j\) on the corresponding morphism. To check the signs write \(L_U\) for the formula without its prefactor. Splitting the application of \(b^2\) according to whether the inner operation stays in \(U\), stays on the test side, or crosses the cut gives
\[
 \partial L_U=L_{bU}
       +\sum_{U=P Q,\ P,Q\ne\varnothing}(-1)^{D_P}L_P L_Q .
\]
The scalar square has zero projection to one output on these words. Multiplying by the prefactor gives the suspended functor equation with \(b_1,b_2\) as specified above. Thus the geometric functor to modules uses the polygon counts, including on mixed strings. It takes the geometric unit to the class of the identity by Lemma~\ref{lem:bar}. The target has strict units, namely the identity transformations with zero higher components. If curvature is inserted there, use \(b_0=s(t\,\mathrm{id})\) on an object of label \(t\). Composition is ordinary graded composition, so the cancellation checked after \eqref{eq:d2} holds on the nose.

At fixed \(t\) a concrete split model is the full subcategory of modules generated from representables of that label by finite sums, shifts, cones and homotopy retracts. By Lemma~\ref{lem:bar} and the finite triangular formulas for cones this gives the split pretriangulated envelope. Concretely, on twisted complexes apply \eqref{eq:yoneda} with all allowed insertions of their strictly triangular twisting matrices. Filtering by the finite lists of summands reduces the comparison to the lemma. Homotopy idempotents split in the larger module category. For a closed representative \(p\) use the telescope
\[
 \operatorname{Cone}\!\left(1-\mathrm{shift}\circ p:
       \bigoplus_{j\ge0}M\longrightarrow\bigoplus_{j\ge0}M\right)
\]
as in \cite[Proposition 3.2]{BN}. This uses a countable sum only to model a homotopy retract. We use the same convention for the split enhancement of matrix factorizations, inside all coefficient modules. A homotopy retract of a finite object is allowed even if a particular telescope has infinite underlying rank.

\paragraph{Finiteness in the split category.}
For any coefficient ring \(D\) and scalar \(f\in D\), a factorization \(M\) is \emph{homotopy finite} here if there is a factorization \(T\) of \(f\) with finite projective even and odd parts, and closed even maps
\[
       M\xrightarrow{u}T\xrightarrow{v}M,\qquad vu\simeq 1_M .
\]
Thus \([uv]\) is an idempotent on \(T\) in the homotopy category. This is a retract in the split category. No strict lift of this idempotent on the same finite module, or homotopy equivalence of \(M\) with an unsplit finite projective factorization, is required. When a calculation starts with finite models for summands, one uses finite ambient objects and then projects. This convention also applies to Hom after restriction of scalars and to the coefficient terms of the inverse in Section~\ref{sec:inverse}.

For instance, given such pairs of maps \(u_i,v_i\) for \(M_i,T_i\), the maps on mixed Hom are \(a\mapsto u_1 a v_0\) and \(b\mapsto v_1 b u_0\). Their composite on the first Hom is homotopic to the identity by the Leibniz rule. Both are maps of factorizations of the same difference of curvatures. These homotopies persist under arbitrary scalar extension, since an extension carries the homotopy equations to the same equations over the new ring.

\begin{lemma}[Detection over the base]\label{lem:detect}
For the relative categories above, a closed degree-zero map which is an isomorphism at every closed point of \(S\) is an isomorphism. In the matrix factorization case one may test additionally at closed points of \(\Y\) after specializing \(S\).
\end{lemma}
\begin{proof}
It is enough to test the cone. An object of the split enhancement is a homotopy summand of a finite twisted complex \(T\). This follows also for cones of maps between summands by adding complementary summands and extending by zero. Let \(e\in H^0\En(T)\) be the corresponding idempotent. Here we compute \(D=\En(T)\) in the finite twisted-complex model, so its underlying supermodule on the Floer side is finite projective over \(B\). In the full module model a Hom need not itself be finite. To transfer the test, realize the finite twisted complex by the twisted Yoneda map. Its one-input component on Hom is a homotopy equivalence by Lemma~\ref{lem:bar} and successive cones. This map uses only finite triangular insertions on any input word and is compatible with specializing the coefficients. Consequently the idempotent on the module side and the corresponding class in \(H^0D\) have the same vanishing test after each specialization. For the mirror use \(R\otimes B\) and specialize at all its closed points, which is valid since a contracting homotopy over a fibre specializes. Left composition by a cycle representing \(e\) is a homotopy idempotent chain map of \(D\), by the binary and ternary identities and the equality \(e^2=e\) in cohomology. If the given summand vanishes after specialization the map is nullhomotopic there. Over the local ring lift a homotopy using projectivity. The resulting homotopic map \(a\) has matrix entries zero modulo the maximal ideal. Consequently \(1-a\) is a chain isomorphism over the local ring. Since \([a]^2=[a]\), it follows that \([a]=0\). Apply it to the unit. Thus \(e\) vanishes in every localization and is zero. For an ordinary finite complex the same proof works with \(e=1\).
\end{proof}

\subsection{An algebraic splitting}
All \(A=A_G\) are finite-dimensional graded separable. Choose an even bimodule splitting of multiplication and write its value at \(1\) as
\begin{equation}\label{eq:sep}
 \sigma=\sum_i a_i\otimes b_i,\qquad
 \sum_i a_i b_i=1,\qquad
 \sum_i c a_i\otimes b_i=\sum_i a_i\otimes b_i c .
\end{equation}
Take \(|a_i|=|b_i|\). For a Clifford presentation one possible formula averages \(x\otimes x^{-1}\) over the finite group generated by an orthonormal Clifford basis and \(-1\), using the convention \(x_j^2=1\). Invariance follows by reindexing. For a product of fields take the sum of the diagonal primitive tensors.

For a right \(A\)-module \(M\) and a left \(A\)-module \(N\), the balancing projection in the order \(M\otimes N\) is
\begin{equation}\label{eq:bal}
 m\otimes n\longmapsto\sum_i (m a_i)\otimes (b_i n).
\end{equation}
Its image realizes \(M\otimes_A N\). The same equalities hold for actions in a homotopy category. If \(\sigma\) is read as an element of \(A^e=A\otimes A^{\op}\), it gives an idempotent \(p=\sum a_i\otimes b_i^{\op}\). Indeed the two Koszul signs in its square cancel and \eqref{eq:sep} applies. The map
\begin{equation}\label{eq:diagsplit}
 A^e p\longrightarrow A,\qquad r p\longmapsto r\cdot 1
\end{equation}
is an even isomorphism of left \(A^e\)-modules, with inverse \(a\mapsto(a\otimes1)p\). Here \((a\otimes b^{\op})\cdot x=(-1)^{|b||x|}axb\).

\begin{prop}[Generation on the Floer side]\label{pr:agen}
The objects \(G\bt V\), \(V\in\mf(S,\lambda_G-t)\), split-generate \(\F_X^\pi(S,t)\).
\end{prop}
\begin{proof}
For a family \(L\) of curvature \(t\) before taking summands, put \(V_G=\CF_B(G,L)\). This is a finite coefficient factorization of \(\lambda_G-t\). Composition gives a right action of \(A_G\) on \(V_G\) in the homotopy category. Explicitly, the binary operation with a constant cocycle gives a coefficient map, the two-input equation passes it to classes and the three-input equation gives associativity up to homotopy. These are the positive-arity polygon equations of Section~\ref{sec:coeff}. The action of the unit is homotopic to the identity.

Use \eqref{eq:bal} on \(G\bt V_G\), ordering the coefficients first in tests \(\om(-,G\bt V_G)=V_G\otimes\om(-,G)\). The action is \(v\otimes c\mapsto\sum (v a_i)\otimes (b_i c)\) with the graded interchange understood. In the order \(G\bt V_G\) the endomorphism is \(\sum_i(-1)^{|a_i|} b_i\otimes R_{a_i}\), with \(R_a(v)=(-1)^{|a||v|}v a\). This is the graded flip needed for this use of \eqref{eq:sep}. The identities \eqref{eq:sep} prove idempotence. Evaluation \(G\bt V_G\to L\) is the cycle corresponding to \(1_{V_G}\) in \(\om_B(V_G,\CF_B(G,L))\). Restrict evaluation to the summands just defined and sum over \(G\).

At a closed point \(s\), the terms with \(\lambda_G\ne t(s)\) contract. Test the remaining evaluation on morphisms from each generating brane \(G'\) at this value. Orthogonality removes \(G\ne G'\). The map on the surviving part is
\[
 \HF(G',L_s)\otimes_{A_{G'}} A_{G'}\longrightarrow \HF(G',L_s),
\]
the module action isomorphism. G1 implies that the evaluation is an isomorphism on this fibre, including when there are no generators and the fibre category is zero. Lemma~\ref{lem:detect} proves it globally. The argument applies to \(L\) with coefficients as well. Taking cones and summands proves the claim.
\end{proof}

In the evaluation argument the order of the two factors is essential. On \(c\otimes v\) in the Floer-first order the interchange in composing with \(b_i\otimes R_{a_i}\) contributes \((-1)^{|a_i||c|}\). Applying \(R_{a_i}\) contributes \((-1)^{|a_i||v|}\). After the flips into and out of the coefficient-first order the remaining sign is \((-1)^{|a_i|}\), precisely the prefactor in the projector. This accounts for the difference between this projector and the one in the kernel below.

\subsection{Reduction to one fixed list of branes}\label{sec:restrict}
Let \(\al\) be the full curvature-labelled category on the finitely many constant \(G\)'s, over \(\C\), \emph{retaining} the morphisms between different curvatures. Write \(\al_B=\al\otimes_\C B\). Use the full module subcategory
\[
 \mathcal D_B(t)=
  \left\langle h_G\otimes V\ :\ G\in\al,\quad
             V\in\mf(S,\lambda_G-t)\right\rangle^\pi
\]
over \(\al_B\), with brackets denoting finite pretriangulated closure. There is a quasi-equivalence
\begin{equation}\label{eq:restrict}
 \F_X^\pi(S,t)\longrightarrow\mathcal D_B(t),\qquad
 L\longmapsto M_L,\qquad M_L(G)=\CF_B(G,L).
\end{equation}
Indeed restrict the full module model to this fixed list. The restriction of the representable for \(G\bt V\) is \(h_G\otimes V\). For maps out of this object into a representable both evaluation tests in Lemma~\ref{lem:bar} give \(\om_B(V,\CF_B(G,L))\), and restriction commutes with evaluation at the unit. The same holds in the full model by pulling the coefficient off the representing brane, since the structure operations compose coefficient maps in boundary order. Thus restriction induces a homotopy equivalence on these Hom spaces, also for distinct output labels. The assertion extends to both split closures. In detail, fixing either input, a cone in the other gives a cone of Hom factorizations and a retract gives a retract. Homotopy equivalences are stable under both operations. Use Proposition~\ref{pr:agen} on the source. Full faithfulness and the displayed list give essential surjectivity. This proves \eqref{eq:restrict}, including the Hom comparison between labels.

Extension of scalars on modules over \(\al\) uses the same list over every base. In particular \(M_L\) on a geometric family pulls back by the actual change of coefficient rings. The identification extends to twisted complexes and homotopy summands by the indicated block and telescope constructions.

\needspace{14\baselineskip}
\section{One geometric kernel}\label{sec:kernel}
For each \(G\), \(E_G^\vee\) is the graded dual with its Hom differential, of square \(\lambda_G-W\). Thus \(G\bt E_G^\vee\) has curvature \(W\). The endomorphism cohomology of this object is \(A_G\otimes B_G^{\op}\) by the Künneth formula over \(\C\). Define
\begin{align}
 p_G&=\sum_i a_i\otimes\alpha_G(b_i)^\vee,\label{eq:pG}\\
 \K&=\bigoplus_G\big(G\bt E_G^\vee,p_G\big)
          \quad\in\F_X^\pi(\Y,W).\label{eq:kernel}
\end{align}
The transpose is graded, \(b^\vee(\psi)(v)=(-1)^{|b||\psi|}\psi(bv)\). Hence \eqref{eq:pG} is precisely the idempotent from \eqref{eq:diagsplit}. The sum includes the quaternionic object only once.

\subsection{The functor on arbitrary inputs}
Represent \(\K\) once as a right module over \(\al_R\) of label \(W\) using \eqref{eq:restrict}. Denote this module by \(P\), and write \(D=R\otimes_\C B\). In the fixed module model the functor is the differential graded functor
\begin{equation}\label{eq:modulekernel}
            M\longmapsto
  \mathcal H_{\al_D}(P\otimes_R D,\ M\otimes_B D).
\end{equation}
It acts by postcomposition. Its output differential squares to \(W-t\) by the module square formula. On the original category, first use \eqref{eq:yoneda} and restrict. This specifies the higher operations. Formula~\eqref{eq:restrict} applied over the product base identifies \eqref{eq:modulekernel} with the Floer Hom in \eqref{eq:fun}. For the unsplit sum before taking the idempotents in \eqref{eq:pG}, Lemma~\ref{lem:bar} reduces the value, up to homotopy, to
\begin{equation}\label{eq:raw}
               \bigoplus_G \CF_B^*(G,L)\otimes_\C E_G .
\end{equation}
The squares on the two factors are respectively \(\lambda_G-t\) and \(W-\lambda_G\). This is finite projective for a geometric input. Cones and homotopy retracts therefore give objects of the split target for all inputs. In particular we take the summand in the representing module \emph{before} applying Hom. This makes the construction functorial without requiring any objectwise choices of chain-level projections.

Precomposition by \eqref{eq:pG} in this finite model acts in the homotopy category by
\begin{equation}\label{eq:kernelaction}
 v\otimes e\longmapsto\sum_i(v a_i)\otimes\alpha_G(b_i)e .
\end{equation}
For the sign, write \(j(e)(\psi)=(-1)^{|e||\psi|}\psi(e)\) for graded biduality. Then \(j(e)\circ b^\vee=(-1)^{|e||b|}j(be)\). The interchange with \(a_i\) contributes \((-1)^{|e||a_i|}\), so the signs cancel.

The calculation with evaluation holds at the level of homotopy, which matters for arbitrary pullback. For example, for \(B\to B'\) put \(D'=R\otimes B'\). There is a natural map
\[
 \mathcal H_{\al_D}(P_D,M_D)\otimes_D D'
       \longrightarrow
 \mathcal H_{\al_{D'}}(P_{D'},M_{D'})
\]
obtained by extending each multilinear component. We do not commute tensor product past an infinite product. For \(h_G\otimes E_G^\vee\) in the first slot this map is a homotopy equivalence by the evaluation homotopy equivalence of Lemma~\ref{lem:bar} and finite projectivity of \(E_G^\vee\). It follows for \(P_D\) by naturality and passage to a retract. The componentwise maps respect identity changes and successive extensions on the nose. Thus they give the required functorial pullback comparison, even over nilpotent thickenings. The identical proof gives the tensor comparison in the second slot with a coefficient factorization and the comparison with restriction of scalars in auxiliary variables. In each case the canonical map is tested on the finite representing sum and then on its retract. The argument only uses an equivalence up to homotopy of the resulting factorizations, so auxiliary coefficient modules may have infinite rank.

\subsection{Full faithfulness on the generators}
If \(G'\ne G\), the summand indexed by \(G'\) in \eqref{eq:raw} on the input \(G\) contracts. For equal curvatures this is G1. For unequal curvatures use \(d/(2(\lambda_{G'}-\lambda_G))\) on \(\CF(G',G)\). It anticommutes with the operator on the other factor by graded interchange. On the surviving summand contract the Floer complex onto \(A_G\) as a complex of vector spaces. In the homotopy category the image of \eqref{eq:kernelaction} is then
\[
 A_G\otimes_{A_G} E_G\simeq E_G .
\]
Here, and only as shorthand, a tensor over the cohomology algebra denotes the image of the balancing projector. Explicit maps are \(a\otimes e\mapsto\alpha_G(a)e\) and \(e\mapsto\sum_i a_i\otimes\alpha_G(b_i)e\). The equations hold in the homotopy category by \eqref{eq:sep}. In this identification \(\Phi\) on endomorphism cohomology is exactly \(\alpha_G\).

Consequently \(\Phi(G\bt V)\simeq E_G\bt V\), compatibly with coefficient maps. For two such objects at the same \(t\) and with the same \(G\), the map on morphism cohomology is
\[
 \alpha_G\otimes1\colon A_G\otimes H^*\om_B(V,V')
 \longrightarrow B_G\otimes H^*\om_B(V,V').
\]
For different \(G,G'\) of the same curvature, both sides are acyclic by orthogonality. For different curvatures, even when \(t\) is nonconstant, the nonzero scalar curvature difference on the first tensor factor gives the same contracting homotopy on both sides. Proposition~\ref{pr:agen} now gives full faithfulness.

\section{Relative generation on the mirror and the diagonal}\label{sec:diag}

\begin{lemma}\label{lem:bgen}
The objects \(E_G\bt V\) for \(V\in\mf(S,\lambda_G-t)\) split-generate \(\B_\Y^\pi(S,t)\).
\end{lemma}
\begin{proof}
First let \(T\) be a finite factorization of \(W-t\). The Koszul complex on the \(d\) partial derivatives in the normalized matrix chart resolves the finite reduced critical ring. At a critical point the derivatives are regular parameters by the invertible Hessian. Away from the critical points at least one is a unit locally. The resolution remains exact after tensoring over \(\C\) with \(B\). Tensoring \(T\) with the ordinary Koszul complex on these derivatives gives an object containing \(T\) as a summand. Indeed each multiplication is nullhomotopic by \eqref{eq:jac}, so each successive cone is split.

Let \(T_p=T|_{\{p\}\times S}\), of square \(W(p)-t\). Let \(k_{p,*}\) be the contraction-equation stabilization of the point for \(W-W(p)\). We claim
\begin{equation}\label{eq:cut}
 T\otimes K(\partial W,0)\simeq
 \bigoplus_{p\in\Crit(W)} k_{p,*}\bt T_p .
\end{equation}
For any finite test factorization \(U\) of \(W-t\), both sides give, after applying \(\om(U,-)\), the same complex up to natural quasi-isomorphism,
\(
 \bigoplus_p\om_B(U_p,T_p)
\).
For the left side use the contraction-equation assertion of Lemma~\ref{lem:augment} on \(\partial W\), then split the reduced critical ring. For the right side use it on the point equations. Yoneda proves \eqref{eq:cut}. No smoothness of \(S\) is needed.

For a point \(p\) on the slice representing \(E_G\), cut that slice down to \(p\) by its \(f\) remaining affine coordinate equations. Tensor \(E_G\) by the corresponding ordinary Koszul complex, with exterior multiplication convention. This is \(\eqdag_{\{p\}}\), a shift of \(k_{p,*}\), since those extra entries can have zero partner. Thus every term on the right of \eqref{eq:cut} belongs to the required split closure. This includes all the points on the quaternionic slice. The argument extends to summands.
\end{proof}

This proves the quasi-equivalence in Theorem~\ref{th:main}. In particular it is an enhanced equivalence on each fibre. For a point base, passage to the homotopy category on the mirror is the split singularity category of the corresponding hypersurface by the matrix factorization description \cite[Theorem 3.9]{OrlovLG} under the hypotheses checked in the proof of Theorem~\ref{thm:all}.

\subsection{The closed sector}\label{sec:closed}
At fixed \(\lambda\) use the \emph{unital} transport of the even quantum actions. Write \(C\) for the word scalar of Section~\ref{sec:coeff}. Its value on the empty word is \(-1\) and on a single suspended letter of even underlying degree it is \(1\). Thus conjugation alone would negate the zero-input component of an even quantum action. On the Hochschild commutator complex transport these cocycles by
\[
                         \eta\longmapsto -C\eta C^{-1}.
\]
Indeed \(C\) intertwines the two bar operators, and the additional scalar commutes with the differential. The resulting zero-input component is the actual closed--open cap. Under Yoneda a closed \(a\) gives \([j(a)]\), in particular \([j(e_L)]=[1_{h_L}]\). Thus \(c[e_L]\) gives \(c[1_{h_L}]\). On these classes multiplicativity and preservation of the unit follow by faithful evaluation in the graded centres, proved below. This normalization is separate from transport of a formal curvature insertion.

The trace on cohomology agrees with this rule. The two cyclic contractions of closed arrows \(a,b\) have the suspended interchange sign and the opposite boundary signs. Hence
\[
 \tau\big(\mu^2(a,b)\big)
   =(-1)^{1+(|a|-1)(|b|-1)}\tau\big(\mu^2(b,a)\big).
\]
The factor \((-1)^{|b|}\) in the product gives the usual graded cyclicity \(\tau(ab)=(-1)^{|a||b|}\tau(ba)\). For an explicit check, write \(u_a=|a|-1,\ u_b=|b|-1\) modulo two. In the two-letter cyclic boundary the terms on \(\mu^2(a,b)\) and \(\mu^2(b,a)\) have exponents \(u_b+1\) and \(u_b(1+u_a)+1\), respectively. Their difference is \(u_a u_b\). See \cite[Lemma 2.4 and (A.3.5)]{She} and the differential in \cite[(5.15)--(5.16)]{Ab}.

Use the direct factor of \(\Jac(W)\) supported at the points with \(W(p_I)=\lambda\). Restriction of Hochschild cohomology to the generating subcategory is an isomorphism by Morita invariance. The cohomology algebras there are graded separable, so the minimal models are formal and their Hochschild cohomology consists of their graded centres in length zero. Explicitly, the splitting \eqref{eq:sep} contracts positive Hochschild lengths for the associative algebra, and successively removes the higher products of a minimal model. This is the usual intrinsic formality argument \cite[Corollary 6.4]{She}. Thus a class is determined here by its zero-input actions on all the generators. By \eqref{eq:label} and our calculation on \(E_G\), the functor carries
\[
 \CO(e_I)\ \longmapsto\
 \text{multiplication by the characteristic function of }p_I
 \quad\text{in the Jacobian ring}.
\]
Choose any regular lift of that function. Equation~\eqref{eq:jac} verifies its zero-input action, which determines its Hochschild class. In particular the lift of \(c_j(S_X^*)\) can be taken to be the regular function \(\Delta_{\{0,\ldots,k\}\setminus\{k-j\}}/\Delta_{\{0,\ldots,k-1\}}\), with value \(E_j(I)\) by the alternant formula. This proves the closed-sector assertion, also for a multiple critical value. On the relative generating objects the same comparison of actions is obtained by tensoring with the identity of \(V\).

\subsection{The diagonal identity and its parity}
Consider \(S=\Y_z\), \(t=W(z)\), with the output mirror denoted \(\Y_y\). Write
\[
 C_{ij}=E_i(y)\bt E_j(z)^\vee,\qquad \lambda_i=\lambda_j,
\]
using the indices of the chosen branes. These \(C_{ij}\) split-generate by Lemma~\ref{lem:bgen} twice, with graded duality for the coefficient side. Distinct ordered pairs are orthogonal by the same contraction and support tests used for full faithfulness. The object \(\Phi_{\Y,W}(\K)\) is the sum of the summands of \(C_{ii}\) cut out by
\[
 \widehat p_i=\sum_r \alpha_i(a_r)\otimes\alpha_i(b_r)^\vee
       \in H^*\En(C_{ii}).
\]
This follows by applying the proved action on \(G_i\) and using coefficient compatibility. By Lemma~\ref{lem:augment},
\[
 H^*\om(\eqdag_{\Delta_\Y},C_{ij})
       =H^*\om(E_j,E_i).
\]
For \(i\ne j\) this vanishes. For \(i=j\) it is \(B_i\), with the left \(B_i^e\)-action from \eqref{eq:diagsplit}. The even class corresponding to \(1_{E_i}\) therefore factors through the indicated projector. Together these classes give a map
\[
 \eqdag_{\Delta_\Y}\longrightarrow\Phi_{\Y,W}(\K).
\]
Testing contravariantly into \(C_{ii}\) gives the isomorphism \(B_i^e\widehat p_i\to B_i\) of \eqref{eq:diagsplit}. All other tests vanish. Generation proves the diagonal identity. In particular distinct critical points of the same value do not acquire off-diagonal terms. The use of \(\om(\eqdag_{\Delta_\Y},-)\) fixes the shift. Compare the opposite Hom convention for the identity kernel in \cite[Section 6]{Dyc}.

\subsection{Mixed-curvature morphisms}
One can keep more than the separate quasi-equivalences at fixed curvature. For \(L_i\) over \(S\) of curvatures \(t_i\), the one-input map, with restriction of scalars to \(B\) on the right, gives a homotopy equivalence of factorizations of \(t_0-t_1\),
\begin{equation}\label{eq:mixed}
 \CF_B(L_0,L_1)\ \longrightarrow\
 \om_{R\otimes B}(\Phi(L_0),\Phi(L_1)).
\end{equation}
On the right we allow all coefficient factorizations. The assertion includes that after restriction of scalars the result is a \emph{homotopy retract of a finite projective factorization over \(B\)}. To record individual nullary terms as well, give an output with \(D_i^2=W-t_i\) label \(W-D_i^2=t_i\), adding the common scalar \(W\) to the negative-square label. Its strict nullary term is \(s(t_i1_i)\). The mixed supercommutator is unchanged. Its square on \(a\) is
\[
          D_1^2a-aD_0^2=(t_0-t_1)a ,
\]
as required by \eqref{eq:d2}. The differing labels need no change of the morphism maps.

Indeed test first on \(G_i\bt V_i\). On these tests the one-input map is the original map on the constant generators tensored with the identity on \(\om_B(V_0,V_1)\). This follows from the Yoneda formula with coefficients and remains true up to homotopy on the natural retract, since precomposition uses only the kernel. At equal generator curvature the map on the constant factors is a quasi-isomorphism of complexes of vector spaces, hence a homotopy equivalence. At unequal generator curvatures both constant factors contract by dividing the differential by twice its scalar square. Tensor with the coefficient factorization in either case. For extension to the split closure, hold each argument fixed in turn. Closed degree-zero maps in the other argument at its fixed curvature give naturality in the homotopy category by the two-input functor equation. Finite twisted cones give triangles of coefficient factorizations by the block triangular formulas, and summands give retracts. Thus Proposition~\ref{pr:agen} proves \eqref{eq:mixed}. For families over different bases first pull them to the product of the bases.

\paragraph{Why retracts matter.}
Even for a smooth coefficient base, replacing a homotopy retract by a finite projective representative can fail. Let \(B=\C[x,y]\), \(f=y^2-x^2(1+x)\) and let \(P\) be \eqref{eq:K} for equations \((x,y)\) and partners \((-x(1+x),y)\). Complete at the origin and set
\[
 u=y-x\sqrt{1+x},\qquad v=y+x\sqrt{1+x}.
\]
These form formal coordinates and \(f=uv\). Changing the equation frame and then the partners by a skew syzygy gives \((u,v)\) with partners \((v,0)\). Thus \(\widehat P\) is the tensor product of \(E=\kk^!(u,v)\) in one exterior generator and the ordinary Koszul complex for \(v\). On \(E\), \(v\) is nullhomotopic by exterior multiplication. Hence \(\widehat P\simeq E\oplus E[1]\). The projector onto \(E\) descends to a homotopy idempotent on \(P\). Indeed the finite endomorphism complex has cohomology killed by \(x,y\), by the two contraction homotopies. Flat completion induces an isomorphism on this cohomology, including its product.

For a finite projective representative over \(B\), the cokernel of its even-to-odd arrow would have equal generic ranks on the two completed branches. The ring \(B/(f)\) is a domain since \(1+x\) is not a rational square. Both branch maps into \(\C((x))\) are injective on this ring, so both ranks equal its generic rank. Their difference is invariant under homotopy equivalence over the complete local ring. In fact a unit entry splits off a contractible pair with cokernel zero or free over the hypersurface. After all such splittings the differentials vanish modulo the maximal ideal, so a homotopy equivalence of the remaining finite free factorizations is invertible by reduction and Nakayama. But the cokernel for \(E\) is \(\widehat B/(u)\), of ranks \(1,0\). Consequently the descended summand exists in the split category and has no such finite representative.

This example can occur in \eqref{eq:mixed}. Take one primitive summand \(G=(H,e_I)\) of the quaternionic brane, with \(\HF^*(G,G)=\C\) in even parity. Write \(M\) for the descended summand of \(P\). Use \(G\bt B\) with the even coefficient line of square zero, and \(G\bt M\), of total labels \(0,-f\), respectively. Their mixed Hom is homotopy equivalent to \(M\), by contracting the constant endomorphism complex over \(\C\) onto its cohomology and tensoring with \(M\).

\subsection{An inverse by convolution}\label{sec:inverse}
Write \(p:\Y_z\times S\to S\). With \(P_z\) the fixed representing module and \(Q\in\B_{\Y}^\pi(S,t)\), set
\begin{equation}\label{eq:inverse}
 \Psi_{S,t}(Q)=p_*(P_z\otimes_{R_z}Q(z,s))[d].
\end{equation}
Here \(p_*\) restricts coefficients to \(B\), keeping the same finite list of test branes. The label is \(W(z)-(W(z)-t)=t\). This is a differential graded operation on modules, temporarily allowing arbitrary coefficient modules. The shift uses the parity of the complex dimension.

It lands in \(\mathcal D_B(t)\). Test first on \(Q=E_j\bt V\). Before the projection cutting out \(P_z\) the coefficients on \(h_{G_i}\) are \(\om_R(E_i,E_j)\otimes_\C V\), by graded duality. For \(i\ne j\) the constant factor contracts, by disjoint critical support or by its unequal scalar squares. For \(i=j\) the coefficient before tensoring with \(V\) contracts onto the finite-dimensional \(B_j\) over \(\C\). The actual answer is a homotopy summand of these objects. Lemma~\ref{lem:bgen} and preservation of cones and retracts prove the assertion for all \(Q\).

By the tensor and restriction comparisons after \eqref{eq:kernelaction}, applying \(\Phi\) to \eqref{eq:inverse} brings \(\mathcal H(P_y,P_z)\) under the same restriction of scalars. The diagonal identity gives a natural equivalence of the composite with
\[
 Q\longmapsto (p_{ys})_*
 \big(\eqdag_{\Delta_{\Y}}(y,z)[d]\otimes Q(z,s)\big)
 \simeq Q(y,s),
\]
where \(p_{ys}\) forgets \(z\). For the last equivalence, use \(T\) from Section~\ref{sec:koszul} to obtain the contraction-equation model. Its augmentation restricts the exterior degree-zero part to \(z=y\). Before adding the partner terms and the differential of \(Q\), this is the ordinary Koszul resolution of the underlying graded module \(Q(y,s)\). It splits over \(R_y\otimes B\). Indeed, on a finite model all its terms and its quotient are projective over that ring, as \(R_y\otimes R_z\otimes B\) is free over \(R_y\otimes B\). Test by Hom from any coefficient factorization of \(W(y)-t\) over \(R_y\otimes B\). The split Koszul contraction still works on this Hom, so the finite perturbation argument of Lemma~\ref{lem:augment} proves that the augmentation induces a quasi-isomorphism. Thus the augmentation is a homotopy equivalence. It extends to summands by naturality. This proves \(\Phi\Psi\simeq\id\).

\paragraph{Naturality of the inverse.}
The last identity also holds in the enhanced sense over \(B\). The tensor comparisons used above are natural equivalences in the fixed module model. An isomorphism of the two diagonal factorizations is represented by an even closed map with a homotopy inverse, so tensoring that map with the variable \(Q\) gives a natural equivalence. The final augmentation is natural as well.

For precision, write \(F\) for the differential graded functor \eqref{eq:modulekernel} on \(\mathcal D_B(t)\). For two functors \(J_0,J_1\) with values there, postcomposing their \(A_\infty\) transformation complex by \(F\) is a quasi-isomorphism. Filter the cone by minimal input length. On the associated graded we have products of Hom from tensor powers of input spaces to the cones of the Hom maps of \(F\). These last cones are contractible over \(B\) by \eqref{eq:mixed}. The contractions act on the output and preserve the input conditions. A cocycle in the total cone can thus be killed one length at a time, with no convergence issue in the product over lengths. Likewise a closed transformation which is an objectwise homotopy equivalence is invertible in the homotopy category of functors, by the same argument applied to composition with it on either side. Apply this to lift \(\Phi\Psi\Phi\simeq\Phi\) through \(F\). This proves \(\Psi\Phi\simeq\id\) without a choice of splittings of acyclic complexes over a possibly singular base.

\section{Recognizing a family from its first derivatives}\label{sec:jets}

A pointwise match of objects can miss deformations. We give a lifting criterion that uses the Clifford vectors and also descends the isomorphism to the algebraic chart.

Let \(S=\Spec B\) be smooth affine, \(w\in B\). Suppose \(P,Q\in\mf^\pi(\Y\times S,W-w)\) have contractible fibres away from a finite set \(\Sigma\subset S(\C)\) of critical points of \(w\). For \(s\in\Sigma\), take an even isomorphism \(j_s\colon P_s\simeq Q_s\). The first derivative of a factorization at \(s\) is a map
\(\kappa_P\colon T_sS\to H^1\En(P_s)\)
defined by differentiating in a local frame. For projective modules use a connection. A change of connection changes the representative by a boundary. For a homotopy summand compress this map by its idempotent. To justify compression, take a tangent map from the dual numbers \(\C[\varepsilon]/(\varepsilon^2)\) at \(s\). The potential has no first-order variation. Test by Hom from a constant object at the central potential. The short exact sequence of test complexes given by multiplication by \(\varepsilon\) from the special fibre and reduction back to it has a connecting map. In a frame this map is postcomposition by the derivative. It commutes with every closed degree-zero comparison of families, hence with the idempotent on cohomology. Its restriction to the image gives the claimed compression, independently of the ambient finite model.

\needspace{12\baselineskip}
\begin{lemma}[Lifting]\label{lem:lift}
Suppose at each \(s\in\Sigma\) the maps \(\kappa_P,\kappa_Q\) are intertwined by \(j_s\). Suppose further that the graded algebra \(H^*\En(Q_s)\) is a nondegenerate Clifford algebra in which the images of a basis of \(T_sS\) are linearly independent Clifford vectors. Then there is an isomorphism \(P\simeq Q\) over \(\Y\times S\) inducing all the \(j_s\). The span of the vectors may be totally isotropic.
\end{lemma}
\begin{proof}
First take finite models. Write \(C=\om(P,Q)\), a two-periodic complex finite projective over \(D=R\otimes B\). Fix \(s\), let \(\f\subset B\) be its maximal ideal, \(C_r=C/\f^r C\), and put \(A=H^*\En(Q_s)\). Use \(j_s\) to identify \(H^*(C_1)=A\). By smoothness and flatness the associated graded cohomology for the first page of the \(\f\)-adic filtration is
\[
 A\otimes\operatorname{Sym}(T_s^*S).
\]
In parameters \(z_j\) with dual basis \(\xi_j\), the next differential is
\begin{equation}\label{eq:ad}
 \partial_1(a)=\sum_j z_j[\kappa_Q(\xi_j),a]_{\rm s}.
\end{equation}
Indeed on a lifted morphism differentiate \(D_Q a-(-1)^{|a|}aD_P\), and use the intertwining hypothesis.

Antisymmetrization identifies the underlying vector space of a Clifford algebra with its exterior algebra. Supercommutation by a Clifford vector is contraction with its polar covector, as follows first on vectors and then by the superderivation rule. Those covectors are independent by nondegeneracy of the ambient form. After choosing a dual basis, \eqref{eq:ad} is the Koszul differential on the variables \(z_j\) tensored with the exterior algebra of the unused directions. Thus its cohomology in every positive polynomial degree vanishes. This statement concerns polynomial degree, independent of the parity grading.

Here are details of the lifting and descent. The class \(j_s\) lifts to \(C_2\) because its first obstruction is \(\partial_1(1)=0\). If a class has been lifted to \(C_r\), \(r\ge2\), its next obstruction is represented by the degree-\(r\) leading term of the differential of a lift. This class in \(H^1(C_1)\otimes\operatorname{Sym}^r(T_s^*S)\) is a \(\partial_1\)-cycle by \(d^2=0\). Subtract a leading cocycle of polynomial degree \(r-1\) whose \(\partial_1\) gives that obstruction. This keeps the original specialization and makes the obstruction zero, so the class lifts one order further.

Only a finite lift is needed. Artin--Rees for \(\im(d\colon C^0\to C^1)\subset C^1\) over the Noetherian ring \(D\) gives, for \(r\) large,
\[
 \im d\ \cap\ \f^r C^1\ \subset\ \f\,\im d .
\]
Consequently a representative closed modulo \(\f^r\) can be made exactly closed by subtracting a member of \(\f C^0\). This gives a global class with the prescribed specialization at \(s\). Combine the finitely many classes using Chinese remaindering in \(B\). The resulting map is a fibrewise isomorphism, so Lemma~\ref{lem:detect} applies.

For summands work in the ambient finite Hom complex. The two projectors induce the homotopy idempotent \(a\mapsto e_Q a e_P\) there. This gives compatible idempotents on the cohomology of all \(C_r\) and their successive kernels. The connecting maps commute with them. Take their images in the exact sequences at each step. Equation~\eqref{eq:ad} is the induced differential on that image. The preceding obstruction argument takes place there, and after Artin--Rees one applies the projectors to the closed global map. Thus strict chain-level idempotents and convergence of power series are unnecessary.
\end{proof}

One can also describe the obstruction step using the short exact sequence with kernel \(\f^r C/\f^{r+1}C\). The obstruction is its connecting map applied to the current class in \(H^0(C_r)\). The composition of the two successive first differentials is zero because the original differential squares to zero. More specifically, the degree-\(r\) obstruction representative lifts as a closed element of \(\f^r C\), namely the differential of an ambient lift, so it is in the kernel of the next first differential. Changing the lift at degree \(r-1\) changes the connecting class by the image of that first differential. All these maps commute with the two cohomological projections. This explains why it suffices to keep the prescribed residue, without fixing higher jets along the way.

\begin{rem}[Two tests on \(\G(1,2)\)]\label{rem:nonflat}
The simplest example also gives a direct calculation of a mixed Hom. Let \(W(y)=y+y^{-1}\) and let \(u,v\) be units of the base ring \(B\). Put
\[
 x=y-u,\quad \alpha=1-(yu)^{-1},\qquad
 z=y-v,\quad \beta=1-(yv)^{-1}.
\]
The graph objects \(P_u=\kk^!(x,\alpha)\) and \(P_v=\kk^!(z,\beta)\) have squares \(W(y)-W(u)\) and \(W(y)-W(v)\). As a factorization over \(B\) their Hom has a particularly small model,
\begin{equation}\label{eq:line}
 \om_{B[y^{\pm1}]}(P_u,P_v)\ \simeq\
 \left(B\xrightarrow{\ u-v\ }B\xrightarrow{\ 1-(uv)^{-1}\ } B\right).
\end{equation}
The common square is \(\Delta=W(u)-W(v)=z\beta-x\alpha\).

Here is a direct homotopy calculation over the ring. Write an even matrix as \(\operatorname{diag}(f,g)\), an odd one as \(\left(\begin{smallmatrix}0&r\\s&0\end{smallmatrix}\right)\). The two differentials are
\[
 (f,g)\longmapsto(\beta g-\alpha f,zf-xg),\qquad
 (r,s)\longmapsto(xr+\beta s,zr+\alpha s).
\]
Projection to \(f(u)\) and \(s(u)\) gives the asserted map. In its kernel write
\[
     (f,g)=(xp,zp-q),\qquad (r,s)=(l-\beta k,xk).
\]
These coordinates are unique even over a nonreduced base, since \(x\) is monic and \(u\) invertible. The maps in these coordinates are \((p,q)\mapsto(\Delta p,q)\) and \((l,k)\mapsto(l,\Delta k)\). The identity entries contract the kernel. The projection splits on underlying graded modules by constant lifts. For a graded section \(j\) and a kernel contraction \(h\), the section \(j-h(Dj-jD)\) is closed, proving \eqref{eq:line}.

Now set \(B=\C[\delta]/(\delta^2)\), \(u=1\), \(v=1+\delta\). Both potentials are \(2\). The two arrows in \eqref{eq:line} are \(-\delta,\delta\), with image and kernel both equal to \((\delta)\). Thus the Hom is acyclic. Both families are nonzero since their reductions are the same nonzero object by Lemma~\ref{lem:cl}. There is no isomorphism between them. The Hom is not contractible over \(B\), since a contraction would specialize to one on the reduction, where both arrows vanish. Consequently \(H^*(\om(P_u,P_v))\otimes_B\C\to H^*(\om(P_1,P_1))\) misses even the identity. This is a failure of base change for cohomology. The equivalence of factorizations \eqref{eq:line} itself specializes correctly.

The coefficient of \(\delta\) in the moving differential at \(y=1\) is \(-\we_1+\an_1\), of square \(-1\). For the constant family it is zero. These operators cannot be intertwined by an isomorphism. This is the necessary first-order test, obtained by reducing a putative chain comparison modulo \(\delta^2\). The base of this example is singular, so the sufficiency assertion of Lemma~\ref{lem:lift} does not apply. The identification with two systems on the circle follows by pulling the smooth chart comparison of Section~\ref{sec:compare} back along the two maps from \(\Spec B\), and using \eqref{eq:mixed}.

One can also see the need for the intertwining hypothesis over a smooth base. Take \(B=\C[v^{\pm1}]\), with \(u=v^{-1}\). Again \(W(u)=W(v)\). Off \(v=\pm1\) both fibres are contractible, and at those two points the specialized graph objects coincide. The two arrows of \eqref{eq:line} are \(v^{-1}-v,0\), so \(H^0=0\) and \(H^1=B/(v^{-1}-v)\). In particular there is no even isomorphism over this curve. At either critical point the two derivatives are opposite nonzero Clifford vectors, since \((v^{-1})'=-1\) there. The even endomorphisms in cohomology are scalars, so no even intertwiner exists. These smooth families satisfy the other hypotheses of the lifting lemma.
\end{rem}

\subsection{Preservation of the derivative by the kernel}
Let \(L_s\) be a family as above at a critical system \(s_0\). Its Floer derivative is the element of \(\HF^1(L_{s_0},L_{s_0})\) obtained from \(\CF(L_{s_0},L_s)\) on the unit. For any constant first argument \(J\) the derivative on \(\HF(J,L_{s_0})\) is postcomposition with this class, by the same module equation. This uses \(w_J=w(s_0)\) for the test on ordinary cohomology. To compute the derivative of \(\Phi(L_s)\) as an endomorphism class, differentiate \eqref{eq:raw} and compress by \eqref{eq:kernelaction}. The coefficient \(E_G\) is independent of \(s\). Unequal-curvature and orthogonal terms of the central object are contractible. On each surviving term, passing from \(\CF(G,L_{s_0})\) to its cohomology is a contraction over \(\C\), so the derivative gives precisely the class just described, tensored with \(1_{E_G}\). Consequently
\begin{equation}\label{eq:derivative}
 \kappa_{\Phi(L)}=\Phi_*(\theta_L).
\end{equation}
In particular at a chosen generating system this is \(\alpha_G(\theta_L)\). The connecting-map description just given allows the derivative to be restricted to the homotopy image without differentiating an idempotence identity on chains.

\section{Comparison with geometric Floer families}\label{sec:compare}

Let \(S\) be one of the scalar tori and \(\sG_h\) its brane family on \(X\), with potential \(w=W|_S\) for \(h=1\) and \(w=0\) for odd \(h>1\). Coordinates on \(S\) are the seed holonomies, with the change of determinant coordinates of \eqref{eq:hol} for \(h>1\). Consider
\begin{equation}\label{eq:familycomp}
 P=\Phi_{S,w}(\sG_h),\qquad Q=\eqdag_{Z_h|_S}.
\end{equation}
Both have square \(W-w\). The fibres are zero away from the finite scalar critical systems by G2 and Lemma~\ref{lem:support} (or the graph for \(h=1\)). At these systems \(dw=0\). The residual tangent calculation and \eqref{eq:derivative} show that the hypotheses of Lemma~\ref{lem:lift} hold at a system chosen in G1 by the choice \eqref{eq:match}. We must also treat the other critical systems in the same torus. This is where a separate sign at each point of a chart could have obstructed one comparison of families.

\subsection{Comparison within one simple summand}
Over a fixed label the split category is that of finite graded modules over a central simple superalgebra, with the two-periodic interpretation, by G1 and graded separability. We record the elementary facts used below. Objects with endomorphism algebra \(\Cl_m\) are isomorphic up to parity. Any graded algebra isomorphism between two such endomorphism algebras is induced by a homogeneous invertible morphism \(u\) of some parity \(\nu\) via
\[
 a\longmapsto (-1)^{\nu|a|} u a u^{-1}.
\]
In the matrix type, write the endomorphism algebra as \(\En(V^{\bar0}\oplus V^{\bar1})\). The dimensions of the two parts are determined up to exchange. An ordinary implementing matrix must be homogeneous because it intertwines the grading operators up to scalar. Composing with a grading operator accounts for the displayed sign. In the other type the algebra is \(\Mat_r(\C)\otimes\Cl_1\). A graded isomorphism is implemented on the even matrices by an ordinary change of basis, and can send the commuting odd involution to either of its two signs. A homogeneous odd implementer accounts for the other sign in graded conjugation. These descriptions also follow by taking one simple module and its shift in each case.

For odd \(h>1\), apply Lemma~\ref{lem:pbw} to the other critical system as well. Its endomorphism algebra is a Clifford algebra on \(m=hu\) vectors, and its prescribed \(u\)-dimensional tangent space is isotropic. By \eqref{eq:derivative} the same is true after applying \(\Phi\). Extend the identification of tangent spaces to an isometry of the two Clifford presentations. If an implementing isomorphism is odd, compose it on the target with an odd Clifford vector of nonzero square perpendicular to the prescribed tangent space. Such a vector exists because \(m-2u=(h-2)u>0\). Its graded conjugation fixes all those tangent vectors. This supplies an \emph{even} intertwiner at every such point.

\subsection{A consistent parity for torus charts}
For \(h=1\) the tangent vectors span the entire Clifford space. Fix a rational \(d\)-form \(\Omega\) given by the ordered logarithmic coordinate volume on one normalized seed torus. Under a mutation the changed logarithmic differential is minus its old value plus a combination of the unchanged ones. Relabelling and unimodular monomial changes also preserve this volume up to sign. Thus \(\Omega\) is regular and nowhere vanishing on every chart under discussion, with the same rational value on overlaps.

Keep the trace of Section~\ref{sec:cardy} on the geometric cohomology algebra. Equation~\eqref{eq:conv} has not changed that product. For the torus in holonomy coordinates one obtains
\begin{equation}\label{eq:vol}
 \tau\big(\theta(v_1)\cdots\theta(v_d)\big)
   =\epsilon_L\, c_d\,\mathrm i^{\,d}
         \left(\bigwedge_j d\log z_j\right)(v_1,\ldots,v_d).
\end{equation}
Here \(\epsilon_L=\pm1\) records the orientation of the ordered basis and the choice of shift. The number \(c_d\in\{1,-1\}\) is common in dimension \(d\). More explicitly it is \(\epsilon_{\rm tr}^{d}\) times the sign of the ordinary trace cap on an oriented point times the product of the ordinary triangle comparison signs on degrees \((j,1)\), \(1\le j<d\), with left-associated products. This description needs no absolute sign convention for the value of a trace on one fixed reference torus. It gives its ratio on every pair of tori. To verify it, insert \eqref{eq:tangnorm} into the left side. Every positive-order multiplication term has degree below \(d\), and the trace kills it by Lemma~\ref{lem:ordinary}. The remaining comparison is the oriented cup evaluation on the ordered coordinate loops. The constant-disk tests of that lemma show that all signs in \(c_d\) are independent of the chart, the spin system and the critical point. The factor \(\mathrm i^d\) is necessary with the conversion in \eqref{eq:conv}. For a concrete normalization one may divide every trace in this dimension by its value on the ordered tangent product at the positive rectangular system of Section~\ref{sec:uniform}, with the reference orientation. This value is nonzero by the calculation just given. The resulting volume is exactly the logarithmic volume up to the orientation of the basis and shift. This simultaneous rescaling is only for comparing parities. It is not used in the open--closed adjunction.

Choose the parity of each torus once so that the right side is \(c_d\mathrm i^d\Omega\). A shift changes the trace sign by graded cyclicity. Make this choice also for the generating tori, before fixing \(\alpha_G\) and \eqref{eq:kernel}.

At a critical point shared by the chart and a chosen generator, identify their Clifford algebras using the same \(T_p\Y\) and \eqref{eq:ks}. A homogeneous implementing morphism of parity \(\nu\) changes the trace under graded conjugation by \((-1)^\nu\). In fact, for a homogeneous endomorphism \(a\) cyclicity gives
\[
 \tau_{L'}\big((-1)^{\nu|a|}u a u^{-1}\big)
     =(-1)^{\nu|a|+\nu(|a|+\nu)}\tau_L(a)
     =(-1)^\nu\tau_L(a).
\]
For the coefficient shift by an odd line, graded conjugation identifies the derivative with \(\theta\otimes 1\) and the trace acquires this same minus sign. Equation~\eqref{eq:vol}, applied to a basis, forces \(\nu=0\). Composing this isomorphism with the already fixed comparison for the chosen generator gives the required even intertwiner in \eqref{eq:familycomp}. This argument uses the trace on the Floer side only. It assumes no a priori equality with a residue trace on the mirror.

\subsection{Gluing the comparisons}
Lemma~\ref{lem:lift} gives a single algebraic isomorphism on each chart
\begin{equation}\label{eq:graph}
 \Phi_{S,w}(\sG_h)\simeq\eqdag_{Z_h|_S}.
\end{equation}
For \(h=1\) pull back the diagonal identity along \(S\hookrightarrow \Y\) in its second variable. By \eqref{eq:graph} and full faithfulness, \(\K|_S\simeq\sG_1\). Precomposing the Yoneda functor with this equivalence identifies the restriction of \(\Phi\) with the localized family Floer functor defined by the tautological torus in our convention. Comparisons between charts factor through \(\K\). They give the cocycle in the homotopy category, and coherent comparisons can be obtained by choosing inverse equivalence data to this common object in the enhancement. No global choice of wall-crossing strips on every multiple overlap is used.

\paragraph{Comparison with the localized functor.}\label{sec:smith}
Here is an explicit change of conventions for the same oriented polygons and transports. Use \(\mu^r_{\mathrm S}\) for the right-insertion convention in \cite[(2.1), (2.2), (2.4) and Definition 2.10]{SLM}. There the differential is \(d_{\mathrm S}x=(-1)^{|x|}\mu^1_{\mathrm S}(x)\) and the product is \((-1)^{|b|}\mu^2_{\mathrm S}(a,b)\). On \(\CF(A,B)\) the square of \(d_{\mathrm S}\) is \(w_A-w_B\), so \((\mu^1_{\mathrm S})^2=w_B-w_A\). Thus the two raw unary operations cannot be identified unchanged at unequal labels.

For ordinary input parities \(p_j=|a_j|\in\{0,1\}\) let \(p\) be the representative in \(\{0,1\}\) of \(2-r+\sum_j p_j\bmod 2\). For the raw operations of Section~\ref{sec:coeff} and the comparison on the converted arrow spaces, respectively, use
\[
 \mu^r(a_r,\ldots,a_1)=
 \mathrm i^{\,r-2+\sum_j p_j-p}\mu_{\mathrm S}^r(a_r,\ldots,a_1),
 \qquad T(x)=\mathrm i^{-|x|}x .
\]
The exponent on a polygon is even. This reverses the sign on unary even inputs and, for binary operations, exactly on odd--odd pairs. For formal nullary operations the sign reverses, while the geometric disk number \(w\) stays fixed. The unit and even closed cap outputs use the unital normalization of Section~\ref{sec:closed}. In a nested term of total arity \(m\) the intermediate parity cancels, leaving exponent \(m-3+\sum_j p_j-p\) with \(p\) the final parity. The factor is common to all insertions. Applying \eqref{eq:conv} now gives
\[
 \begin{aligned}
  d&=-\mathrm i\,\mu_{\mathrm S}^1=T d_{\mathrm S}T^{-1},\\
  b_r(sTa_r,\ldots,sTa_1)
      &=(-1)^{\sum_j u_j}sT\mu_{\mathrm S}^r(a_r,\ldots,a_1).
 \end{aligned}
\]
In particular \(T\) intertwines the products. For a trace supported on parity \(\bar d=d\bmod2\) the transported functional \(\tau_{\mathrm S}T^{-1}\) has the common factor \(\mathrm i^{\bar d}\) on all charts.

Write \(\mathbb L\) for the tautological chart brane. Replace the representing object there by \(h_{\mathbb L}\). Evaluation of a module map out of \(h_{\mathbb L}\) at its unit commutes with postcomposition in tail length zero. By Lemma~\ref{lem:bar} this gives a natural homotopy equivalence to evaluation at \(\mathbb L\). For \(U=(\bar a_r,\ldots,\bar a_1)\) and \(x\in\CF(\mathbb L,K_0)\), the total sign exponent in \eqref{eq:yoneda} on the zero-tail word is \(D_U+1+D_U+|x|-1=|x|\) modulo two. The chart representative therefore satisfies, for \(r\ge1\),
\[
 \begin{aligned}
 \Phi^r(Ta_r,\ldots,Ta_1)(Tx)
    &=(-1)^{|x|}\mathrm i^{\,1-r}
          \mu^{r+1}(Ta_r,\ldots,Ta_1,Tx)\\
    &=T\big((-1)^{|x|}\mu_{\mathrm S}^{r+1}(a_r,\ldots,a_1,x)\big).
 \end{aligned}
\]
This is the covariant localized formula, with morphisms \emph{from} the tautological brane and square \(W-t\) on a test object of label \(t\). The dictionary compares identical geometric data after the parity choice above. Independent perturbations and choices of orientation lines require continuation and basis identifications. Reversing transport also inverts the holonomy variables. The relative equivalence over arbitrary bases is proved here. The earlier construction in \cite[Section 6.2 and Theorem 6.4]{CHL} has its own hypotheses and signs.

For a sign test, at \(u=v=c=\pm1\) the derivative in \(v\) of the differential in \eqref{eq:line}, in even--odd order, is
\[
 D'_v=\begin{pmatrix}0&c\\-1&0\end{pmatrix},\qquad
                 (D'_v)^2=-c\,\id=-\tfrac12 W''(c)\,\id .
\]
The logarithmic derivative gives the same square. In \eqref{eq:tangnorm} the unit logarithmic direction gives \(P(\chi)^2=+c\), since the tangent carries the factor \(\mathrm i\) up to sign. Reversing a real generator's sign cannot change its square. Compare the convention discussion in \cite[Warning 6.4 and Corollary 6.15]{SSM}.

\paragraph{The odd periodic families.}

For odd \(h>1\), the graph of \(\delta_h\) inside \(Z_h|_S\) is cut out by the \(f\) entries of the strictly upper blocks, say \(b_1,\ldots,b_f\). For the graph stabilization we may tensor the right side of \eqref{eq:graph} with the exterior-equation Koszul complex of \(b_1,\ldots,b_f\) with zero partners. Each multiplication by \(b_i\) is nullhomotopic on \(\eqdag_{Z_h|_S}\). To see this, the action of \(R\) on the endomorphism cohomology factors through the product of fields \(\Jac(W)\) by \eqref{eq:jac}. An idempotent belonging to a critical point outside the repeated-diagonal set acts by zero, since the support of the Koszul endomorphism complex has no point over that label by Lemma~\ref{lem:support}. On every remaining label \(b_i\) is zero. Thus each cone splits. The diagonal identity and \eqref{eq:graph} give
\[
 \Phi_{S,0}(\delta_h^*\K)\simeq \eqdag_{\Gamma_{\delta_h}}
  \simeq \eqdag_{Z_h|_S}\otimes\Lambda^\bullet\C^f
  \simeq \Phi_{S,0}(\sG_h\otimes\Lambda^\bullet\C^f).
\]
Full faithfulness proves the claimed family isomorphism. These arguments prove Theorem~\ref{th:geom} except for sharpness. The splittings of the extra exterior factors are generally noncanonical.

\section{Multiplicity at a periodic point}\label{sec:sharp}
For a single periodic label \(I\), let \(G_I\) denote the unitary generator if \(h\) is odd and the summand \((H,e_I)\) if \(h\) is even. Use \(m=d/h\) in the odd case and \(m=0\) in the even case.

\begin{prop}[Multiplicity forced by the Hessian]\label{pr:sharp}
Suppose a family of curvature \(W\) is defined in a neighbourhood of \(p_I\) and its central fibre is a sum of \(r>0\) copies of \(G_I\), allowing either parity. Then
\[
 r\ \ge\ 2^{(d-m)/2}.
\]
The kernel \(\K\) attains equality.
\end{prop}
\begin{proof}
Test the family with its constant central fibre as first argument. Differentiating the square of its Floer differential as in \eqref{eq:ks} yields a unital graded homomorphism
\[
 \Cl(T_{p_I}\Y,-q)\longrightarrow \HF^*(L_{p_I},L_{p_I}).
\]
For a summand the derivative commutes with the central projection on cohomology and restricts to its image, so the same identity holds. Equivalently take the derivative as an operator on the right regular module of the central algebra and evaluate on the unit. The source is graded simple. Hence \(2^d\le r^2 2^m\).

For odd \(h\), equality follows from Theorem~\ref{th:geom}(iv). For even \(h\), restrict the diagonal to the second point \(p_I\). The resulting point stabilization is obtained from \(\eqdag_F\) by cutting by the \(d/2\) remaining coordinates centred at \(p_I\). On the \(I\)-summand every such multiplication is nullhomotopic. On every other summand at least one is invertible. Thus the result is \((\eqdag_F,e_I)\otimes\Lambda^\bullet\C^{d/2}\). Apply full faithfulness and the diagonal identity. This proves equality and completes Theorem~\ref{th:geom}.
\end{proof}

\subsection{The scope of the result}
The family kernel uses the branes, their Floer operations and their prescribed holonomy directions. The four facts G1--G4 used in the construction are the conclusions of Proposition~\ref{pr:geometry}. Its construction still allows choices of Clifford complements, homotopy representatives and splittings. It does not provide a canonical trivialization of these choices, an embedded Lagrangian fibration with single periodic fibres, or a statement about varying the quantum parameter. The multiplicity bound rules out the most literal single-brane version at a periodic point. The proof needs no assertion that graded Morita equivalences chosen independently on the closed fibres glue.

\Needspace{14\baselineskip}
\section{Four-planes in even ambient dimension}\label{sec:four}
Four-planes in dimension \(n=2m\ge6\) illustrate two issues at a repeated eigenvalue. One brane can detect many fields, and two sets with the same sum and product can still need different labels.

\subsection{One brane for the whole zero fibre}
For unit roots,
\(E_3(I)=E_4(I)\overline{E_1(I)}\).
Thus if \(E_1(I)=0\), the root polynomial is even. The converse is immediate. Exactly the sets
\[
 I=\{u,-u,v,-v\},\qquad u^2\ne v^2
\]
occur. They are also exactly the periodic sets since every nontrivial subgroup of order dividing four contains negation. The calculation of Section~\ref{sec:quaternion} therefore gives, in agreement with \cite[Theorems 2 and 6]{LongH},
\[
 H=\G_{\mathbb H}(2,m),\qquad
 \QH_0 \xrightarrow[\ \cong\ ]{\ \CO^0_H\ } \HF^*(H,H)
   \cong\C^{\binom m2},\qquad
 D^\pi\Fuk_0(X)\simeq\Perf_{\zz}(\C)^{\oplus\binom m2}.
\]
Use the trivial local system. Let \(z=\exp(\pi i/n)\), \(u_l=z^{2l+1}\) and \(y_l=u_l^2\) for \(0\le l<m\). The \(y_l\) exhaust the roots of \(y^m=-1\). With \(T=\CO^0_H(c_2)\) and \(U=\CO^0_H(c_4)\), the primitive projector for the pair \(i<j\) is
\begin{equation}\label{eq:projector}
 \boxed{\displaystyle
   \prod_{\substack{0\le l<m\\l\ne i,j}}
        \frac{y_l^2+Ty_l+U}{(y_l-y_i)(y_l-y_j)} .}
\end{equation}
Here products are Floer products. On the field for \(a<b\), \(T=-(y_a+y_b)\) and \(U=y_a y_b\). The numerator is \((y_l-y_a)(y_l-y_b)\), giving the required indicator function.

Under the family transform, \(H\) maps to \(\eqdag_F\) for the fixed locus of the alternating column scaling, with
\[
 H^*\En(\eqdag_F)=\prod_{0\le i<j<m}\C .
\]
The two diagonal blocks on \(F\) vary independently. Formula~\eqref{eq:projector} cuts out the summand over the Fourier point with the prescribed two squared roots. The critical point carries \(2^{4(m-2)}\) copies, counting both parities, of the corresponding brane summand in the universal kernel.

\subsection{A choice of charts for all nonzero values}
The remaining \(\binom{2m}{4}-\binom{m}{2}\) sets are aperiodic, so Theorem~\ref{thm:seed} and the Fourier test apply. At \(n=6\) mutate slot 3 of \eqref{eq:grid}, replacing the minor \(0134\) by \(0245\). In complementary two-column notation this replaces \(25\) by \(13\), giving the three diagonals \(13,35,15\). By geometric summation the annihilator of the Fourier four-plane is spanned by the Fourier rows of the inverses of the two omitted roots. Their ratio has order 3 or 6 at a nonzero value. Each selected two-column gap is \(1,2,4\) or \(5\), so all its minors are nonzero. The midpoint of a chord of the unit circle determines the chord if the midpoint is nonzero. Thus the twelve nonzero fields have distinct eigenvalues and this one chart covers them all.

For \(n\ge8\) we can keep a degree-two label visible in every chart used. In the normalized rectangle notation
\[
 A_{11}=E_1,\qquad A_{12}=E_1^2-E_2,\qquad A_{21}=E_2,\qquad A_{41}=E_4 .
\]
Since \(E_1\ne0\), either \(A_{12}\ne0\) or \(A_{21}\ne0\). We can keep \(A_{11}\), the chosen nonzero degree-two variable and the frozen \(A_{41}\) throughout.

Indeed take the first letter \(r=n-4\) of the gallery and then the letter \(r-1\) if \(A_{12}\ne0\). Otherwise commute the letter \(r+1\) forward past \(r-1,\ldots,1\) into second position. Distant letters commute as matrices, so the chamber labels stay the same. The first two chamber minors are nonzero in the chosen order. Thus the first two left deletions are defined, since their extra factors are invertible monomials in the preceding nonzero minors.

Both shortened galleries are free. In the original row order the final four-plane has the Vandermonde rows \(v_s=(u^s)_{u\in I}\), up to reversing the order and a change of basis. Each normalization by \(L_0^{-1}\) changes one row by an adjacent row. The two changed positions are adjacent and each changed row is a nonzero combination of at most three consecutive original rows, hence is nonzero. A cyclic run of at least \(n-2\ge6\) untouched rows remains. A diagonal stabilizer must make all the rows left eigenvectors of one linear map of the four-dimensional column space. On the untouched run use
\[
 v_{s+4}=E_1v_{s+3}-E_2v_{s+2}+E_3v_{s+1}-E_4v_s,\qquad v_{s+n}=-v_s .
\]
Four consecutive rows are independent. Since \(E_1E_3E_4\ne0\), two consecutive applications of the recurrence force all six eigenvalues to agree. The map is scalar and all remaining rows are nonzero, proving freeness. The reduction in Section~\ref{sec:cover} now finishes without mutating either deleted slot.

\subsection{An independent test for retained labels}\label{sec:retained}
In these charts the individual labels can also be recovered without the overlap comparison of Lemma~\ref{lem:overlap}. We use the signed potential from the first part of Section~\ref{sec:uniform}, the small-radius torus, and the incidence description of \(\CO^0\) on a single torus.

Take \(\mu=(2),(4)\) or \((1,1)\) and put \(j=|\mu|\). For a row take \(Z_\mu=Z_j\). For \((1,1)\) take the locus where projection to the last \(r-1\) coordinates has rank \(<r-1\). It has class \(c_1(Q)^2-c_2(Q)\) by the degeneracy locus formula, and lies in the two cyclic divisors whose column sets contain those \(r-1\) positions. In all three cases the rectangular valuation entry indexed by \(\mu\) of \(P_\lambda/P_{\max}\) is zero or one. For a row it is \(1_{\lambda_1<j}\), and for the column it is \(1_{\lambda_2=0}\) by \cite[Proposition 14.4]{RW}. In the latter case the south steps include the last \(r-1\) positions. Every section of entry one thus vanishes on \(Z_\mu\), and precisely \(j\) cyclic sections have that entry.

For any Pl\"ucker section \(g\) of degree \(l\), take the rectangular lexicographic valuation with coordinate \(\mu\) first. If the \(\mu\) entry of \(\operatorname{val}(g/P_{\max}^l)\) is \(q\), then \(g\) vanishes to order at least \(q\) along the smooth part of \(Z_\mu\). In fact integer decomposition for the rectangle polytope and the valuation basis theorem \cite[Lemmas 16.4 and 16.16]{RW} give a basis of products of \(l\) Pl\"ucker sections with distinct leading exponents, one for each lattice point. The products are pointed, so the least leading exponent in any expansion cannot cancel. Every product occurring in \(g\) has at least \(q\) vanishing factors.

Suppose a mutation sequence avoids slot \(\mu\). In the final chart take a pointed section \(f_m=g/\sigma^b\) of \eqref{eq:point}, where \(l=nb\). The tropical mutations leave the \(\mu\) entry unchanged. Thus \(g\) vanishes along \(Z_\mu\) to order at least \(m_\mu+bj\). For an integrable disk of minimal incidence order \(j\) the mark is a smooth point of \(Z_\mu\) by the simple zeros of the cyclic minors. On its boundary the leading term of \(f_m\) dominates at small radii. Applying the argument principle to \(f_m\), with \(\nu\) the boundary winding, gives
\[
                       \langle m,\nu\rangle \ \ge\ m_\mu+bj-bj=m_\mu .
\]
One sufficiently large \(b\) allows \(m\) to run over both signs of every coordinate vector. Taking the radii small for this finite list forces \(\nu=e_\mu\). The exclusion persists under small generic perturbation by the compactness argument of Section~\ref{sec:uniform}.

The incidence polynomial is consequently a constant times \(A_\mu\). The consecutive roots nearest 1 have positive normalized minors by the sine product for the Vandermonde determinants. They lie in every seed by positivity of exchange. Their simple eigenvalue calibrates the constant to \(+1\) as before. This recovers \(c_4\) directly and \(c_2\) either directly or by subtracting the column value from \(E_1^2\). The curvature gives \(E_1\), and \(E_3=E_4\overline{E_1}\) gives the final label.

For instance at \(n=18\), index the roots by \(u_l=z^{2l+1}\) for \(0\le l<18\). The sets with index lists \((0,1,5,14)\) and \((3,4,15,16)\) both have \(E_1=z+z^3\) and \(E_4=z^8\). Their respective \(E_2\)'s are \(2z^4\) and \(z^2+z^4+z^6\). Thus the additional Chern value distinguishes fields even with the sum and product fixed. 

\begin{center}
\begin{tikzpicture}[scale=1.12, every node/.style={font=\small}]
\foreach \offset/\col/\indices/\val in
 {0/teal/{0,1,5,14}/{2z^4},5.9/ink/{3,4,15,16}/{z^2+z^4+z^6}}{
 \begin{scope}[shift={(\offset,0)}]
 \draw[ink!30] (0,0) circle(1.47);
 \foreach \j in {0,...,17}{
   \fill[ink!25] ({10+20*\j}:1.47) circle(1.35pt);
 }
 \foreach \j in \indices{
   \draw[\col,thin] (0,0)--({10+20*\j}:1.47);
   \fill[\col] ({10+20*\j}:1.47) circle(2.2pt);
   \node[text=\col] at ({10+20*\j}:1.77) {\(\scriptstyle \j\)};
 }
 \draw[ochre,very thick,->] (0,0)--(20:.724);
 \node at (0,-2.18) {\(E_2=\val\)};
 \end{scope}
}
\end{tikzpicture}

{\small The marked radii are the selected roots, labelled by their exponents \(l\).\\
The short arrow points to the same centroid \(E_1/4\) in both diagrams.}
\end{center}

The script \texttt{rankfour.py} implements the chart choice and tests this collision.

\Needspace{13\baselineskip}
\section{A single torus for all characters of \texorpdfstring{\(\G(5,16)\)}{Gr(5,16)}}\label{sec:chart}
Here \(\gcd(5,16)=1\). The general theorem therefore gives tori at every value. We strengthen the statement by constructing one torus for the entire spectrum.

\begin{theorem}\label{thm:main}
There is an embedded monotone spin torus \(L\subset \G(5,16)\) and a collection of local systems \(\rho_I\) on it, one for each five-element subset \(I\) of the sixteenth roots of unity, with
\[
 m_0(L,\rho_I)=16\sum_{u\in I}u .
\]
For every \(\lambda\), the systems with this value \(\lambda\) detect all primitive factors of \(\QH^*_\lambda\) by \(\CO^0\), and split-generate \(D^\pi\Fuk_\lambda\). If \(N_\lambda\) is their number, then
\[
 D^\pi\Fuk_\lambda(\G(5,16))\simeq
 \Perf_{\zz}(\Cl_{55})^{\oplus N_\lambda}.
\]
In particular \(N_{16}=21\).
\end{theorem}

The proof of coverage in this section uses the mirror calculation in Section~\ref{sec:input}, the common chart, Lemma~\ref{lem:limit} and the isolated-critical-point results of Smith \cite{Smith}. For the particular closed--open label of each system we then use Theorem~\ref{thm:seed}. Equation~\eqref{eq:i26} gives the exceptional system by twelve minus signs, and \eqref{eq:shortco} distinguishes the 21 systems by \(c_2\) and \(c_5\).

\subsection{Why plabic charts miss the exceptional point}\label{sec:obstruction}
Write \(\zeta=\exp(2\pi i/16)\) and \(I_{ab}=\{1,\pm\zeta^a,\pm\zeta^b\}\) for \(1\le a<b\le7\). In \(I_{26}\) the last four roots solve \(z^4=-1\). Changing basis in their four rows, column \(s\) of the Fourier matrix has the form
\[
                 e_0+(-1)^{\lfloor s/4\rfloor}e_{1+(s\bmod 4)} .
\]
A five-subset gives a nonzero minor exactly when it uses all four classes modulo 4 and five distinct classes modulo 8. Indeed, one class modulo 4 must repeat and the two columns in that class must use opposite signs. This gives \(4\cdot4\cdot4^3=1024\) nonzero minors.

Two labels are weakly separated when the cyclic word of their symmetric difference, coloured by membership in either label, has at most two colour changes. Plabic seeds correspond to maximal weakly separated collections of size \(5\cdot11+1=56\) \cite[Theorems 1.6 and 3.3]{OPS}. The maximum restricted to the nonzero labels above is \(54\). We give a finite certificate for this last assertion independently of the later chart calculations.

Include all sixteen cyclic intervals, compatible with every label. Encode a label \(B\) by \(\sum_{s\in B}2^s\). A family attaining 54 is obtained by adjoining these 38 labels in hexadecimal notation.
\begin{center}\small\ttfamily
1249 F400 BC00 A007 1E80 1780 01E8 003D 002F 9E00\\
1E40 13C0 0079 004F B600 B401 16C0 006D 8047 11E0\\
006B 804B B440 12E0 00E9 A043 10E8 B041 9640 12C8\\
B240 A049 1648 1268 1069 B048 104B 9248
\end{center}

For the upper bound join the 1008 noninterval labels by weak separation. They form 35 orbits under the dihedral action. Sort by decreasing degree, then decreasing least mask of the orbit, then decreasing mask. A clique with 39 members would contain, after symmetry, the least mask \(v\) of its last orbit and 38 earlier neighbours of \(v\). For each of the 35 choices apply the following recursion to these earlier neighbours with \(q=38\).
\begin{enumerate}
\item To test for a \(q\)-clique in \(S\), for \(q=1\) return whether \(S\ne\varnothing\). Otherwise greedily colour \(S\). Form one independent class at a time by repeatedly taking the earliest available vertex and excluding its neighbours from the current class.
\item While at least \(q\) classes remain, take the last class. For each of its vertices \(w\) in order, remove \(w\) from \(S\) and recurse on \(S\cap N(w)\) with \(q-1\) if this set has size at least \(q-1\). Return success if any call succeeds. Discard the emptied class.
\item Return failure. This is valid since a clique uses at most one vertex per class, and every clique using a removed vertex was tested when its first such vertex was removed.
\end{enumerate}
There are \(2\,152\,796\) calls including the roots and no success. The companion script \texttt{separation.py} checks both bounds. This obstruction concerns the Pl\"ucker atlas. The point has trivial stabilizer, so Section~\ref{sec:cover} predicts a chart in the full mutation class.

\subsection{A common seed with three quadratic variables}
Take the homogeneous rectangular seed \eqref{eq:grid}, with \(k=5\), \(r=11\) and slots \(11(i-1)+j\).

Mutate in the following order, reading rows from left to right.
\[
\begin{array}{rrrrrrrrrrrrr}
34&35&5&16&8&20&32&17&1&13&2&29&41\\
19&31&25&37&36&4&5&15&23&12&24&1&23\\
6&7&27&18&8&6&4&30&29&28&40&17&5\\
19&28&18&16&39&30&38&15&26&27&38&15&25
\end{array}
\]
All 52 steps are short Pl\"ucker relations. This is checked by verifying the four sides and the old diagonal of each quadrilateral after removing their common three indices. Finally mutate at
\[
                 \boxed{21,\quad 16,\quad 5}.
\]
Writing \(A_s\) for the slot variable just before these last three steps, their replacements are
\begin{align*}
 A'_{21}A_{21} &= A_8A_9A_{22}+A_7A_{10}A_{33},\\
 A'_{16}A_{16} &= A_4 A_5 A_{15}+A_6 A_{26} A_{39},\\
 A'_5 A_5 &= A'_{16} A_{17}+A_6 A_{26} A_{40}.
\end{align*}
All three new variables have Pl\"ucker degree two. The exchange relations are polynomial identities on the affine cone. Division by a vanishing minor at a critical point would give an invalid evaluation.

There is also a division-free formula for all the new functions. If \(C\) is a pair of columns and \(a<b<c<d<e<f\) are six other columns, put \([xyz]=\Delta_{C\cup\{x,y,z\}}\) and
\[
              P_C(a,b,c,d,e,f)=[abd][cef]-[abc][def].
\]
In the three slots the new functions are respectively
\[
\begin{array}{c|c|c}
\text{slot}& C &(a,b,c,d,e,f)\\ \hline
21 &(0,1)&(2,3,7,13,14,15)\\
16 &(7,13)&(0,1,4,6,8,10)\\
5  &(7,13)&(0,1,4,6,10,11)
\end{array}
\]
For a direct verification, substitute these quadratics in the three exchange identities. Quotient by the span of the two common columns. All products have the same column multidegree, so signs from putting the common columns first cancel. On the dense set where those columns are independent the verification is now an identity of products of three \(3\times3\) minors, hence suffices everywhere. Expanding by the six permutations in each minor verifies all three identities, as done in \texttt{holonomies.py}. This also verifies the degrees without invoking the cluster algebra theorem.

\subsection{A direct formula for the 21 local systems}\label{sec:recurrence}
The following table lets one recover every holonomy without evaluating the intermediate seeds. Read slots \(1,\ldots,55\) from left to right in successive rows. A string of five hexadecimal digits denotes the five \emph{column indices} of a minor. The symbols \(Q_s\) denote the quadratics just specified for slots \(s=5,16,21\).
\begin{center}
\setlength{\tabcolsep}{3.2pt}
\renewcommand{\arraystretch}{1.2}\small\ttfamily
\begin{tabular}{@{}*{11}{c}@{}}
\toprule
12347 &01247 &01237 &0167D &\(\color{teal}Q_5\)&017AD &0127D &017DE &0123D &0123E &0123F\\
12346 &01467 &01267 &467AD &\(\color{teal}Q_{16}\)&07ABD &07ADE &07BDE &01BDE &\(\color{teal}Q_{21}\)&012EF\\
13467 &12467 &1467D &0467D &4678D &789AD &89ABD &7ABCD &0ABDE &0BDEF &01DEF\\
13456 &14567 &14678 &46789 &6789D &678AD &78ABD &8ABCD &0ABCD &0BCDE &0CDEF\\
12345 &23456 &34567 &45678 &56789 &6789A &789AB &89ABC &9ABCD &ABCDE &BCDEF\\
\bottomrule
\end{tabular}
\end{center}
For \(I_{ab}\) put \(s=\zeta^{2a}+\zeta^{2b}\), \(p=\zeta^{2a+2b}\). Start with the five standard basis columns \(v_0,\ldots,v_4\) of \(\C^5\). Compute just eleven more by
\begin{equation}\label{eq:recurrence}
    v_l=v_{l-1}+s(v_{l-2}-v_{l-3})-p(v_{l-4}-v_{l-5}),
       \qquad 5\le l\le15 .
\end{equation}
In each minor in the table, including those used in the quadratics, take the determinant of the indicated \(v_l\)'s in increasing order. The resulting 55 numbers are the holonomies on the positive primal coordinate circles, in the spin of Lemma~\ref{lem:limit}.

Indeed \(v_l\) is the coefficient vector of \(t^l\) modulo
\((t-1)(t^4-st^2+p)\), the monic polynomial with roots \(I_{ab}\). Evaluation at these roots multiplies every column by the same Vandermonde matrix. Its determinant is the slot-zero minor, so using the \(v_l\)'s has already normalized each minor. This prescription works even if a factor in one of the two products in a quadratic vanishes.

\subsection{Nonvanishing certificate}
Use the homomorphism \(\Z[\zeta]\to\mathbb F_{65537}\) taking \(\zeta\) to 4, valid since \(4^8=-1\) in this field. A cyclic translation of the exponents of the members of \(I\) rescales columns of \(V_I\), up to row permutation. Every variable is homogeneous for column rescalings. Translation acts freely on the five-element subsets since an orbit size of a nontrivial subgroup would divide 5 and 16. There are \(4368/16=273\) representatives.

For each representative, check the 53 retained minors and evaluate the three new functions. For nine representatives at least one denominator vanishes in the finite field. Use the pencil
\[
                V_I(t)_{a\ell}= (V_I)_{a\ell}+t\,3^{16a+\ell},
                \qquad 0\le a<5 .
\]
The increment has rank one, so every maximal minor is affine in \(t\). By the Grassmannian cluster algebra theorem \cite[Theorem 3]{Scott}, the new variables are homogeneous quadratic polynomials in maximal minors over \(\C\). Their restrictions to the pencil have degree at most two. Take three integers from \(1,\ldots,6\) at which all the denominators are units modulo the chosen prime, and interpolate at 0. This is legitimate even without an integral presentation of the quadratic polynomials. The exchange formulas at the three samples give elements of the localization of \(\Z[\zeta]\) at the prime, and the interpolation denominators are units there. Reduction of the interpolated value therefore computes the reduction of the characteristic-zero value.

The check finds no zero among the final coordinates. For a shorter independent test, take all \(\binom{16}5\) ordered increasing exponent lists and form the matrix \( (4^{u l})_{u\in I_{\rm exp},\,0\le l<16}\) over \(\mathbb F_{65537}\), where \(I_{\rm exp}\) is the current list. Divide every minor by that of columns \(01234\) and use the table and quadratic formulas. Multiplying the normalized values over all lists gives
\[
\begin{array}{c|rrrr}
\text{group}&\text{all retained minors together}&Q_{21}&Q_{16}&Q_5\\ \hline
\text{product}&3756&27396&23551&63497
\end{array}
\]
Since the field has no zero divisors, these four nonzero products certify simultaneous nonvanishing. For instance the three new unnormalized residues at \(I_{26}\), in the stated order with rows \(0,2,6,10,14\), are \(64513,1024,64513\). This proves common chart membership. Define \(\rho_I\) by evaluating the final variables on \(V_I\), dividing a degree-\(d\) variable by \(A_0^d\), and omitting slot 0. The circle basis of \(H_1(L)\) is the one dual to the normalized mirror coordinates, transported as in Section~\ref{sec:geometry}.

The certificate \texttt{holonomies.py} uses the division-free quadratics to do the calculation over \(\Q[z]/(z^8+1)\), \(z=\zeta\). It checks all normalized holonomies for nonvanishing and the 220-term potential below for the required value and vanishing logarithmic gradient at all 273 representatives. It also checks that the logarithmic Hessians are nonsingular modulo \(65537\). These extra checks are independent of the interpolation. In \texttt{seed.csv}, each slot is given by one minor \(P\) or by the four minors in \(PQ-RS\), before division by the appropriate power of \(A_0\). The files \texttt{holonomies.csv} and \texttt{potential.csv} give the 21 rows of holonomies for the value 16 and the 220 rows of exponents, in order of slots \(1,\ldots,55\). For example
\begin{equation}\label{eq:i26}
 \rho_{I_{26}}(\gamma_s)=
 \begin{cases}
 -1&s\in\{5,7,15,18,19,20,21,23,24,27,31,40\},\\
  1&\text{otherwise},
 \end{cases}
\end{equation}
where \(\gamma_s\) is the circle of the primal toric orbit dual to the normalized mirror chart as in Section~\ref{sec:geometry}.
\subsection{Newton polytope certificate}

Start from \eqref{eq:gridW} and use the indicated 55 mutations.

For each exchange, substitute the exchange binomial divided by the new variable. Here are explicit arithmetic instructions for negative powers. Group the terms by exponent \(q\) of the exchanged slot. Negate this exponent and multiply the coefficient polynomial by \((A^\alpha+A^\beta)^q\), where \(\alpha>\beta\) lexicographically are the two exponent vectors of the exchange numerator. For \(q<0\) repeat the following division \(-q\) times. At the largest remaining exponent \(v\) with coefficient \(c\), record \(cA^{v-\alpha}\) in the quotient and subtract \(c(A^v+A^{v-\alpha+\beta})\) from the dividend. At every step the second term is available with coefficient at least \(c\), and the dividend empties. The exchange matrix is mutated after each substitution. The final expansion has 220 distinct monomials with coefficient \(+1\).

Keep the exponent of slot 0 during this calculation. Homogeneity places the exponents in the lattice \(\sum_s d_s v_s=0\), where \(d_s\) is the Pl\"ucker degree of the final variable. Projection away from slot 0 is a lattice isomorphism since \(d_0=1\). Denote the set of exponents by \(E\) and \(P=\conv(E)\). Then
\begin{equation}\label{eq:lattice}
       \operatorname{Vert}(P)=E,\qquad P\cap\Z^{55}=E\sqcup\{0\}.
\end{equation}
Here is the verification, including why no lattice enumeration in dimension 55 is needed. Map exponents to column weights, computed by adding the weights of either exchange product and subtracting the old weight. The 16 groups of terms of weights \(e_j-e_{j-1}\), starting at \(j=0\), have sizes
\[
  1,\ 11,\ 15,\ 5,\ 5,\ 21,\ 1,\ 3,\ 65,\ 7,\ 3,\ 7,\ 9,\ 1,\ 57,\ 9.
\]

If a convex combination projects to a lattice vector, its total coefficients \(t_j\) on the groups have integral consecutive differences. Since they are nonnegative and sum to 1, either one equals 1 or they all equal \(1/16\). Within each group one can recursively split the remaining terms along a coordinate of width one until every part is a singleton. A lattice point must belong to one of the two extreme faces at every split. This proves both extremality and exhaustion in each group. In the equal-weight case all coordinates lie in \([-1,1]\). For every coordinate and each sign there is a group with no term taking that sign as its coordinate. Hence neither endpoint can occur and an integral point must be zero. The origin is interior, as also follows from the bounded polar of Section~\ref{sec:geometry}.

By the Grassmannian polarization calculation in Section~\ref{sec:geometry}, \(P\) is the polar of \(\Delta_s\). By \eqref{eq:lattice} every vertex is primitive and the only additional lattice point is zero. The character lattice on the mirror torus is the one-parameter lattice on the central toric orbit, with basis given by the 55 normalized slots. Use the image of \(T_t\) under a polarization-preserving identification of a small smooth fibre with the Grassmannian, followed by Moser transport of its K\"ahler form to the standard form. The two forms lie in the same K\"ahler class, so their convex interpolation works. With this \(L\) and these coordinates the lemma proves the signed identity
\[
                               W_L=W_s.
\]
In particular the construction makes no small-resolution assumption.

\subsection{Coverage and split-generation}\label{sec:cat}
For a monotone torus in a compact monotone manifold, Jack Smith's Theorem A and Theorem C \cite{Smith} give a surjective length-zero closed--open map to the product of local Jacobian algebras at the isolated critical points of its potential. Specialization at a Morse point is the scalar action on the Floer unit. The image of \(c_1(TX)\) is the potential. The corresponding local systems split-generate the respective factors. In the Morse case each local category is the perfect category of the complex Clifford algebra of the Hessian, by the formal Morse lemma and the matrix factorization description. One can also use the Clifford calculation and intrinsic formality in \cite{She}.

Here the map is
\[
 \QH^*(\G(5,16))\longrightarrow
          \prod_{I}\C,\qquad
 \CO^0_{(L,\rho_I)}(\alpha)=\chi_I(\alpha)\,1_{(L,\rho_I)} ,
\]
where its \(I\)-th coordinate is \(\chi_I\). Both sides have dimension 4368. Surjectivity therefore gives an isomorphism. In particular, on every value fibre this is a permutation of primitive factors. There is no inference from equality of critical values to equality of closed--open characters. This proves coverage without needing to know the permutation.

To spell out generation, the orthogonal primitive factors of quantum cohomology act by natural endomorphisms of the identity with sum the identity. Their evaluations on any object are mutually orthogonal idempotents and split in the split closure. Because \(\CO^0(c_1(TX))\) is the curvature times the unit, only the projectors over that curvature can contribute. Thus the whole split-closed category at a value is the sum of the corresponding factor categories, as in \cite[Remark 1.5]{Smith}. Theorem C there supplies one split-generator and the indicated Clifford model in each. The hypotheses about orientations, spin and images of fundamental groups in \cite[Remark 1.8]{Smith} hold here, since the Grassmannian is simply connected and our tori are framed.

For completeness, if \(a_j\in\{0,1\}\) indicates membership of \(\zeta^j\), the equation for the value 16 is
\[
 \sum_{j=0}^7 (a_j-a_{j+8})\zeta^j=1.
\]
Since \(\Phi_{16}=T^8+1\), we get \(a_0=1,\ a_8=0\), with the other entries in equal opposite pairs. Thus exactly two of seven pairs are selected. Taking the 21 local systems of Section~\ref{sec:chart} for \(I_{ab}\) gives the required branes, all with \(m_0=16\). In particular,
\[
 \boxed{\displaystyle
 D^\pi\Fuk_{16}(\G(5,16))\simeq
 \Perf_{\zz}(\Cl_{55})^{\oplus21}.}
\]
This proves Theorem~\ref{thm:main}. The corresponding description of the split-completed category of singularities of the mirror fibre follows as in Section~\ref{sec:assembly}.

\begin{cor}\label{cor:labels}
For the torus of Theorem~\ref{thm:main} with the spin and coordinates used there, the closed--open character of \(\rho_I\) is exactly the character indexed by \(I\).
\end{cor}
\begin{proof}
Choose the explicit one-parameter degeneration of Section~\ref{sec:uniform} when applying Lemma~\ref{lem:limit}. The small-coordinate torus is identified with the transported torus with the same winding marking. Both framings are transported from the same tori and give the same signed polynomial. A change of spin preserving that polynomial is trivial because the 220 normalized exponents span \((\Z/2)^{55}\), checked by binary elimination in \texttt{verify.py}. Thus Theorem~\ref{thm:seed} applies with exactly the stated local systems.
\end{proof}

\subsection{The 21 closed--open characters explicitly}
Write \(A_s\) for the final normalized slot coordinates in the common chart, and \(c_j=c_j(S^*)\) on the given \(\G(5,16)\). Starting with the single row at slot \(11(j-1)+1\), the same Laurent substitutions as in Section~\ref{sec:chart} give \(21,4,4,11,1\) terms for \(F_1,\ldots,F_5\) respectively, all with coefficient one. In particular
\begin{equation}\label{eq:shortco}
 F_2=\frac{A_{24} A_{45}}{A_1 A_{12}}
     +\frac{A_2 A_{45}}{A_1}+\frac{A_{35}}{A_{23}}
     +\frac{A_{24} A_{34}}{A_{12} A_{23}},
 \qquad F_5=A_{45}.
\end{equation}
Put \(s=\zeta^{2a}+\zeta^{2b}\), \(p=\zeta^{2a+2b}\). At the system for \(I_{ab}\),
\[
         (F_1,F_2,F_3,F_4,F_5)=(1,-s,-s,p,p)
\]
by expanding \((1+t)(1-\zeta^{2a}t^2)(1-\zeta^{2b}t^2)\). Already \(F_2,F_5\) distinguish the 21 characters. The roots of \(x^2+F_2x+F_5\) are \(\zeta^{2a},\zeta^{2b}\). For the exceptional system~\eqref{eq:i26} the five values are \((1,0,0,1,1)\). This also gives a low-degree description of the factors used in each projector. Put \(y_l=\zeta^{2l}\), and let \(1_{(16)}\) be the unit of the entire curvature-16 summand, viewed in the quantum ring. Then
\[
     e_{ab}=1_{(16)}
        \prod_{\substack{1\le l\le7\\l\ne a,b}}
        \frac{y_l^2+c_2 y_l+c_5}{(y_l-y_a)(y_l-y_b)} .
\]
As in \eqref{eq:projector}, evaluation gives the indicator function of the chosen pair on this summand. Thus, as an equality in the Floer algebra,
\[
                \CO^0_{(L,\rho_{I_{ab}})}(e_{a'b'})
                         =\delta_{aa'}\delta_{bb'}\,1 .
\]
The file \texttt{incidence.csv} lists the 41 exponent rows. The script \texttt{check\_tables.py} checks \eqref{eq:recurrence}, the two short formulas and the five values over the cyclotomic field for all 21 systems. It also evaluates the seed table directly at all 4368 points over the residue field, obtaining 4368 distinct tuples and checking the potential, its logarithmic gradient and the five Chern polynomials on each.

For \(\G(5,16)\) one has \(d=55\) and every label is aperiodic. In this common chart the transform restricts to the Floer functor for that single torus. At curvature \(16\) it takes the \(21\) specified systems to the \(21\) point stabilizations. The test into \(C_{ij}\) for \(i\ne j\) in Section~\ref{sec:diag} is zero even here. The exceptional point \(I_{26}\) requires no distinguished rule for morphisms.

\Needspace{21\baselineskip}
\section{Examples with unitary factors}\label{sec:periodexamples}

\needspace{16\baselineskip}
\subsection{The first unitary example}
For \(\G(3,6)\) consider \(h=3,\ a=c=1\). The scalar plane is \([1\mid z]\) and the correspondence takes the particularly simple form
\[
 \left[\,\mathbf 1_3\ \middle|\ 
 \begin{matrix}
 z&b&c'\\0&z&f'\\0&0&z
 \end{matrix}\right],\qquad z\in\C^\times,\quad b,c',f'\in\C .
\]
Its cyclic minors are invertible for all \(b,c',f'\) and \(W=0\). For a direct calculation use
\[
 M=\begin{pmatrix}a&b&c'\\p&e&f'\\r&s&t\end{pmatrix},\qquad
 W=r+\frac b a+\frac{af'-pc'}{ae-pb}
       +\frac{ps-er}{\det M}+\frac{c's-bt}{et-sf'}-\frac{f'}t .
\]
On the triangular family the four potentially nonzero terms cancel in pairs. The scalar potential is \(z+z^{-1}\). Only \(z=\pm1\) give nonzero fibres in the factorization category, one at each Fourier plane with \(x^3=z\). At \(M=z\,\mathbf 1_3\), \(z=\pm1\), put \(a=z+A,\ e=z+E,\ t=z+T\). The quadratic part of the displayed function is
\[
 q=z r(A+T)+b(E-A)+f'(T-E)+c'(s-p)+zps .
\]
Orthogonality to the \(b,c',f'\) directions imposes \(A=E=T,\ s=p\). Dividing by these three upper directions leaves
\[
 q_{\rm res}=2zAr+zp^2 .
\]
One sees the moving diagonal as an isotropic line, the variable \(r\) as its partner, and a single middle generator. This is exactly the degree pattern \(1,5,3\) of the three \(U(3)\) primitives. The sign of the Clifford form on endomorphisms is minus the displayed form by \eqref{eq:res}.

A fibre of this triangular family is cut out by six equations, so its factorization has total rank \(2^6\), compared with rank \(2^9\) for the point model. Its endomorphism cohomology has dimension \(2^3\). The universal family on the diagonal section restricts to eight shifted copies in total of the \(U(3)\) brane with varying determinant system.

\subsection{A single regular polygon}
There is a direct homogeneous construction for all sets consisting of a single regular \(k\)-gon. See \cite[Theorem 2]{LongG} for detection by this orbit. We give a proof by equivariance of the first Oh differential.

Suppose \(n=mk\), \(k>1\). In \(\C^{mk}=\bigoplus_{i=1}^m\C^k\) take the planes
\[
       \{(g_1 v,\ldots,g_m v):v\in\C^k\},\qquad g_i\in U(k).
\]
Their space \(B=U(k)^m/U(k)_{\rm diag}\cong U(k)^{m-1}\) is an embedded orbit, oriented and parallelizable. Its block moment map is central, with blocks \(m^{-1}\mathrm{id}\), so it is isotropic. Dimension gives Lagrangianity.

Let \(p_i\) denote the minor on block \(i\). The section \((p_1\cdots p_m)^k\) of the anticanonical line, with the constant determinant factor of \(\C^{mk}\) included, is invariant under \(U(k)^m\). Indeed \(K^{-1}=(\det S^*)^{mk}\otimes(\det\C^{mk})^k\), so the characters cancel. Its phase relative to the oriented orbit frame is constant, by transitivity and connectedness of the acting group. Its norm is maximal there for the invariant metric. To see this, write an orthonormal frame in blocks \(A_i\) and apply concavity of \(\log\det\) to \(\sum A_i^* A_i=1\). The primitive from this section vanishes on \(B\). The area and Maslov formulas give
\[
       \omega(\beta)=\mu(\beta)/2=k\sum_i \beta\cdot\{p_i=0\}.
\]
Individual intersections of relative classes are integral. Varying one diagonal entry of one block over the unit disk, keeping all other blocks equal to the identity, realizes total intersection one. Thus the minimal Maslov number is \(2k\) and \(m_0=0\).

Fix a spin structure. The cyclic block permutation acts on rank-one systems by its usual pullback combined with a possible sign character from the spin change. We give some detail about this convention. Changing spin by \(\eta\in H^1(B;\Z/2)\) multiplies each disk contribution by \((-1)^{\eta(\partial\beta)}\), which can be absorbed in the holonomy. If the permutation reverses orientation, use the opposite orientation and the corresponding reflected framing to compare spin structures. For the one-input cohomological disk operator the simultaneous reversal of the moduli orientation and of the evaluation target cancels. Equivalently, orient the two-mark evaluation correspondence relative to its output. The only residual change is the spin character. See also \cite[Lemmas 2.2.3--2.2.4 and Section 4]{Sym}. Thus in the fixed spin convention the first Oh differential is equivariant for this translated action.

The lattice of windings is \(\Z^m/\Z(1,\ldots,1)\). On its complex character torus the action has exactly \(m\) fixed points, since \(1-\mathrm{cyc}\) has determinant \(m\) on the lattice, and its associated isogeny is surjective with kernel of size \(m\). This also specifies the systems for an arbitrary initial choice of spin. At each fixed point the first Oh differential is an equivariant derivation of degree \(1-2k\). The cohomology algebra is exterior on \(m-1\) generators in each degree \(1,3,\ldots,2k-1\). The indecomposables of each degree carry the reduced permutation representation. Indeed use the ratios \(g_i g_m^{-1}\) and primitive generators on \(U(k)\), for which multiplication adds primitive classes and inversion negates them. Only the generators of degree \(2k-1\) can have nonzero differential. Their images would define an invariant linear functional on the reduced permutation representation, which is impossible. Higher differentials vanish on generators by degree and hence everywhere. Each fixed system is therefore wide.

For two different systems the first page of the mutual spectral sequence vanishes. The ratio system has nontrivial monodromy on some determinant circle, and \(U(k)\) is diffeomorphic to \(S^1\times SU(k)\) with the first projection given by determinant. Thus the \(m\) objects have pairwise disjoint nonempty supports. The tautological bundle is trivial on \(B\) by projection to the last block. For \(i<k\) there is no quantum correction to the degree-\(2i\) restriction, so \(\CO^0(c_i(S^*))=0\). The root polynomial must have the form \(t^k-c\). Exactly \(m\) such sets occur, the cosets of \(\mu_k\) in the root torsor. Counting now proves coverage and Lemma~\ref{lem:cat} gives the corresponding Clifford factors.

\subsection{An order-three stabilizer in \texorpdfstring{\(\G(6,15)\)}{Gr(6,15)}}
Consider \(\G(6,15)\), with \(h=3\). Each periodic root set is the full cube-root preimage of a pair \(J=\{x,y\}\) of distinct roots of \(z^5=-1\). There are ten. The scalar problem uses \(a=2,c=3,b=5\) and the rectangle gallery
\[
                      (3,2,1,4,3,2).
\]
Every minor is nonzero on \(V_J\), since \(x/y\) has order five. Delete the first letter twice. The terminal word is \((1,4,3,2)\). In the matrix construction take four unitary matrices for that word, insert the second deleted parameter at a sufficiently small radius and the first at a still smaller radius, using the inverse upper triangular elimination at each insertion. This gives one \(U(3)^6\) for all ten systems.

For explicit holonomies, list the six normalized mirror rectangles in order of \((i,j)\), \(j\) varying faster, as
\[
         (A,B,C,D,E,F)
         =\big(x+y,\ x^2+xy+y^2,\ (xy)^{-1},\ xy,\ (xy)^2,\ (xy)^3\big).
\]
Let \(s_1,s_2\) be the deleted coordinates in order, and \(s_3,\ldots,s_6\) the terminal ones. The prefix-sum rule of Section~\ref{sec:operations} gives the chamber variables on the input chart as
\[
    (p,q,r,l,m,f)=(s_1,s_1s_2,s_1s_2s_3,s_1s_4,s_1s_2s_5,s_1s_2s_6).
\]
After signed annihilator and twist, the scalar network coordinates, before the optional constant rescalings, are
\[
           \left(\frac{ql}{m},\frac{rm}{pf},\frac rq,\frac lp,\frac{pm}{lq},
                 \frac{qf}{rm}\right).
\]
These are \eqref{eq:net}, including its four frozen entries. Taking the transpose of the exponent matrix of these network coordinates in \(s\) gives the determinant-circle holonomies
\[
       \boxed{\left(A,\ B,\ \frac{BC}{F},
                        \frac{AD}{E},\frac{BE}{AF},\frac{F}{B}\right)}.
\]
The resulting Floer dimension is \(2^{18}\). The only possibly nonzero positive Chern generators are \(c_3,c_6\), with scalar values \(x+y,xy\) respectively.

\subsection{A periodic lift of the exceptional point}
Take the full cube-root preimage of \(I_{26}\). This gives a 15-element set at level 48 with stabilizer of order three. Here the scalar problem itself requires a non-Pl\"ucker chart. The reduction in \texttt{charts.py} gives the following word, using \texttt{S} for shift, \texttt{L} for first deletion and \texttt{R} for last deletion.
\begin{center}\small\ttfamily
LLLRRRSRRS SSLLLRSSRS LRSSSLRSSR SRSSLLSSSS SSLRSLLSSS SSSSLRSSSS\\RSRSRSSSRS RSSSRSSSSS SLRSSSSSRS RSSSSSSLSS RSSSSR
\end{center}
This word specifies 90 mutations via \eqref{eq:shift}. On \(U(3)^{55}\) in \(\G(15,48)\), with circles in the product order of Section~\ref{sec:compute}, formula~\eqref{eq:hol} gives \(-1\) at
\[
                 8,9,12,16,18,19,21,23,25,26,30,31,35,37,40,44,46,48,55
\]
and \(+1\) elsewhere. This basis of determinant circles differs from the common-chart basis of Section~\ref{sec:chart}. The Floer dimension is \(2^{165}\), and the elementary symmetric values are the coefficients of \((1+t^3)(1+t^{12})\).

\section{Three geometries in one zero fibre}\label{sec:six}
The zero fibre in rank six can contain all three kinds of branes from Theorem~\ref{thm:all}. We describe the full fibre for \(n>6\) and give the common charts explicitly at \(n=30\).

\subsection{Classifying the labels}
Read each of the following terms as zero unless the displayed divisibility holds.
\[
 P=\binom{n/2}{3}\quad(2\mid n),\qquad
 B=\binom{n/3}{2}\quad(3\mid n),\qquad
 C=\frac n6\quad(6\mid n),\qquad
 R=n\quad(30\mid n).
\]
Then \(N_0:=\#\{I:\lambda_I=0\}=P+(B-C)+R\). The three terms count the sets stable under negation, the sets of stabilizer order three and the aperiodic sets respectively.

Indeed, remove the common phase \(e^{\pi i/n}\). By Poonen--Rubinstein \cite[Table 1 and Theorem 3]{PR}, the minimal positive vanishing sums of weight at most six are pairs, triangles, pentagons and rotations of
\[
 E=(\mu_5\setminus\{1\})\cup\{-\xi:\xi\in\mu_3\setminus\{1\}\}.
\]
Long \cite[Appendix A, Proposition 7]{LongG} gives the classification when \(30\mid n\) and constructs a plabic chart covering the rotations of \(E\). A pentagon cannot leave a zero sum of weight one. Thus a nonminimal sum of weight six uses three pairs or two triangles. Two triangles are paired precisely when they are opposite, giving \(C\) regular hexagons in the overlap. A rotation of \(E\) is possible exactly when \(30\mid n\), since the ratios of its elements generate \(\mu_{30}\). Its stabilizer is trivial. Of the cosets of \(\mu_5\), a unique one has four members of \(E\), and within it a unique point is missing. Hence there are exactly \(R\) such rotations.

\subsection{A short list of matrix charts}
The \(P\) paired fields have one quaternionic generator when \(2\mid n\). If \(R>0\), one scalar chart for the rephased set \(E\) works for all \(R\) rotations, since each normalized cluster variable is homogeneous for column rescaling. It remains to realize the \(B-C\) fields for two nonopposite triangles.

Set \(b=n/3\) when \(3\mid n\). Cubing gives pairs of distinct roots of \(x^b=-1\) whose ratio has order \(s>2\). In the \(b\)-gon, the initial seed of \(\G(2,b)\) is the fan at 0. At such a pair a two-column minor vanishes precisely when its gap is divisible by \(s\). For each odd prime divisor \(p\) of \(b\), and also for \(p=4\) if \(4\mid b\), flip all fan diagonals \((0,j+1)\) with \(p\mid j+1\) to \((j,j+2)\). These flips are nonadjacent. If \(p\mid s\) every retained diagonal is nonzero, and the new gaps are two. Every \(s>2\) dividing \(b\) is divisible by one of the listed \(p\)'s.

These charts admit the reductions needed for Section~\ref{sec:matrix}. The word is
\[
                   (b-2,\ldots,1,\ b-1,\ldots,2).
\]
For \(j=1,\ldots,b-3\) apply \(\mathtt L\) for a retained diagonal and \(\mathtt{SR}\) for a flipped one. Indeed the first colour at each step occurs twice, so a shift exchanges its unique mutable variable and the subsequent right deletion puts it aside. Either choice leaves the same suffix of the word. The seed identifications of Lemma~\ref{lem:shorten} show that the resulting product chart is exactly the flipped chart. Thus one \(U(3)^{2(b-2)}\) with different determinant systems suffices for each \(p\). The systems are given by \eqref{eq:hol}.

\subsection{The 525 factors at \texorpdfstring{\(n=30\)}{n=30}}
Here \(b=10\), so \(p=5\) alone suffices. Flip slot 4 with the word \(\mathtt{LLLSRLLL}\). For the aperiodic sets, write \(u_l=\exp(\pi i(2l+1)/30)\). One representative has exponents \((5,6,12,18,24,25)\). Applying the Fourier test with \(e^{\pi i/30}\mapsto2\) in \(\mathbb F_{61}\) gives a common scalar chart with 50 mutations. To reproduce this choice, always try the left deletion first, then the right, and shift when both fail the test. This takes 99 left deletions, 16 right deletions and 49 shifts. No finite computation is required for existence.
\begin{center}\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}llrr@{}}
\toprule
\textbf{Root sets}&\textbf{Underlying Lagrangian}&\textbf{Systems}&\textbf{Fields}\\
\midrule
Three antipodal pairs&\(\G_{\mathbb H}(3,15)\)&1&455\\
Two nonopposite triangles&\(U(3)^{16}\)&40&40\\
Rotations of the six-term relation&\((S^1)^{144}\)&30&30\\
\midrule
Total&&71&525\\
\bottomrule
\end{tabular}
\end{center}
The mixed example therefore yields
\[
                   D^\pi\Fuk_0(\G(6,30))
                   \simeq\Perf_{\zz}(\C)^{\oplus525}.
\]
The file \texttt{mixed\_fibre.csv} has one row per field, with the trivial system repeated for all 455 quaternionic projectors. The script \texttt{sixplanes.py} independently enumerates zero sums by splitting each ordered six-set into its first and last triples and matching opposite sums in the cyclotomic field.

For the zero fibre of \(\G(6,30)\), \(d=144\). The preceding count gives the following three forms of the same kernel, where the final column counts all shifts of the indicated generator at one critical point.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Fibre generator & Labels & \(m\) & \(f\) & Multiplicity\\
\midrule
Quaternionic summand &455 &0 &72 & \(2^{72}\)\\
\(U(3)^{16}\) &40 &48 &48 & \(2^{48}\)\\
Torus &30 &144 &0 & \(1\)\\
\bottomrule
\end{tabular}
\end{center}
The large multiplicities concern the universal object at a point. Each listed generator maps in the other direction to its own slice factorization, with no such multiplication.

\Needspace{11\baselineskip}
\clearpage
\section*{Reproducibility and provenance}\phantomsection\addcontentsline{toc}{section}{Reproducibility and provenance}

The finite checks use exact integer, rational, cyclotomic or finite-field arithmetic. The proof of Theorem~\ref{thm:all} uses no finite enumeration of Grassmannians. For the stronger common-chart assertion, the mutation word, division-free functions, field homomorphism and tests are given in Section~\ref{sec:chart}. They specify the computation independently of the companion files. The calculations test the algebraic certificates and examples. The disk counts, orientations and generation arguments require the mathematical proofs.

\paragraph{The common seed for \(\G(5,16)\).}
For an additional finite check, let \(A(I)\) be the normalized coordinates of Section~\ref{sec:chart} and let \(a\) range over the \(220\) exponent vectors. Compute the logarithmic Hessian by
\[
 H_I=\sum_a A(I)^a\,a a^{\mathsf t},\qquad
 \det(H_I)\prod_{\{x,y\}\subset I}(y-x)^2=16^5\Big(\prod_{x\in I}x\Big)^{15}.
\]
The second equality is the identity tested for this seed. The full run of \texttt{check\_hessians.py} evaluates all \(4\,368\) matrices over \(\mathbb F_{65537}\) at \(\zeta\mapsto4\). Each determinant is nonzero. Independently \texttt{check\_exact\_hessians.py} uses the Jacobi--Trudi formula for the normalized minors and tests the equality in \(\Q[z]/(z^8+1)\) on \(273\) rotation representatives. Each monomial has rotation weight one, as checked by summing its slot weights modulo \(16\). The two sides therefore have the same weight \(55+20=5\cdot15\). Each orbit has length \(16\), since its stabilizer order divides both \(5\) and \(16\). This explains the exact reduction and uses no inference of equality from a single prime.

The companion \texttt{check\_slices.py} uses only Python integer arithmetic modulo primes. It tests the triangular identity at 180 noncritical scalar planes with arbitrary strictly upper blocks, and tests 12 Fourier configurations. It constructs the Hessian by differentiating the cyclic linear solves twice and checks the dimensions of \(N^\perp/N\) by weight. The additional script \texttt{verify\_gr36.py} checks the six-minor formula and both residual quadratic forms symbolically over \(\mathbb Q\) with SymPy. The script \texttt{check\_gradings.py} tests the graded balancing and diagonal signs for \(\Cl_m\) up to \(m=6\). These are consistency checks of the algebraic formulas. They do not test the holomorphic disk counts or prove the functorial claims.

The script \texttt{check\_bar.py} tests the suspended signs and the strict-unit case of the homotopy of Lemma~\ref{lem:bar} over the integers using two \(1|1\) spaces with odd operators squaring to different scalars. It checks all \(4\,680\) composable matrix-unit words with up to four entries and fixed target, in both transformation parities. It also checks \(16\,388\) instances of the two identities for \(T\) in ranks one to nine. The bar and Clifford formulas are proved for arbitrary lengths and ranks in the text. The independent test \texttt{check\_conventions.py} verifies \eqref{eq:conv} on all parity words through length ten, including nullary insertions, and checks the nested signs and curvature equations. The script \texttt{check\_smith.py} checks the change in Section~\ref{sec:smith} on \(4\,092\) localized components with up to ten inputs, \(114\,687\) nested sign comparisons and \(20\,481\) insertions of an even closed output, including the empty word.

The calculation of \eqref{eq:line} is checked symbolically in \texttt{check\_line.py}, including its specialization to the dual numbers. The smooth test in the same remark is checked by \texttt{check\_smooth\_pair.py}.

\Needspace{12\baselineskip}
\subsection*{Reproducing the weak-unit test}
\phantomsection\label{sec:weakinput}
The number of nonzero higher actions in this test depends on a change of coordinates. Here are all its inputs, including the choice of transformation used in the homotopy test. Work over the integers with two free graded spaces \(V_0,V_1\) of ranks \(n_0=3,n_1=2\), starting basis indices at zero and giving index \(a\) parity \(a\bmod2\). Write \(E^{ij}_{rc}:V_i\to V_j\) for a matrix unit, with row \(r\) at the target and column \(c\) at the source. Thus its parity is \(r+c\bmod 2\). Take
\[
 D_0=E^{00}_{01},\qquad D_1=E^{11}_{01}+3E^{11}_{10},\qquad
 (w_0,w_1)=(0,-3),\qquad e=E^{00}_{22}.
\]
Then \(D_i^2=-w_i\). Put \(dx=D_jx-(-1)^{|x|}xD_i\) for \(x:V_i\to V_j\). We have \(de=0\) and \(dE^{00}_{10}=1_{V_0}-e\). Start with \(b^{\rm old}_1(sx)=-s(dx)\), \(b^{\rm old}_2(sx,sy)=(-1)^{|x|}s(xy)\) and all higher components zero.

Let \(C\) be the tensor coalgebra automorphism with \(C_1=1\), \(C_m=0\) for \(m>2\), and no constant term. For \(x=E^{hj}_{rc}\) and \(y=E^{ih}_{uv}\) set
\[
 \begin{split}
 a&=7r+5c+3u+v+h+i+2j,\qquad R=a\bmod n_j,\\
 S&=(|x|+|y|+1+R)\bmod2,\qquad
 C_2(sx,sy)=(-1)^{\lfloor a/3\rfloor}sE^{ij}_{RS}.
 \end{split}
\]
Residues are least nonnegative. On words, \(C\) sums over consecutive partitions into blocks of length one or two. Use \(b=C^{-1}b^{\rm old}C\). This conjugation preserves the scalar square, since \(C\) preserves the endpoints. It does not impose a normalization at \(e\).

Enumerate every composable word \(w=(x_1,\ldots,x_m)\) of matrix units in displayed order, the leftmost arrow having target \(0\). Write \(x_a=E^{i_a j_a}_{r_a c_a}\) and \(i=i_m\). For a transformation of parity \(p=0,1\), put \(t_0=1+p\) and
\[
 \begin{split}
 t_a&=(37t_{a-1}+7i_a+3j_a+5r_a+c_a+13)\bmod1009,\\
 q&=\big(\textstyle\sum_a |x_a|+m-1+p\big)\bmod2,\\
 F_p(w)&=\sum_{R=0}^1\big(((R+2)t_m\bmod13)-6\big) E^{i1}_{R,(q+R)\bmod2}.
 \end{split}
\]
The module word here has first entry unsuspended. The test \texttt{check\_weak\_unit.py} uses \(Cb=b^{\rm old}C\) recursively and checks the bar square on each word and the homotopy in Lemma~\ref{lem:bar} in both transformation parities. For the following count each word is counted once. Test whether the one-output component \(b_{m+1}(se,sx_1,\ldots,sx_m)\) is nonzero after collecting coefficients.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
\(m\)&Words&Nonzero&Zero\\
\midrule
1&15&14&1\\
2&195&188&7\\
3&2\,535&2\,499&36\\
4&32\,955&32\,761&194\\
\bottomrule
\end{tabular}
\end{center}
There are \(15\cdot13^{m-1}\) words at length \(m\), by summing over the intermediate basis indices. The total is \(35\,700\). Of the \(35\,685\) words with \(m\ge2\), exactly \(35\,448\) have a nonzero higher action. The separate program \texttt{check\_unit\_coordinates.py} recomputes the table by expanding \(C\), applying \(b^{\rm old}\), then applying the one-output components of the inverse \(G\). They satisfy \(G_1=1\) and \(G_m=-\sum_{a=1}^{m-1}C_2(G_a\otimes G_{m-a})\) for \(m>1\), from \(CG=1\). Only the identities enter the proof. The last count is specific to these coordinates.

\textbf{Version history.} Anthony Andiles, \emph{Monotone Lagrangians and mirror fibres of Grassmannians}, \hexref{2612.04183v1}, was distributed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. The \href{https://grassmannian-mirrors-v2.wakingbard33.chatgpt.site/realization-v2.pdf}{second manuscript} added the family transform, normalization and algebraic examples. The third manuscript replaces the boundary-node comparison by cap and triangle tests at Floer ends, compares the order-one strip operator with the periodic disk problem, and makes the unit, tangent and trace conventions explicit. A mathematical review of that version prompted the clarifications in this fourth manuscript. These include the compatible boundary data, moving evaluations, conventions for closed actions and localized functors, the role of retracts, the two tests on \(\G(1,2)\) and the full weak-unit inputs. The version numbers here refer to manuscripts.

OpenAI Codex was used extensively to develop and check mathematical arguments, draft and edit the text, search the literature and write the verification programs. This is a research manuscript. The computer calculations do not constitute formal verification of the proofs.

\Needspace{10\baselineskip}
\phantomsection
\end{document}